%% file: main.tex
\documentclass[11pt,letterpaper,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=15pt,footskip=26pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,microtype,xcolor}
\definecolor{link}{RGB}{18,69,104}
\usepackage[colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
  pdfauthor={Jianuo Xu},
  pdftitle={Sharp time scales for gradient growth in logarithmically enhanced planar Euler equations}]{hyperref}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Lip}{Lip}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Sclass}{\mathcal S(\R^2)}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\linf}[1]{\norm{#1}_{\infty}}
\newcommand{\mone}{m^{(1)}}
\newcommand{\mtwo}{m^{(2)}}

\newcommand{\eps}{\varepsilon}
\newcommand{\gradsize}{\mathcal M}
\newcommand{\DQ}{\mathcal D}
\newcommand{\calA}{\mathcal A}

\newcommand{\Thit}{\mathcal T}
\newcommand{\code}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\,\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\,#1}}
\title{\bfseries Sharp time scales for gradient growth\\[2pt]
  in logarithmically enhanced planar Euler equations}
\author{Jianuo Xu}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study an active scalar on the plane with the Biot--Savart law
multiplied by a positive power of $\log(1+|\xi|^2)$ or
$\log(1+\log(1+|\xi|^2))$. On fixed support and at unit
amplitude we determine the fastest order of passage from a scalar
gradient $M$ to $M^a$, $a>1$ fixed. At the single logarithm
this time has order $1/\log M$. With arbitrary compact support,
for every sufficiently large prescribed $M$ we find a rate
$d\sim(\log M)^2/(2\pi)$. Given any $S,\varepsilon>0$, there are
smooth data whose gradient stays between $M\e^{(d-\varepsilon)t}$
and $M\e^{(d+\varepsilon)t}$ throughout $[0,S]$. We also construct
smooth solutions in which $r$ dyadic squares in an initially vacant
strip fill simultaneously and contribute strain at least $c r^2$
for a time of order $1/r$. Each height range contains a new
transition of length at most $C2^{-r}/M$. We trace signed
contributions to their initial particles and give constructions with
successive active annuli. Whether one smooth datum loses regularity
in finite time at the single logarithm remains open here.
\end{abstract}
\begingroup
\small\tableofcontents
\endgroup
\clearpage
\input{01-introduction}
\input{02-heat}
\input{03-local}

\input{04-time}
\input{05-strain}
\input{06-growth}
\input{13-steady}
\input{14-renewal}
\input{18-filling}
\input{15-trains}
\input{17-transfer}
\input{07-limits}
\input{08-formal}

\input{references}
\end{document}

%% file: 01-introduction.tex
\section{Introduction}\label{sec:intro}

How quickly can the maximum gradient of a smooth scalar of unit
amplitude grow from $M$ to $M^a$ for fixed $a>1$? For planar Euler
transport with bounded $L^1$ norm, the double exponential estimate
of Section~\ref{sec:time} gives a lower time bound independent of
large $M$. Multiplying the Biot--Savart symbol by $\log(1+|\xi|^2)$
brings the fastest time down to order $1/\log M$. We prove matching
bounds with initial support in a fixed square. The time tends to
zero even for arbitrarily small positive powers of the logarithm.

The scalar must both generate the strain and undergo compression.
For the single logarithm we prescribe a two-sided exponential
growth curve on any finite interval. We also show that the flow
can fill initially empty squares with scalar of unit amplitude
and sharpen nearby transitions on arbitrarily many consecutive
scales at once. The datum depends on the number of scales.
Whether a single smooth datum can lead to finite-time breakdown
for this law remains open here.

\subsection{Equation and conventions}

Let $\Lambda=(-\Delta)^{1/2}$ and $J(x_1,x_2)=(-x_2,x_1)$.
We study the unforced inviscid equation on $\R^2$
\begin{equation}\label{eq:model}
 \partial_t\theta+u\cdot\nabla\theta=0,\qquad
 u=V_m\theta=J\nabla\Lambda^{-2}m(\Lambda)\theta,\qquad
 \theta(0,\cdot)=f\in\Sclass ,
\end{equation}
with real $f$. The two families of symbols are
\begin{equation}\label{eq:families}
 \mone_p(r)=[\log(1+r^2)]^p,\qquad
 \mtwo_p(r)=[\log(1+\log(1+r^2))]^p,\qquad p>0 .
\end{equation}
At $p=0$ both denote $m=1$. All logarithms are natural. We use
\begin{equation}\label{eq:fourier}
 \widehat f(\xi)=\int_{\R^2}\e^{-\ii x\cdot\xi} f(x)\dd x,\quad
 V_m f(x)=\frac{1}{(2\pi)^2}\int_{\R^2}
 \e^{\ii x\cdot\xi}\frac{\ii J\xi}{|\xi|^2}
                  m(|\xi|)\widehat f(\xi)\dd\xi .
\end{equation}
We set the velocity symbol to zero at the origin. Local integrability
of $|\xi|^{-1}$ gives absolute convergence without a mean condition.
In this convention $\partial_1u_2-\partial_2u_1=-m(\Lambda)\theta$.

We use Euclidean lengths $|x|$ in the radial kernels. To specify the
gradient exactly, put
\[
 |x|_\square=\max(|x_1|,|x_2|),\qquad
 \gradsize(g)=\sup_x\big(|\partial_1g(x)|+|\partial_2g(x)|\big).
\]
Thus $\gradsize(g)=\Lip(g)$, where $\Lip$ is the Lipschitz seminorm
with $|\cdot|_\square$ on each copy of the plane. We also use this
norm for vector suprema and the induced operator norm for $Du$,
unless otherwise indicated.

A smooth solution on a closed interval has jointly smooth
$(\theta,u)$ with one-sided time derivatives at the endpoints and
all spatial Schwartz seminorms of $\theta$ uniformly bounded there.
We write $T_*(f)$ for the maximal smooth time,
$M(t)=\gradsize(\theta(t))$ and $M=M(0)$. The classical theory in
Section~\ref{sec:local} justifies this notation.

\subsection{First passage with initial support in a fixed square}

Let $\calA$ consist of $f\in C^\infty_c(\R^2)$ supported in
$[-2,2]^2$, odd in each variable, with $x_1x_2 f(x)\ge0$,
$|f|\le1$ and $f(1,1)=1$. For $a>1$ and $M>1$ put
\[
 \Thit_a(f)=\inf\{t\in[0,T_*(f))\mid M(t)\ge M^a\},\qquad
 \inf\varnothing=+\infty .
\]

\begin{theorem}[Single logarithm]\label{thm:single}
For $m(r)=\log(1+r^2)$ there are absolute constants $c>0$, $C\ge1$
such that for every $a>1$ there are $f\in\calA$ with arbitrarily
large $M$ for which
\begin{equation}\label{eq:hit}
 c\frac{a-1}{a+1}\le \Thit_a(f)\log M\le Ca .
\end{equation}
This time is positive and strictly smaller than $T_*(f)$.
The gradient size equals $M^a$ at this time and is strictly smaller
at all earlier times.
\end{theorem}

The lower bound holds for every $f\in\calA$ with $M>\e$. To sum
the strain over logarithmic scales for both families, write
\begin{equation}\label{eq:sum}
 N(s)=m(\e^s),\qquad \DQ(L)=\frac{2}{\pi}\int_0^L N(s)\dd s,\qquad
 F_m(L)=1+\int_0^L N(s)\dd s .
\end{equation}
We have $F_m(L)\asymp P_m(L)$ for $L\ge1$, where
\begin{equation}\label{eq:P}
 P_m(L)=
 \begin{cases}
   L^{1+p}&(m=\mone_p),\\
   L(1+\log L)^p&(m=\mtwo_p).
 \end{cases}
\end{equation}
Constants may depend on the law, including its exponent. We claim
no uniformity as $p\downarrow0$.

\begin{theorem}[Growth on every short interval]\label{thm:records}
Fix either law in \eqref{eq:families} with $p>0$. There are
$c,\tau>0$, $C\ge1$ such that for every $B>0$ one can choose
$f\in\calA$ with $M>\max(\e,B)$ satisfying the following property.
For every $0<T\le\tau$ some $r\in[0,T]$,
$r<T_*(f)$, satisfies
\begin{equation}\label{eq:growth}
 M(r)\ge\frac{M}{C}\exp\big(cT P_m(\log M)\big).
\end{equation}
For each fixed $0<\eps<1$ one can replace $cP_m(\log M)$ by
$(1-\eps)\DQ(\tfrac12\log M)$ for all sufficiently large members
of the constructed family.
\end{theorem}

The rate $\DQ(\tfrac12\log M)$ is asymptotic to
$(\log M)^{1+p}/[\pi(1+p)]$ for the single powers and to
$\pi^{-1}\log M\,(\log\log M)^p$ for the double powers.
For fixed $T\in(0,\tau]$ the right side of \eqref{eq:growth} eventually
exceeds every fixed power of $M$. The same datum works for all such
$T$. Only the observation time $r$ must precede $T_*(f)$.

\begin{corollary}[Passage times]\label{cor:times}
Fix either family with $p>0$. There are $c_m,C_m>0$ such that for
every $a>1$ and every $f\in\calA$ with $M>\e$,
\[
 \Thit_a(f)\ge
 \frac{c_m(a-1)}{P_m(1+a)}\,\frac{\log M}{P_m(\log M)} .
\]
For each $a>1$ there are $f\in\calA$ with arbitrarily large $M$
attaining $M^a$ at a first smooth time satisfying
\[
 \Thit_a(f)\le C_m(a-1)\frac{\log M}{P_m(\log M)} .
\]
Thus for fixed $a$ the sharp orders are $(\log M)^{-p}$ for
$\mone_p$ and $(\log\log M)^{-p}$ for $\mtwo_p$.
\end{corollary}

In particular the passage time can tend to zero even in the
range of global regularity for the double logarithm.

\paragraph{An analytic refinement.}
For fixed $a$ the upper bound holds for every sufficiently large
real $M$. Choose $C_0\ge1$ with $\gradsize(f_s)\le C_0s$ for the
profiles \eqref{eq:profiles}, $s\ge2$. Take $M_0=M/(2C_0)$ and
$M_1\ge M$. Vary the weight in \eqref{eq:data} by setting
\[
 f=(1-\lambda)f_{M_0}+\lambda f_{M_1},\qquad
                   0\le\lambda\le M/M_1 .
\]
The slope depends continuously on $\lambda$. At the left endpoint
it is at most $M/2$. At the right it is at least $M$ by comparison
of $(b,b)$ with $(0,b)$ for $b=1/M_1$. At any weight giving slope
$M$ we have $M\le M/2+C_0\lambda M_1$, hence $f(b,b)\ge M_0 b$.
Both profiles equal one on $[1/M_0,1]^2$, so \eqref{eq:deficit}
still holds. Thus \eqref{eq:slope-data}--\eqref{eq:deficit}
hold uniformly in $M_1$, and we can impose \eqref{eq:core} before
choosing the weight. The proof in Section~\ref{sec:growth} now
gives \eqref{eq:growth} and the upper passage bound at this $M$.

\begin{theorem}[Growth on a common interval]\label{thm:alternative}
For each law in \eqref{eq:families} with $p>0$ at least one of the
following assertions holds.
\begin{enumerate}
\item There are $c,\tau_0>0$, $C\ge1$ and data in $\calA$ with
arbitrarily large $M$ such that $T_*(f)>\tau_0$ and
\[
 M(t)\ge\frac M C\exp\big(c t P_m(\log M)\big)
          \qquad(0\le t\le\tau_0).
\]
\item The maximal smooth times of the explicit profiles
$f_{2^{4n+3}}$ in \eqref{eq:profiles} tend to zero. In particular
every sufficiently large index gives finite-time breakdown.
\end{enumerate}
For $\mtwo_p$ with $0<p\le1$ the first assertion holds.
\end{theorem}

The first assertion allows the same rate refinement as
Theorem~\ref{thm:records}. For the single logarithm, allowing larger
supports gives unconditional growth on any prescribed interval.

\subsection{A prescribed growth curve}

Write $\calA_\infty$ for the class obtained from $\calA$ by allowing
arbitrary compact support.

\begin{theorem}[Two-sided growth at every time]\label{thm:curve}
Let $m(r)=\log(1+r^2)$. For every sufficiently large real $M$ there
is a number $d=d(M)$ with
\begin{equation}\label{eq:fixedrate}
 d=\frac{(\log M)^2}{2\pi}
   +\frac{2}{\pi}\log M\log\log M+O(\log M)
\end{equation}
such that the following holds. For every $S,\eps>0$ there is
$f\in\calA_\infty$ with $\gradsize(f)=M$ and $T_*(f)>S$.
For all $t\in[0,S]$,
\begin{align}
 M\e^{(d-\eps)t}\le M(t)&\le M\e^{(d+\eps)t},\label{eq:fixedcurve}\\
 \abs{-\partial_1u_1(t,0)-d}&\le\eps .\label{eq:fixedorigin}
\end{align}
For all $s,t\in[0,S]$ one also has
\begin{equation}\label{eq:quiet}
 \max\big\{\linf{\theta(t)-\theta(s)},\linf{u(t)-u(s)},
                   \Lip(u(t)-u(s))\big\}\le\eps .
\end{equation}
\end{theorem}

The rate is fixed before both $S$ and $\eps$. The support radius
and the width of the layer carrying the largest derivative can
depend on both. In fact we can also impose
$\sup_{0\le t\le S}\linf{\partial_t\theta(t)}\le\eps$
by Corollary~\ref{cor:slowtime}. The coefficients in
\eqref{eq:fixedrate} describe this construction. Optimality of the
leading coefficient among time-dependent solutions is open here.

\subsection{Simultaneous filling of initially vacant squares}

Can one compress a full unit of scalar variation at many scales
at once? For $m(r)=\log(1+r^2)$, Theorem~\ref{fill:thm} gives
fixed integers $1\le K<D$ and a constant $c>0$ as follows.
For every integer $r\ge1$, put
\[
 a=2^{-Kr},\quad w=2^{-Dr},\quad T=c/r,\quad
 l_j=2^{-j-1},\quad S_j=(l_j,2l_j)^2 .
\]
There is a datum $f\in\calA$ with $M\asymp w^{-1}$, zero on
$|x_1|\le a$ and one on $[a+w,1]\times[w,1]$, giving a smooth
solution through $T$. For every $T/2\le t\le T$ and every
$Kr\le j<Kr+r$, the scalar equals one throughout $S_j$.
At some height in $(l_j,2l_j)$ it takes the values zero and one at
two points with first coordinates in $[0,l_j]$ separated by at most
$2^{-r}w$. Consequently $M(t)\ge 2^r/w$. Moreover the newly filled
squares alone contribute at least a fixed positive multiple of
$r^2$ to $-\partial_1u_1(t,0)$, with a nonnegative contribution
from the complement.

Here $T\asymp1/\log M$. The initial plateau extends below the
lowest square. Vertical expansion uses part of this range during
the compression, leaving the question of repeated supply open.

\subsection{Local theory and continuation}

For an amplitude bound $A>0$ set
$L_A(g)=1+\log\max(1,\gradsize(g)/A)$ and $L(t)=L_A(\theta(t))$.

\begin{theorem}[Continuation and time scales]\label{thm:continuation}
For $p\ge0$ each equation has a unique maximal smooth solution for
every real $f\in\Sclass$. A bounded scalar gradient suffices for
continuation across a finite endpoint. For $\mtwo_p$ with
$0\le p\le1$ the solution is global. For either family with $p>0$
and $\linf f\le A$,
\begin{equation}\label{eq:strain}
 \linf{Du(t)}\le C_m A P_m(L(t)).
\end{equation}
In the two remaining parameter ranges put
\[
 R_m(L)=\begin{cases}
 L^{-p}&(m=\mone_p,\ p>0),\\
 (1+\log L)^{1-p}&(m=\mtwo_p,\ p>1).
 \end{cases}
\]
Then for some $C_m>0$ depending only on the law,
\begin{equation}\label{eq:life}
 C_m A T<R_m(L(0))\ \Longrightarrow\ T<T_*(f),
 \qquad
 R_m(L(t))\le C_m A(T_*(f)-t)\quad\text{if }T_*(f)<\infty .
\end{equation}
The first bound applies to every $T>0$ and the second to every
$0\le t<T_*(f)$.
\end{theorem}

For the single logarithm a finite $T_*$ would force
$\liminf_{t\uparrow T_*}(T_*-t)\log M(t)\ge\pi/(\sup f-\inf f)$
by Proposition~\ref{prop:sharp}. The sharp order for one passage
from $M$ to $M^a$ leaves open whether a single solution can make
infinitely many such passages in finite time.

\subsection{Related work}

\paragraph{The Osgood integral.}
Chae, Constantin and Wu~\cite[eqs.~(1.2), (1.9) and
Theorem~1.3]{CCW} proved global regularity on $\R^2$ for the exact
$\mtwo_p$, $0\le p\le1$. The published theorem gives a scalar in
$L^\infty([0,T],B^s_{q,\infty})$ for each finite $T$, for data in
$L^1\cap L^\infty\cap B^s_{q,\infty}$ with $2<q\le\infty$, $s>1$,
using inhomogeneous Besov spaces. They write
$\Delta\psi=m(\Lambda)\theta$, $u=J\nabla\psi$. Negating the
scalar and its initial datum gives our convention. Our proof for
Schwartz data is independent.

Dabkowski, Kiselev, Silvestre and Vicol~\cite[Section~6]{DKSV}
for periodic transport and Elgindi~\cite[Theorem~2.1 of the
preprint]{Elg} for the plane give Osgood criteria under their
respective symbol assumptions. Here $F_m(L)\asymp Lm(\e^L)$ for
large $L$, so divergence of $\int^\infty\dd L/F_m(L)$ is equivalent
to divergence of $\int^\infty\dd r/(r\log r\,m(r))$. Convergence
only limits the time controlled by this comparison.

\paragraph{Logarithmic laws.}
The local theorem stated by Chae and Wu~\cite[Theorem~1.2]{CW}
covers our symbols upon taking $\beta=2-\eta$,
$P(r)=r^{-\eta}m(r)$ with $0<\eta<\min(1,2p)$. Indeed
$r^{-\beta}P(r)=r^{-2}m(r)$, $P$ extends continuously by zero,
and $\int_1^\infty P(r)^2\dd r/r<\infty$. Lemma~\ref{lem:annular}
gives the annular bounds. Their Sobolev index is $1+\eta$.
In Dong and Li~\cite[eq.~(1.4)]{DL} a reciprocal logarithmic
power weakens the velocity law. The Ohkitani model of \cite{CJNO}
has $u=-J\nabla\log(10+\Lambda)\theta$, with no inverse Laplacian.
The companion paper~\cite{Companion} studies Lipschitz regularity
of the velocity for continuous scalars with weighted Dini control.

\paragraph{Walls and patches.}
Kiselev and \v Sver\'ak~\cite[Theorem~1.1 and Lemma~3.1]{KS}
obtained double exponential growth of the Euler vorticity gradient
in a disk from one smooth datum. Zlato\v s~\cite{Zwall} found the
optimal rate on the half-plane. His half-plane singularity theorem
for $m(r)=r^{2\alpha}$, $0<\alpha\le1/4$, uses a weighted normal
derivative~\cite[Theorem~1.1]{Zsqg}. A physical wall allows nonzero
scalar values up to the boundary while preventing entry through it.
A smooth odd reflection across that line forces a zero trace.

Miao, Tan, Xue and Xue~\cite[Theorem~1]{MTXX} prove finite-time
breakdown of a half-plane patch under an integral condition covering
both ranges in \eqref{eq:life}. Their $H^2$ assumption concerns the
curve. Lemma~2 and (44)--(47) of the revised manuscript give kernel
bounds and monotonicity at short distances. Tan, Xue and
Xue~\cite[Lemmas~2.2--2.3 and Corollary~2.4]{TXX} study the
symmetric derivative and patch evolution in the Osgood range.

\paragraph{Growth without a wall.}
For periodic Euler, Denisov~\cite[Theorem~7.1]{Den} obtained
amplification with double exponential time dependence on prescribed
finite intervals. Zlato\v s~\cite[Theorem~1.1]{Ztor} proved
exponential growth of the running maximum of the gradient for
$C^{1,\alpha}$ data and of the Hessian for smooth data. Hoang and
Radosz~\cite[Theorem~1.4]{HR} gave a local exponential upper bound
under hyperbolicity and derivative bounds on incoming material.
Jeong, Yao and Zhou~\cite[Theorems~1.3 and~1.5]{JYZ} constructed
torus and plane examples with time-integrable reciprocal maximum
gradient. Chen and Zhang~\cite[Proposition~5.3 and
Theorems~1.1--1.2]{CZ} use finite intervals of periodic growth to
build a double exponential example on the plane with unbounded
initial velocity and strain. Their finite-energy example has a
different lower bound.

\paragraph{Stationary quadrants.}
Bahouri and Chemin~\cite[Theorem~1.4 and Section~2]{BC} localized
a quadrant sign pattern on the plane to study loss of regularity
of the Euler flow map. For periodic Euler, Elgindi and
Huang~\cite[Theorems~1.1 and~2.1 of the preprint]{EH} constructed
smooth steady states whose stream functions approach that of the
stationary checkerboard. See \cite{EH,HZ} for the singular branch
and its sharp H\"older behavior. For power multipliers, Abe,
G\'omez-Serrano and Jeong~\cite[Section~1.3.3]{AGJ} discuss the
angular cross at critical homogeneity.

\paragraph{Power multipliers.}
For periodic $m(r)=r^{2\alpha}$, $0<\alpha<1$, He and
Kiselev~\cite[Theorem~1.1]{HK} give exponential growth of the
running Hessian maximum or earlier breakdown. The recent preprints
of Silvestre~\cite{Sil} and Xu~\cite{Xu} address singularity
formation from smooth periodic data for $m(r)=r$ and $m(r)=r^\alpha$,
$0<\alpha<1$, respectively. The proof by contradiction in \cite{Xu}
leaves open whether the fixed point itself gives the failing datum
and where the singularity occurs. The linear selection uses an
indefinite quadratic form, monotone coefficients and endpoint
conditions depending on frequency. Goel~\cite[Theorem~1.1]{Goel}
also treats the periodic range $m(r)=r^\beta$, $0<\beta<1$.
The proof of Lemma~2.1 there uses the integral of
$(1+x^2)^{-(1+\beta)/2}$ over the line, which diverges as
$\beta\downarrow0$.

\subsection{How the strain is produced and used}

Sections~\ref{sec:heat}--\ref{sec:time} give the operator bounds,
local theory and continuation estimates. Section~\ref{sec:strain}
determines the sign and leading coefficient of the kernel for
$-\partial_1(V_m)_1$ even at small angles to the axes. For higher
powers the differentiated heat kernels can change sign, but after
rescaling the heat times their limiting radial moment is positive.

In Section~\ref{sec:growth} the first component of the datum has
transition width of order $M^{-1}$. A moving boundary argument
bounds the integral deficit of the transported scalar from one by
$C/M$ in a smaller fixed square. Outside radius $M^{-1/2}$ this
costs only a lower order term in the strain. Inside that radius
the sign suffices. A second component of width $b$ and amplitude
comparable to $Mb$ marks a particle near the origin. We choose $b$
after estimating spatial variation of the strain under a trial
gradient bound.
Incompressibility controls the product of the coordinates until
the particle leaves a small square. An early exit forces enough
horizontal contraction to give the desired gradient.

Section~\ref{sec:steady} uses the low frequencies of the single
logarithm. Its integrable stream kernel preserves order after two
odd reflections. Monotone iteration gives an equilibrium on the
quadrant. A distant cutoff produces a compact profile with a small
transport error. Inserting an exact maximum of the horizontal
derivative near the origin gives \eqref{eq:fixedcurve}.

Three further results clarify the supply of material for the
single logarithm.
\begin{itemize}
\item For a single odd-odd solution, Theorem~\ref{renew:travel}
gives a continuation criterion using increments in the coordinate
directions. If the strain at the origin becomes unbounded near a
finite time, Theorem~\ref{renew:main} and
Corollary~\ref{renew:nonempty} trace its supply back through
arbitrarily many generations of sets of positive area in every
final time interval. This is a necessary condition.
Section~\ref{fill:sec} gives the forward construction of simultaneous
filling described above.
\item In Theorem~\ref{train:thm}, data depending on $n$ yield
$k(n)\asymp\log\log n$ successive intervals of large strain
supplied by disjoint annuli, with lower strain in between. One particle
records the cumulative effect on the gradient. The entire sequence
occurs during smooth existence in time $O(n^{\sigma-1})$ for a
fixed amplitude exponent $0\le\sigma<1$.
\item Theorems~\ref{transfer:thm} and~\ref{transfer:normal} give
alternatives for data depending on a large integer $N$. Either the
smooth lifespan ends by a time of order $(\log N)/N$, or within
that time a band supplies strain at least $cN^2$ for an interval
of length at least $c/N$. With nonnegative data in the first
quadrant, $\log(1/|x_1x_2|)$ throughout the band exceeds its
supremum over $\{f\ne0\}$ by at least $cN$. Allowing sign changes
in that quadrant gives this gain in each coordinate depth
$\log(1/|x_i|)$ over the larger of the two initial suprema.
The proofs leave the alternatives undecided.
\end{itemize}
Section~\ref{sec:limits} explains the obstruction to a direct use
of the thin strips of \cite{Xu}. Section~\ref{sec:formal} specifies
the Lean proofs. They include the passage bounds for arbitrarily
large initial slopes, the curve for every sufficiently large $M$
at rate $d\asymp(\log M)^2$, and simultaneous filling. The
interpolation of the initial slope on fixed support and the
asymptotic coefficients in \eqref{eq:fixedrate} are analytic.

%% file: 02-heat.tex
\section{The radial multipliers and their kernels}\label{sec:heat}

We give two descriptions of the operator. Localization in frequency
yields bounds with a small relative error in physical space. A heat
representation also identifies the sign of the mixed derivative and
works well for the formal proof. Both start with
\[
 F(q)=m(\sqrt q),\qquad P(q)=F(q)/q,\qquad q>0 .
\]
Here $P$ has argument $q=|\xi|^2$, while $P_m$ in \eqref{eq:P} is a
function of a logarithmic length.

\subsection{Frequency localization}

\begin{lemma}\label{lem:annular}
Let $p>0$ and let $m$ be either multiplier in \eqref{eq:families}.
At the origin $F(q)=q^p(1+O(q))$ with a smooth positive quotient by
$q^p$. For each integer $a\ge1$,
\begin{equation}\label{eq:annular}
 |(r\partial_r)^a m(r)|\le C_a m(r)
 \begin{cases}
 1& (0<r\le\e^2),\\
 1/\log r& (r>\e^2).
 \end{cases}
\end{equation}
For $\mtwo_p$ the second bound can be divided by $1+\log\log r$.
With $K=\mathcal F^{-1}[\ii J\xi P(|\xi|^2)]$ we have
$K(x)=-Jx\,k(|x|)$ for $x\ne0$.
This is a locally integrable function, smooth off zero, and for every
integer $a\ge0$,
\begin{align}
 |D^a K(x)|&\le C_a |x|^{-1-a}m(1/|x|),\label{eq:globalK}\\
 D^a K(x)&=m(1/r)D^a K_E(x)
     +O_a\left(\frac{m(1/r)}{r^{1+a}\log(1/r)}\right),
      \quad r=|x|\downarrow0,\quad K_E(x)=-\frac{Jx}{2\pi r^2}.
      \label{eq:asymK}
\end{align}
The derivatives in the main term of \eqref{eq:asymK} act only on $K_E$.
For $\mtwo_p$ the error can again be divided by $1+\log\log(1/r)$.
\end{lemma}

\begin{proof}
Write $b(q)=\log(1+q)$. The quotients $b(q)/q$ and $b(b(q))/q$
extend analytically at zero with value one. For $s\ge2$,
$b(\e^{2s})=2s+O(\e^{-2s})$ with the same error after any fixed
positive number of differentiations of the difference.
Thus the positive-order derivatives of $b(b(\e^{2s}))$ are
$O_a(s^{-a})$. The chain rule gives \eqref{eq:annular} including its
refinement. In particular $N$ is increasing, and, uniformly in $s\ge0$,
\begin{equation}\label{eq:moderate}
 N(s+u)\le C(1+u)^p N(s)\qquad(u\ge0).
\end{equation}

Choose a smooth radial partition of unity on the punctured plane
with cutoffs $\chi(2^{-j}\xi)$ supported in
$2^{j-1}\le|\xi|\le2^{j+1}$, $j\in\mathbb Z$. Denote the localized
velocity kernel by $K_j$.
Rescale frequency by $2^j$ and integrate by parts on the fixed
annulus. For every $A>0$,
\begin{equation}\label{eq:dyadic}
 |D^a K_j(x)|\le C_{a,A}2^{(1+a)j}m(2^j)(1+2^j|x|)^{-A}.
\end{equation}
Before differentiation the sum converges uniformly over $j<0$ and
in $L^1$ over $j\ge0$. Fourier transformation against Schwartz tests
identifies the sum with $K$ on the entire plane. Orthogonal covariance
of the radial factor and the identity $JO=(\det O)OJ$ imply its stated
form. For \eqref{eq:globalK}, sum separately at $2^j r\le1$ and
$2^jr>1$. In the first sum use monotonicity. In the second use
$m(\lambda v)\le\lambda^{2p}m(v)$ for $\lambda\ge1$, by concavity of
$b$ and of $b\circ b$ before raising to the power $p$. Take
$A>2+a+2p$. The same proof for $m=1$ gives the Euler kernel. Its sign
and normalization follow by integrating $J\nabla G_h$ for $h>0$, with
$G_h(x)=(4\pi h)^{-1}\exp(-|x|^2/(4h))$. Indeed the integral of the
absolute gradient is locally integrable in $x$, and the Fourier integral
uses $\int_0^\infty |\xi|\e^{-h|\xi|^2}\dd h=|\xi|^{-1}$.

To measure the error, fix $\lambda=1/r$ and put $s=\log\lambda$.
On the rescaled annulus with frequency $\xi=\lambda 2^j\eta$,
$1/2\le|\eta|\le2$, subtract the constant $m(\lambda)$ from
$m(|\xi|)$. For $|j|\log2\le s/2$, \eqref{eq:annular} and the mean
value theorem bound the difference and its required $\eta$ derivatives
by $C_a m(\lambda)(1+|j|)/s$ for large $s$, with a further factor
$(1+\log s)^{-1}$ for the double powers. Elsewhere use
$C_a m(\lambda)(1+|j|)^p$ by monotonicity and \eqref{eq:moderate}.
After division by $\lambda^{1+a}$ the kernels at $|x|=1/\lambda$
have in addition the factor $2^{(1+a)j}(1+2^j)^{-A}$, as in
\eqref{eq:dyadic}. The two tails are exponentially small in $s$.
Summation gives \eqref{eq:asymK}.
\end{proof}

In particular $D^aK(x)=O_a(|x|^{-1-a-2p})$ for $|x|\ge1$.
The velocity kernel is integrable at infinity when $p>1/2$ and
$DK$ is integrable there for every $p>0$. Thus for the smaller
exponents one can place the undifferentiated far field against
the mass of the scalar and still use just the amplitude at large
distances for its derivative.

\subsection{Positive measures of heat times}

\begin{proposition}\label{prop:heat}
Among integers $n\ge0$ for which there exists a positive Borel
measure $\mu$ on $(0,\infty)$ with
\begin{equation}\label{eq:law}
 P(q)=\int_{(0,\infty)}(hq)^n\e^{-hq}\dd\mu(h)
       \quad(0<q<\infty),
\end{equation}
the least is $\lceil p\rceil-1$. For any such representation and
$n+s>0$ one has, including the value $+\infty$,
\begin{equation}\label{eq:mellin}
 \Gamma(n+s)\int h^{-s}\dd\mu(h)
     =\int_0^\infty q^{s-2}F(q)\dd q.
\end{equation}
The integrals are finite precisely when $1-p<s<1$ in this range.
\end{proposition}

\begin{proof}
Divide \eqref{eq:law} by $q^n$. The resulting Laplace transform is
positive and nonincreasing, whereas $q^{-n}P(q)\sim q^{p-1-n}$ as
$q\downarrow0$. This excludes $n<p-1$. Local finiteness on compact
subintervals of $(0,\infty)$ also follows from \eqref{eq:law}.

Write $B=b$ or $b\circ b$. For $0<d\le1$ we first represent $B(q)^d/q$
as a Laplace transform. For $a>0$ we use
\[
 \e^{-a b(q)}=\frac1{\Gamma(a)}
     \int_0^\infty h^{a-1}\e^{-h}\e^{-hq}\dd h .
\]
Applying this identity twice represents $\e^{-a b(b(q))}$ as well.
The factors of $B'(q)$ are $(1+q)^{-1}$ and, in the second case,
$(1+b(q))^{-1}$. Each is a Laplace transform of a positive measure
on $(0,\infty)$. If $d<1$, insert
\[
 B(q)^{d-1}=\frac1{\Gamma(1-d)}
        \int_0^\infty a^{-d}\e^{-a B(q)}\dd a.
\]
It follows by products and addition of the heat times that
$dB(q)^{d-1}B'(q)=\int\e^{-hq}\dd\nu_d(h)$, including $d=1$ by
omitting the last factor. In this notation $d$ is a scalar exponent.
Integrating the derivative of $B^d$ from zero to $q$ and dividing
by $q$ gives the transform of the image of
$\dd\nu_d(h)\dd v$, $0<v<1$, by $(h,v)\mapsto hv$.
All integrands in these steps are nonnegative, and the integral
of the derivative at zero exists as an improper integral.

Set $n=\lceil p\rceil-1$ and $d=p-n$. The product of one transform
for $d$ and $n$ transforms for $1$ represents
$B(q)^p/q^{n+1}$ as a Laplace transform with positive measure $\nu$.
Take $\dd\mu(h)=h^{-n}\dd\nu(h)$ to get \eqref{eq:law}.
Multiplication by $q^{s-1}$ and Tonelli's theorem give \eqref{eq:mellin}.
The endpoint tests use $F(q)\sim q^p$ at zero, slow growth at
infinity and $F(q)\ge F(1)>0$ for $q\ge1$.
\end{proof}

The profile at time $h$ is
\[
 K_{n,h}(x)=h^n(-\Delta)^n J\nabla G_h(x)
     =h^{-3/2}K_{n,1}(x/\sqrt h).
\]
Thus its $L^1$, $L^\infty$ and gradient $L^1$ norms are bounded
respectively by $C_n h^{-1/2}$, $C_n h^{-3/2}$ and $C_n h^{-1}$.
For $1-p<s<1$ with $s\ge1/2$ these estimates imply
\begin{equation}\label{eq:heatbound}
 \int |K_{n,h}(x-y)|\,|f(y)|\dd y
   \le C_n\min\{h^{-1/2}\linf f,h^{-3/2}\norm f_1\}
   \le C_n h^{-s}(\linf f+\norm f_1).
\end{equation}
On the left of \eqref{eq:heatbound} the integration is over $\R^2$.
On integrating in $h$, \eqref{eq:mellin} gives absolute convergence.
For Schwartz $f$ the Fourier pairing can also be integrated absolutely
in $h$ by \eqref{eq:law}, using $|\xi|P(|\xi|^2)|\widehat f(\xi)|$.
This proves the agreement with \eqref{eq:fourier} including the sign.

At a single logarithm there is also a useful elementary check.
Since $P(q)=\int_0^1(1+vq)^{-1}\dd v$,
\[
 \dd\mu(h)=\int_0^1 \e^{-h/v}\frac{\dd v}v\,\dd h,\qquad n=0 .
\]
Its moment $\int h^{-1/2}\dd\mu=2\sqrt\pi$ controls the entire velocity
kernel in $L^1$. For general powers \eqref{eq:mellin} shows exactly
why this choice of moment stops working at $p=1/2$.

%% file: 03-local.tex
\section{Classical solutions on the plane}\label{sec:local}

\begin{proposition}\label{prop:local}
For $p\ge0$ and either family there is a unique maximal smooth
solution with the regularity specified in Section~\ref{sec:intro}.
If $T_*<\infty$, then $\limsup_{t\uparrow T_*}M(t)=\infty$.
On every compact subinterval of existence the flow preserves area,
$\theta(t)$ is the transport of $f$, and all the integrals
$\int|\theta(t)|^a$ for $a>0$ and all superlevel measures
$|\{|\theta(t)|>b\}|$ for $b>0$ are constant.
\end{proposition}

\begin{proof}
Let $K$ denote the kernel of Lemma~\ref{lem:annular}, with $K_E$ used at
$p=0$. Split it by a smooth cutoff equal to one on $B_1$ and supported
on $B_2$. The inner part is integrable and every derivative of the
outer part is bounded. Consequently, for $k\ge0$,
\begin{equation}\label{eq:soft}
 \linf{D^k V_m g}\le C_k(\linf{D^k g}+\norm{g}_1).
\end{equation}
Here $D^0g=g$. Derivatives fell on the scalar for the first part and on
the kernel, including the cutoff, for the second. The velocity is
divergence free by \eqref{eq:fourier}. Thus a smooth velocity of this
form with bounded speed and Lipschitz seminorm on a compact interval
generates a global-in-space flow of smooth diffeomorphisms. Its
Jacobian determinant is one by the variational equation. Composition
with the inverse flow solves the linear transport problem, proving the
conservation assertions once a solution has been constructed.

Start with $\theta^0(t)=f$ and transport $f$ to $\theta^{j+1}$ by
$u^j=V_m\theta^j$. The common mass norm and amplitude give a common
speed $U$ by \eqref{eq:soft}. Choose $B=2(1+\gradsize(f))$. The
inductive hypothesis $\sup_t\gradsize(\theta^j(t))\le B$ gives
\[
 \gradsize(\theta^{j+1}(t))\le
 \gradsize(f)\exp\!\big(C_1(\norm f_1+B)t\big).
\]
Choose the time $T>0$ so that the exponential is at most two.
This gives a uniform first derivative bound and a common bound on
$\norm{\nabla\theta^j(t)}_1$ by the same variational estimate and the
area formula.

For $k\ge2$ assume all lower derivatives bounded. In the equation for
$D^k\theta^{j+1}$ the highest derivatives occur only in the products of
$Du^j$ with $D^k\theta^{j+1}$ and $D^ku^j$ with $\nabla\theta^{j+1}$,
with fixed contractions of tensor indices. Thus
$H^j_k=\linf{D^k\theta^j}$ satisfies
\[
 H^{j+1}_k(t)\le H^0_k+C_k\int_0^t
        (1+H^{j+1}_k(s)+H^j_k(s))\dd s.
\]
Apply Gronwall's inequality to the maximum over indices through any
finite cutoff. This proves a bound independent of the cutoff on the
same interval. The inverse characteristics move points by at most $UT$.
All their derivatives of positive order are bounded uniformly, by
successive differentiation of the backward equation and
\eqref{eq:soft}. The chain rule applied to $f$ along these inverse
maps now gives all weighted spatial bounds, since
$1+|x|\le(1+C UT)(1+|X(0;t,x)|)$ for the backward characteristic
$X(s;t,x)$.

Put $E_j=\norm{\theta^{j+1}-\theta^j}_{L^1\cap L^\infty}$, with the
sum norm. For $j\ge1$ the difference is transported by $u^j$ with
zero initial value and source
$-(u^j-u^{j-1})\cdot\nabla\theta^j$. Hence by \eqref{eq:soft},
\[
 E_j(t)\le C\int_0^t E_{j-1}(s)\dd s .
\]
Iteration gives a summable factorial bound. Spatial derivatives
are equicontinuous in time by the transport equations, locally
uniformly in space. Compactness on bounded sets, the weighted bounds
with arbitrarily large weight, and uniqueness of the uniform limit
give convergence in every spatial Schwartz seminorm, uniformly in
time. Passing to the integral equation gives a single time derivative
with the same spatial regularity. Iterating the equation gives joint
smoothness since \eqref{eq:soft} also applies to time derivatives
of the input. Applying the difference estimate to two solutions gives
uniqueness on common intervals and continuous dependence in the
Schwartz topology by the same compactness argument. The choice of
$T$ uses only the mass norm and initial slope. Restarting proves the
continuation assertion.
\end{proof}

If $R$ is reflection in a coordinate axis, then
$V_m(-g\circ R)=R(V_mg)\circ R$ by the orthogonal identity in the
proof of Lemma~\ref{lem:annular}. By uniqueness, oddness in either
coordinate is preserved and the corresponding velocity component
vanishes on that axis. With both symmetries the axes and quadrants
are invariant under the flow. In particular $x_1x_2 f(x)\ge0$ propagates
and $u(t,0)=0$.

\begin{lemma}\label{lem:comparison}
If $f,g\in\calA$ have smooth solutions $(\theta,u),(\eta,v)$, respectively,
on $[0,T]$ and $[0,S]$ with $S\le T$, then
\begin{equation}\label{eq:uniformComparison}
 \linf{\eta(t)-\theta(t)}
    \le \exp(C_R B t)\linf{g-f},\qquad t\le S ,
\end{equation}
where $B=\sup_{[0,T]} M(t)$ refers only to $\theta$.
One can choose $R$ depending only on $T$ and the law.
\end{lemma}

\begin{proof}
Both solutions have mass norm at most $16$ and amplitude at most one.
By \eqref{eq:soft} there is a common speed $U$. Their supports lie in
$[-R,R]^2$ with $R=2+UT$. The difference of velocities is bounded by
$C_R\linf{\eta-\theta}$ by \eqref{eq:soft}. Along the flow of $v$ the
derivative of $\eta-\theta$ is $(u-v)\cdot\nabla\theta$.
Integrate and apply Gronwall's inequality.
\end{proof}

%% file: 04-time.tex
\section{The continuation clock}\label{sec:time}

\subsection{Summation and the Osgood test}
For $p>0$, \eqref{eq:dyadic} gives the estimates
\begin{equation}\label{eq:banddu}
 \linf{DK_j*g}\le C m(2^j)
       \min\{\linf g,2^{-j}\gradsize(g)\}.
\end{equation}
Use the $L^1$ bounds on $DK_j$ and $K_j$, respectively, transferring
the derivative to the scalar in the second estimate. Equivalently,
one can subtract the center value inside $DK_j*g$, since the derivative
has integral zero. For $j<0$ sum $C2^{2pj}A$. For $0\le j\le j_*$
sum $C A m(2^j)$, where $j_*$ is the least nonnegative integer with
$2^{j_*}\ge\gradsize(g)/A$. For $j>j_*$ sum
$C A m(2^{j_*})2^{j_*-j}(1+j-j_*)^p$ by \eqref{eq:moderate}.
Thus
\begin{equation}\label{eq:lip}
 \linf{D V_m g}
 \le C_m A F_m(L_A(g))\le C'_m A P_m(L_A(g)).
\end{equation}
Here and below $A>0$ can be any upper bound on $\linf g$.
For the comparison with $F_m$, monotonicity makes the sum below
$j_*$ comparable up to constants to one plus the integral of $N$ over
$[0,j_*\log 2]$. The last half of this interval gives the lower
bound for $F_m(L)\asymp L N(L)\asymp P_m(L)$ at $L\ge1$.
The case $p=0$ instead costs $C2^{2j}\norm g_1$ at $j<0$ by
\eqref{eq:dyadic}, giving $C(\norm g_1+A L_A(g))$ in total.

\begin{proof}[Proof of Theorem~\ref{thm:continuation}]
Take $A\ge\linf f$, $A>0$. Along characteristics the gradient is
a covector transported by the inverse differential of the flow.
Here we use the operator norm induced by $|\cdot|_\square$ for $Du$,
namely the largest absolute row sum. Its dual acts on the scalar
gradient with the $\ell^1$ norm.
In particular $M(t)\le M(s)\exp\int_s^t\linf{Du(v)}\dd v$ for $s<t$
and the reverse comparison holds with the same exponential. Hence
$L(t)=L_A(\theta(t))$ is locally absolutely continuous and satisfies
\[
 |L'(t)|\le\linf{Du(t)}\le C_m A P_m(L(t))\quad\text{a.e.}
\]
for positive powers. A constant scalar has constant $L$ and needs no
logarithmic differentiation. For $p=0$ the estimate at the end of
the preceding paragraph gives a linear upper bound in $L$ depending
on the conserved mass norm. It gives global existence by
Proposition~\ref{prop:local}.

For $p>0$, separation of variables gives
\begin{equation}\label{eq:sep}
 \left|\int_{L(s)}^{L(t)}\frac{\dd z}{P_m(z)}\right|\le C_m A|t-s|.
\end{equation}
The tail integral for $\mone_p$ is $L^{-p}/p$.
For $\mtwo_p$ put $y=1+\log z$ to get
$\int_{1+\log L}^\infty y^{-p}\dd y$. It diverges for $p\le1$ and
equals $(1+\log L)^{1-p}/(p-1)$ otherwise. Equivalently
$\int_4^\infty F_m(z)^{-1}\dd z<\infty$ exactly for the positive
single powers and the double powers above one, with divergence
also for the Euler endpoint. Along any sequence tending to a finite
maximal time with $M$ unbounded, \eqref{eq:sep} would force a finite
tail. This proves the global conclusion in the divergent case.
In the other cases send the upper limit to infinity along such a
sequence and use the computed integrals. This gives the second part
of \eqref{eq:life} after absorbing the exponent-dependent factor.
The first part follows on setting $s=0$ at the beginning of the
comparison. These estimates also imply that $M(t)\to\infty$ if
$T_*<\infty$.
\end{proof}

\subsection{Small perturbations at bounded slope}

\begin{proposition}\label{prop:stable}
Let $p>0$ and fix $f\in\calA$ with a smooth solution on $[0,T]$.
Fix $K\ge1$. For all $g\in\calA$ with $\gradsize(g)\le K$ sufficiently
close to $f$ in $L^\infty$, the corresponding solution exists through
$T$ and has slope bounded by a constant independent of $g$.
As $\linf{g-f}\to0$ within this class,
\[
 \sup_{0\le t\le T}\big(\linf{\eta(t)-\theta(t)}
              +\norm{v(t)-u(t)}_{C_b^1}\big)\to0 .
\]
\end{proposition}

\begin{proof}
Let $B=\sup_{[0,T]}M(t)$ and
$D=1+K\exp((1+\sup_{[0,T]}\linf{Du})T)$.
While $\gradsize(\eta)\le D$, use \eqref{eq:uniformComparison}
and apply \eqref{eq:lip} to $g_t=\eta(t)-\theta(t)$ with amplitude
bound $a=\exp(C_R BT)\linf{g-f}$ and slope bound $D+B$.
When $a>0$ the resulting derivative bound is at most
\[
 C_m a\,P_m\big(1+\log\max(1,(D+B)/a)\big),
\]
which tends to zero. For $a=0$ uniqueness suffices.
Once this bound is below one, transport gives
$\gradsize(\eta(t))\le D-1$ up to any potential first time of
equality with $D$. Such a time is therefore excluded. Continuation
gives the whole interval, and \eqref{eq:soft} for the bounded supports
handles the undifferentiated velocities.
\end{proof}

\begin{lemma}\label{lem:window}
For either positive power and a smooth field of slope at most $B>0$,
\[
 \sup_{|x-y|_\square\le R}|D V_m g(x)-D V_m g(y)|
 \le C_m B R\,P_m(1+\log(2/R)),\qquad 0<R\le2 ,
\]
provided $g$ is Schwartz.
\end{lemma}
\begin{proof}
For $|h|_\square\le R$, the difference $g(\cdot+h)-g$ has amplitude
at most $BR$ and slope at most $2B$. Apply \eqref{eq:lip} and use
translation invariance.
\end{proof}

%% file: 05-strain.tex
\section{Mixed derivatives and angular strain}\label{sec:strain}

\subsection{The exact sign at small radii}

Define
\begin{equation}\label{eq:h}
 h_*(r)=-k'(r)/r,\qquad
 H(x)=x_1x_2 h_*(|x|),\qquad r>0,\quad x\ne0.
\end{equation}
We assign the value zero to $H(0)$. Since $K_1=x_2 k(|x|)$, we have
$-\partial_1K_1=H$ off zero. Evaluate \eqref{eq:asymK} for $K_2$
and its first two horizontal derivatives on the positive horizontal
axis. Using $k(r)=-K_2(r,0)/r$ gives
\begin{equation}\label{eq:hr}
 h_*(r)=\frac{m(1/r)}{\pi r^4}(1+O(1/\log(1/r))),\qquad
 \frac{r h_*'(r)}{h_*(r)}\longrightarrow-4 .
\end{equation}
The first error has the additional factor of Lemma~\ref{lem:annular}
for $\mtwo_p$. In particular $H$ has the sign of $x_1x_2$ throughout
a punctured disk, even at arbitrarily small angles with an axis.
For the single logarithm positivity of the radial factor holds at
every distance, by the order zero representation and the formula
for $J\nabla G_h$.

\begin{proposition}\label{prop:mixed}
For each positive power in \eqref{eq:families} there is a bounded
$d:(0,\infty)\to\R$ with $d(q)\to1$ as $q\to\infty$ such that
\begin{equation}\label{eq:angular}
 H(z)=\frac{z_1z_2 q^2}{16\pi}\,m(\sqrt q)\,d(q),
 \qquad q=4/|z|^2.
\end{equation}
For every Schwartz $g$ with $g(0)=0$,
\begin{equation}\label{eq:mixed}
 -\partial_1(V_m g)_1(0)=\int_{\R^2} H(z)g(z)\dd z ,
\end{equation}
and this integral is absolutely convergent.
\end{proposition}
\begin{proof}
Take $d(4/r^2)=\pi r^4 h_*(r)/m(2/r)$. The estimates
\eqref{eq:globalK} and \eqref{eq:hr} give the bound and the limit.
In \eqref{eq:mixed} first put the derivative on $g$. Integration by
parts outside a disk of radius $\rho$ costs a boundary term bounded
by $C\rho m(1/\rho)\gradsize(g)$ because $g(0)=0$. This tends to
zero. Near zero the absolute radial integral is bounded by a
constant times $\int_0^1 m(1/r)\dd r<\infty$, using the same
vanishing. At infinity we have $|H(z)|\le C|z|^{-2-2p}$.
\end{proof}

\subsection{An independent heat proof of the limiting coefficient}

The argument here records the signed calculation used in Lean.
For $q>0$ let $\nu_q$ be the image of $q\mu/F(q)$ under $h\mapsto hq$.
Equation \eqref{eq:law} gives
\begin{equation}\label{eq:rescale}
 \int t^n\e^{-vt}\dd\nu_q(t)=\frac{F(qv)}{v^{n+1}F(q)},\qquad v>0 .
\end{equation}
Let $w_n(t)=t^n/(1+t)^{n+2}$. For every nonnegative integer $b$,
\begin{align*}
 \int w_n(t)\e^{-bt}\dd\nu_q(t)
 &=\frac1{(n+1)!}\int_0^\infty
       \frac{v^{n+1}\e^{-v}F(q(v+b))}{(v+b)^{n+1}F(q)}\dd v\\
 &\longrightarrow \frac1{n!}\int_0^\infty w_n(t)\e^{-bt}\dd t .
\end{align*}
Indeed $F(q(v+b))/F(q)\to1$ pointwise, and this ratio is at most
$\max(1,(v+b)^p)$ by the same concavity argument as above.
The last equality of the limiting expressions follows by integrating
$t^n\e^{-(v+b)t}$ first. In particular the total weighted masses are
bounded. Approximation by polynomials in $\e^{-t}$ now proves
\begin{equation}\label{eq:test}
 \int w_n(t)\phi(t)\dd\nu_q(t)\longrightarrow
       \frac1{n!}\int_0^\infty w_n(t)\phi(t)\dd t
\end{equation}
for every continuous $\phi$ with finite limits at both ends of the
positive half-line. To see this, extend $x\mapsto\phi(-\log x)$
continuously to $[0,1]$ and bound both approximation errors by the
uniform error times the respective masses.

For $z\ne0$ and $q=4/|z|^2$,
\begin{equation}\label{eq:profile}
 -\partial_1(K_{n,h})_1(z)=
  \frac{z_1z_2 q^3}{16\pi}R_n(hq),\quad
 R_0(t)=t^{-3}\e^{-1/t},\quad R_{n+1}=nR_n-t R'_n .
\end{equation}
This follows by differentiating the Gaussian at order zero, then
using $K_{n+1,h}=nK_{n,h}-h\partial_h K_{n,h}$. Each $R_n$ is
$R_0$ times a polynomial in $1/t$. Thus $R_n/w_n$ tends to zero at
both ends and integration by parts gives
$\int_0^\infty R_{n+1}=(n+1)\int_0^\infty R_n$.
Since $\int R_0=1$, \eqref{eq:test} implies
\[
 d(q)=\int R_n(t)\dd\nu_q(t)\longrightarrow1 .
\]
The same uniform bound on the weighted mass for all $q>0$ proves
boundedness of this formula. Differentiation inside the heat integral
away from zero is justified by Gaussian decay at small heat times
and the factor $h^{-2}$ at large times, using \eqref{eq:mellin}.
For the pairing with $g(0)=0$, at $h\le1$ use
$\int |z|\,|DK_{n,h}(z)|\dd z\le C h^{-1/2}$, and at $h\ge1$ use
$\norm{DK_{n,h}}_1\le C h^{-1}$. Both are dominated in the required
ranges by $C h^{-s}$ for $\max(1-p,1/2)<s<1$. This verifies the
exchange of integrals. In particular \eqref{eq:angular} does not
require an assertion that $R_n$ has a fixed sign for $n>0$.

\subsection{The leading angular constant}

For $p>0$ the angular calculation also gives an upper bound without
reflection assumptions. Denote Euclidean operator norms by
$|\cdot|_{\rm op}$ and put $\mathrm{Sym}\,B=(B+B^\top)/2$.
For a nonzero Schwartz field $g$, set
$D=\sup g-\inf g$ and $\ell=\max(1,\log(\linf{\nabla g}/D))$,
using the Euclidean length of the gradient.

\begin{proposition}\label{prop:sharp}
For $p>0$ and $u=V_mg$,
\begin{equation}\label{eq:angular-upper}
 \sup_x|\mathrm{Sym}\,Du(x)|_{\rm op}
 \le\frac{D}{\pi}\int_0^\ell N(s)\dd s+C_m D N(\ell).
\end{equation}
In particular every smooth solution with finite $T_*$ satisfies,
at all sufficiently late times,
\begin{equation}\label{eq:sharp-life}
 \int_{\ell(t)}^\infty\frac{\dd z}{A_D(z)}
 \le T_*-t+\frac{C_m}{D\,\ell(t) N(\ell(t))},\qquad
 A_D(z)=\frac D\pi\int_0^z N(s)\dd s .
\end{equation}
For $m=\mone_p$ this implies
\begin{equation}\label{eq:single-limit}
 \liminf_{t\uparrow T_*}(T_*-t)(\log M(t))^p
       \ge\frac{\pi(1+p)}{2^p p D}.
\end{equation}
\end{proposition}

\begin{proof}
For a Euclidean unit vector $e$ use coordinates with axes $e,Je$
centered at $x$. Bound $-e^\top Du(x)e$. In the disk of radius
$\rho=\exp(-\ell)$ use the derivative of $g$, at cost
$C\linf{\nabla g}\rho m(1/\rho)\le C D N(\ell)$, by
\eqref{eq:globalK} and \eqref{eq:moderate}. Transfer the derivative
to the kernel outside, paying at most $C D N(\ell)$ on the boundary,
since $\linf g\le D$. At $r\ge1$ the derivative is integrable.
At $\rho\le r\le1$ the kernel is given by \eqref{eq:h} in the chosen
coordinates. On each circle subtract $(\sup g+\inf g)/2$, whose
integral against $z_1z_2$ vanishes. The angular integral of
$|\cos\phi\sin\phi|$ over a full turn is two. This gives the first
term of \eqref{eq:angular-upper}. By \eqref{eq:hr} the error in the
radial integral is bounded by $C D$ times
\[
 1+\int_2^{\max(2,\ell)}
 \begin{cases}
  N(s)/s & (m=\mone_p),\\
  N(s)/(s(1+\log s)) & (m=\mtwo_p)
 \end{cases}
 \dd s\ \le C_m N(\ell).
\]
The same bound applies to the opposite sign of the quadratic form,
so the spectral characterization of the symmetric norm gives
\eqref{eq:angular-upper}.

In the Euclidean squared-gradient equation only $\mathrm{Sym}\,Du$
contributes. Consequently
$\ell'\le A_D(\ell)+C_m D N(\ell)$ almost everywhere.
The oscillation $D$ is preserved by transport. Integrating to the
maximal time and using $A_D(z)\asymp DzN(z)$ for $z\ge1$ bounds the
difference between the two tail integrals by
$C_m\int_\ell^\infty (Dz^2N(z))^{-1}\dd z$. This proves
\eqref{eq:sharp-life}. Since
$A_D(z)\sim D2^p z^{1+p}/(\pi(1+p))$ for the single powers, and
$\ell(t)=\log M(t)+O_f(1)$ at large gradients,
\eqref{eq:single-limit} follows.
\end{proof}

The leading coefficient in \eqref{eq:angular-upper} can be reached
as a spatial estimate. Let $b_0$ be a fixed smooth transition from
zero on $(-\infty,0]$ to one on $[1,\infty)$ with $0\le b_0\le1$,
and set
\begin{equation}\label{eq:profiles}
 h_M(y)=b_0(My)b_0(2-y),\quad
 a_M(y)=h_M(y)-h_M(-y),\quad
 f_M(x)=a_M(x_1)a_M(x_2),\qquad M\ge2 .
\end{equation}
The subscript $M$ in this display denotes inverse width.
The actual slope lies between $M$ and $C M$. Indeed $a_M(1/M)=1$,
$a_M(0)=0$, and the differentiated profile is bounded by $C M$.
The oscillation is two. On a circle of radius $r\in[1/M,1]$ the
only loss from the signed constant pattern occurs where
$|\sin\phi|$ or $|\cos\phi|$ is smaller than $1/(Mr)$.
The lost weighted angular integral is $O((Mr)^{-2})$. Its radial
cost is $O(m(M))$. Below $1/M$ use the slope bound, and beyond one use
absolute convergence. Formula \eqref{eq:mixed} yields
\begin{equation}\label{eq:instant}
 -\partial_1(V_m f_M)_1(0)=\DQ(\log M)+O_m(m(M)).
\end{equation}
Attainment at a single time does not give a persistent estimate.

%% file: 06-growth.tex
\section{Growth along the solution}\label{sec:growth}

\subsection{A deficit that survives transport}

For $s>0$ write $Q_s=[0,s]^2$. Fix an inverse width $M_0\ge2$ and
a finer inverse width $M_1\ge M_0$. With \eqref{eq:profiles} set
\begin{equation}\label{eq:data}
 b=M_1^{-1},\qquad \lambda=M_0 b,\qquad
 f=(1-\lambda)f_{M_0}+\lambda f_{M_1} .
\end{equation}
For the formal construction take $M_0=2^{4n+3}$ and $M_1=2^J$.
The transition in that construction is Mathlib's smooth transition,
which also has the properties used in \eqref{eq:profiles}.
In either case $f\in\calA$ and, for an absolute constant $C$ once
the transition is fixed,
\begin{align}
 f(b,b)&\ge M_0 b,\qquad M_0\le M=\gradsize(f)\le C M_0,
       \label{eq:slope-data}\\
 \int_{Q_1}(1-f)\dd x&\le 2/M_0 .\label{eq:deficit}
\end{align}
Indeed the value of $f_{M_1}$ at the marker is one and the other component
is nonnegative there. Compare with $(0,b)$ for the lower slope bound.
Each summand has slope bounded by a constant times $M_0$.
The deficit vanishes outside two strips of width $1/M_0$ in $Q_1$
and is at most one inside.

\begin{lemma}\label{lem:square}
There is $\tau>0$ depending only on $m$ such that, at every smooth
time $t\le\tau$ for \eqref{eq:data},
\begin{equation}\label{eq:persist}
 \int_{Q_{1/2}}(1-\theta(t,x))\dd x\le2/M_0 .
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:soft} fix a speed bound $U>0$ for mass norm at most $16$
and amplitude at most one. Set $\tau=1/(2U)$. For a given such $t$,
integrate the nonnegative transported function $1-\theta$ over
$Q_{s(v)}$ where $s(v)=1/2+U(t-v)$ for $0\le v\le t$.
On the axes the normal velocity vanishes. On each of the two other
sides the derivative of the integral contributes
$\int (s'(v)-u\cdot n)(1-\theta)$, where $n$ is the outer normal.
These terms are nonpositive. Since $s(0)\le1$, \eqref{eq:deficit}
proves \eqref{eq:persist}.
\end{proof}

\begin{proposition}\label{prop:supply}
Uniformly for all $M_1\ge M_0$ and all smooth times $t\le\tau$,
\begin{equation}\label{eq:center}
 -\partial_1u_1(t,0)\ge
        \DQ(\tfrac12\log M_0)-C_m N(\log M_0).
\end{equation}
\end{proposition}
\begin{proof}
Choose $r_0\in(0,1/2)$ such that $h_*>0$ on $(0,r_0]$.
The scalar is odd across each axis and nonnegative in the first
quadrant. In \eqref{eq:mixed} the entire disk of radius $r_0$
therefore contributes nonnegatively. The part outside this disk
costs at most $C_m\norm{\theta(t)}_1$. Restrict the lower bound
inside the disk to $M_0^{-1/2}\le r\le r_0$ for large $M_0$.
The full signed constant pattern gives
$\DQ(\tfrac12\log M_0)+O_m(N(\log M_0))$
by the angular integration of Proposition~\ref{prop:sharp}.
On this annulus $\sup |H(z)|\le C_m M_0 N(\log M_0)$, where $H(z)$
is the kernel in \eqref{eq:h}. The loss from replacing the pattern
by $\theta$ is at most this supremum times $8/M_0$, by
\eqref{eq:persist} and reflection. This proves \eqref{eq:center}.
For bounded $M_0$ enlarge the constant.
\end{proof}

There is a useful version with rectangles only. Take $M_0=2^{4n+3}$.
For $n\le j<2n$ put $w=2^{-j-1}$ and use the disjoint squares
$(w,2w)^2$. Each lies in $Q_{1/2}$ and has integral of $\theta$ at
least $w^2/2$, since $2/M_0\le w^2/2$ even on the smallest square.
There $q\ge1/(2w^2)$ and $z_1z_2\ge w^2$. For $n$ large,
$d(q)\ge1/2$. Formula \eqref{eq:angular} gives a contribution of at
least $m(2^n)/(256\pi)$ per square. The possible negative contribution
outside the sign disk costs a fixed multiple of the mass norm,
paid once. This gives
\begin{equation}\label{eq:block}
 -\partial_1 u_1(t,0)\ge 2d_n,\qquad d_n=\frac{n\,m(2^n)}{1024\pi}
\end{equation}
for all sufficiently large $n$, uniformly in the fine width.
This version requires no rate in $d(q)\to1$.

\subsection{Observations before a possible loss of smoothness}

\begin{proof}[Proof of Theorem~\ref{thm:records}]
Fix $\eps\in(0,1)$. Write $D_0=\DQ(\tfrac12\log M_0)$,
$d=(1-\eps/2)D_0$ and $\sigma=\eps D_0/4$. Since
$N(\log M_0)=o(D_0)$, Proposition~\ref{prop:supply} gives central
compression at least $d+\sigma$ for large $M_0$.
Fix the trial bound $B_*=M_0\e^{d\tau}$.
By Lemma~\ref{lem:window} choose $R>0$ such that, whenever the
slope is at most $B_*$, the horizontal compression
$a(t,x)=-\partial_1u_1(t,x)$ differs from $a(t,0)$ by at most
$\sigma$ on $|x|_\square\le R$. Only now choose $M_1$ large enough
that
\begin{equation}\label{eq:core}
 b\exp((d+2\sigma)\tau)<R .
\end{equation}
All parameters are independent of the observation time $T\in(0,\tau]$.

If $T\ge T_*(f)$, some earlier smooth time has slope above $B_*$
by Proposition~\ref{prop:local}. The same conclusion suffices if
the solution exists through $T$ but the slope exceeds $B_*$ on
$[0,T]$. We may therefore suppose it stays below or at the bound
throughout this interval.

Let $(X(t),Y(t))$ be the characteristic from $(b,b)$, stopped at the
first exit from the open square $|x|_\square<R$ or at time $T$.
The coordinates stay positive. On this segment,
\[
 \frac{X'}X=-\frac1X\int_0^X a(t,s,Y)\dd s\le-d,\qquad
 \frac{Y'}Y=\frac1Y\int_0^Y a(t,X,s)\dd s .
\]
Here $a(t,s,Y)$ means $a(t,(s,Y))$. The second identity uses
incompressibility. Both averages differ from the central value by
at most $\sigma$. At the stopping time $r$ we therefore have
\[
 X(r)\le b\e^{-dr},\qquad X(r)Y(r)\le b^2\e^{2\sigma r}.
\]
If $r<T$ then $Y(r)=R$, so \eqref{eq:core} implies
$X(r)\le b\e^{-dT}$, also true when $r=T$. Since $\theta$ vanishes
on the vertical axis, transport of the value at the marker gives
\begin{equation}\label{eq:readout}
 M(r)\ge \frac{f(b,b)}{X(r)}\ge M_0\e^{dT}.
\end{equation}
Finally $\log M=\log M_0+O(1)$ by \eqref{eq:slope-data}, so
$d\ge(1-\eps)\DQ(\tfrac12\log M)$ for large $M_0$.
The two asserted asymptotics for $\DQ(\tfrac12\log M)$ follow by
integrating $N(s)\sim(2s)^p$ or $N(s)\sim(\log s)^p$, respectively.
Choosing any one fixed $\eps$ gives \eqref{eq:growth}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:times} and Theorem~\ref{thm:single}]
Set $L_0=\log M>1$. If $M^a$ is attained at time $T$, then
\eqref{eq:sep} with $A=1$ gives
\begin{equation}\label{eq:passage}
 C_m T\ge\int_{1+L_0}^{1+aL_0}\frac{\dd z}{P_m(z)}
       \ge\frac{(a-1)L_0}{P_m(1+a)P_m(L_0)} .
\end{equation}
Indeed $P_m$ is increasing and submultiplicative on $[1,\infty)$,
using $1+\log(x y)\le(1+\log x)(1+\log y)$ there.
For the single logarithm at exponent one the integral equals
$(a-1)L_0/((1+L_0)(1+aL_0))$, at least
$(a-1)/(2(1+a)L_0)$.

For the reverse bound let $M$ run through the slopes in
Theorem~\ref{thm:records}. At sufficiently large $M$ the window
\[
 T=\frac{(a-1)L_0+\log C}{c P_m(L_0)}
\]
is positive and at most $\tau$, since $P_m(L_0)/L_0\to\infty$.
The gradient reaches $M^a$ by a smooth time in this window.
Continuity of the slope follows from continuity in the Schwartz
topology. The first such time is thus positive, with equality at that
time and strict inequality at all earlier times. For each fixed $a$
increase the initial scale until $\log C\le(a-1)L_0$.
This proves also the upper bound with $C_m(a-1)L_0/P_m(L_0)$.
\end{proof}

\subsection{Persistence up to a fixed smooth time}

\begin{proposition}\label{prop:persist}
Fix $\eps\in(0,1)$. For all sufficiently large $M_0$, take any
$0<T\le\tau$ such that the single coarse profile $f_{M_0}$ has a
smooth solution through $T$. Then for every sufficiently large $M_1$
the data \eqref{eq:data} have a smooth solution through $T$ and satisfy
\begin{equation}\label{eq:pointwise}
 M(t)\ge\frac M C\exp\!\left((1-\eps)t\DQ(\tfrac12\log M)\right)
 \qquad(0\le t\le T).
\end{equation}
The lower threshold for $M_1$ may depend on the coarse solution
through $T$. The threshold for $M_0$ is independent of $T$.
\end{proposition}

\begin{proof}
Fix a coarse solution and use \eqref{eq:slope-data}. As $M_1\to\infty$
the data converge uniformly to $f_{M_0}$ with slopes bounded by
$C M_0$. Proposition~\ref{prop:stable} gives existence on $[0,T]$
and uniform bounds $D$ and $L$ on the scalar slopes and velocity
Lipschitz seminorms, respectively. Use $D$ in Lemma~\ref{lem:window}
to choose $R$ as in the proof of Theorem~\ref{thm:records}. The
constants $D,L,R$ do not depend on $M_1$ once it is large enough.
Take $b\e^{LT}<R$. Since the origin is stationary,
$|(X(t),Y(t))|_\square\le b\e^{Lt}<R$ throughout. Hence
$X(t)\le b\e^{-dt}$ throughout. Apply the comparison with the
vertical axis at each time as in \eqref{eq:readout}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:alternative}]
Write $T_n=T_*(f_{2^{4n+3}})$. If $\limsup_n T_n>0$, take
$\tau_0\in(0,\tau]$ strictly smaller than this upper limit. Apply
Proposition~\ref{prop:persist} at $T=\tau_0$ on the unbounded
subsequence with $T_n>\tau_0$. Otherwise $T_n\to0$ and for each
$\eta>0$ all sufficiently large $n$ have $0<T_n<\eta$.
Proposition~\ref{prop:local} and Theorem~\ref{thm:continuation}
give a genuine loss of smoothness in that case. In the global range
all $T_n$ are infinite and we can take $\tau_0=\tau$.
\end{proof}

%% file: 13-steady.tex
\section{Two-sided growth from an equilibrium on the plane}\label{sec:steady}

In this section $m(r)=\log(1+r^2)$, $V=V_m$. The low frequency part
of this exact law is useful. Its stream kernel is an integrable
probability density. With $G_h(x)=(4\pi h)^{-1}\exp(-|x|^2/(4h))$, put
\begin{equation}\label{eq:boundedstream}
 \mathcal G=\int_0^1\int_0^\infty \e^{-t} G_{st}\dd t\dd s,\qquad
 \mathcal P g=\mathcal G*g.
\end{equation}
Indeed $\int_0^1(1+sq)^{-1}\dd s=\log(1+q)/q$ for $q>0$, with limit
one at $q=0$. Also $K=J\nabla\mathcal G$ in distributions and
$\norm K_1\le4\sqrt\pi$, using
$\norm{J\nabla G_h}_1\le2h^{-1/2}$. For a vector kernel we integrate
the pointwise maximum norm. Thus for every bounded measurable $g$,
$\mathcal P g\in C_b^1$ and $J\nabla\mathcal P g=K*g$. This follows
also directly by translation continuity of both kernels in $L^1$.
We use this convolution to define $Vg$ without a decay assumption.

\subsection{An order-preserving stream equation}

\begin{proposition}\label{prop:steady}
For all small $r>0$ there is a smooth $g$ with bounded derivatives
of every order, odd in each variable, $0\le g\le1$ in the first
quadrant, and
\begin{equation}\label{eq:boundedsteady}
 Dg\,Vg=0,\qquad g=1\ \text{on }[r,\infty)^2,\qquad
 g=0\ \text{on }\{|x|\le c_0 r\},\qquad
 \gradsize(g)\le\frac{C}{r^2\log^2(1/r)} .
\end{equation}
The constants $C,c_0>0$ are independent of $r$. Writing $l=\log(1/r)$,
\begin{equation}\label{eq:steadystrain}
 -\partial_1(Vg)_1(0)=\frac{2}{\pi}l^2+O(l).
\end{equation}
\end{proposition}

\begin{proof}
Write $Q=(0,\infty)^2$. For $x\in Q$ and any bounded odd-odd $v$,
\begin{equation}\label{eq:fold}
 (G_h*v)(x)=\int_Q G_h(x-y)
    (1-\e^{-x_1 y_1/h})(1-\e^{-x_2 y_2/h})v(y)\dd y .
\end{equation}
This identity follows by changing variables in the three reflected
quadrants. It gives order preservation on $Q$ and the convolution
preserves both odd symmetries.

Suppose $0\le v\le1$ in $Q$ and $v=1$ on $[r,\infty)^2$. If
$x_1,x_2\ge r$ and $r^2\le h\le1$, take
$y\in x+[\sqrt h,2\sqrt h]^2$. Each parenthesis in \eqref{eq:fold}
is at least $c r/\sqrt h$ and the Gaussian has a fixed mass there.
Thus $(G_h*v)(x)\ge c r^2/h$. Integrating on $r^2\le t\le1$ and
$r^2/t\le s\le1$ shows that
\begin{equation}\label{eq:foldlower}
 \mathcal P v(x)\ge c_1 r^2 l^2\quad (x_1,x_2\ge r).
\end{equation}
On the other hand, for $|x|=\rho\le1/2$ each one-dimensional
reflected Gaussian has mass at most $C\min(1,\rho/\sqrt h)$ on
the positive ray. Indeed its integral is the Gaussian integral on
$[-x_i,x_i]$ when $x_i\ge0$. The product bound and reflection give
\[
 |\mathcal P v(x)|\le C\int_0^\infty\e^{-t}\int_0^1
    \min(1,\rho^2/(st))\dd s\dd t
    \le C\rho^2(1+\log^2(1/\rho)).
\]
For the last step split at $t=\rho^2$ and $t=1$, using
$(\rho^2/t)(1+\log(t/\rho^2))$ for the inner integral if $t>\rho^2$.

Choose a nondecreasing odd $C^\infty$ function $\sigma$ equal to
zero on $[-1/2,1/2]$ and to one on $[1,\infty)$. Set
$\eta=c_1 r^2 l^2$ and iterate
\[
 v_0=\operatorname{sgn}(x_1x_2),\qquad
 v_{j+1}=\sigma(\mathcal P v_j/\eta).
\]
Equation~\eqref{eq:foldlower} preserves saturation on $[r,\infty)^2$.
Since $v_1\le v_0$ on $Q$, the sequence decreases there. Its odd
extension converges everywhere to a bounded measurable $g$. Dominated
convergence gives $g=\sigma(\mathcal P g/\eta)$ pointwise. The upper
estimate for $\mathcal P g$ makes $g$ vanish for $|x|\le c_0 r$,
with $c_0$ small and absolute. The bound on $K$ gives
$\gradsize(g)\le C/\eta$, and the chain rule gives $Dg\,Vg=0$.
If $g$ has bounded continuous derivatives through order $j$, one
can differentiate $K*g$ through order $j$ on $g$. Thus
$\mathcal P g$ and then $g$ have bounded continuous derivatives
through order $j+1$. This proves the asserted regularity.

For \eqref{eq:steadystrain}, the pairing \eqref{eq:mixed} holds by
cutoff, since $g$ vanishes near zero and $DK$ is integrable at
infinity. On $2r\le |x|=\rho\le1/2$, replacing $g$ by the quadrant
sign costs at most
\[
 C\int_{2r}^{1/2}\frac{m(1/\rho)}{\rho}
           \left(\frac r\rho\right)^2\dd\rho=O(l).
\]
Indeed the angular weight $|\cos\alpha\sin\alpha|$ vanishes on
each missing axis. The interval $c_0r\le\rho\le2r$ also contributes
$O(l)$. Equations~\eqref{eq:h} and~\eqref{eq:hr} now give
$\DQ(l)+O(l)=(2/\pi)l^2+O(l)$.
\end{proof}

\subsection{Compact references with small transport error}

Choose $M$ large and take
\[
 r=\frac{B_0}{\sqrt M\log M}
\]
with $B_0$ an absolute constant large enough that \eqref{eq:boundedsteady}
gives $\gradsize(g)\le M/3$. Then $d=-\partial_1(Vg)_1(0)$ satisfies
\eqref{eq:fixedrate}, since $l=\tfrac12\log M+\log\log M-\log B_0$.
Let $\chi_R=\chi(\cdot/R)$ for a smooth even radial cutoff between
zero and one, equal to one on $|x|\le2$ and supported on $|x|\le4$.
For $R\ge1$ set $A=\chi_R g$ and $v=VA$. For all large $R$,
$A\in\calA_\infty$, $\gradsize(A)\le M/2$, and all second derivatives
are bounded by a constant depending on $M$ alone.

\begin{lemma}\label{lem:slowcut}
As $R\to\infty$, with $M$ fixed,
\[
 \norm{v-\chi_R Vg}_{C_b^1}\longrightarrow0,\qquad
 \norm{DA\,v}_{C_b^1}\longrightarrow0.
\]
In particular $Dv(0)\to\operatorname{diag}(-d,d)$.
\end{lemma}

\begin{proof}
The commutator is the integral against $K(z)$ of
\[
 (\chi_R(x-z)-\chi_R(x))g(x-z).
\]
The difference of the cutoff values is bounded by
$\min(1,C|z|/R)$. One derivative falls either on $g$ or on the
difference, in the latter case giving a bound $2C/R$. Dominated
convergence with the integrable majorant $C_M|K|$ proves the first
limit. Replace $v$ by $\chi_R Vg$ in the second. The term containing
$Dg\,Vg$ is zero, and all remaining terms are small in $C_b^1$
by the cutoff derivative estimates. The two symmetries force the
off-diagonal entries of $D(Vg)(0)$ to vanish. Its trace is zero.
\end{proof}

\begin{lemma}\label{lem:slabshadow}
Fix $M$ as above and $S>0$. Suppose $f\in C^\infty_c$, $|f|\le1$,
$\gradsize(f)\le M$ and $\linf{f-A}\le a$. For all sufficiently
large $R$ and sufficiently small $a>0$ the solution is smooth through
$S$. It has a bound on $M(t)$ depending only on $M,S$. Uniformly on
$[0,S]$,
\begin{equation}\label{eq:shadowA}
 \linf{\theta(t)-A}+\norm{u(t)-v}_{C_b^1}
       +\norm{DA\,u(t)}_{C_b^1}\longrightarrow0
 \quad\text{as }R\to\infty,\ a\to0 .
\end{equation}
\end{lemma}

\begin{proof}
For any rapid time-independent $A$ with $\gradsize(A)\le B$ and
$\linf{DA\,VA}\le b$, comparison along the actual characteristics gives
\begin{equation}\label{eq:defectestimate}
 \linf{\theta(t)-A}\le \exp(4\sqrt\pi\, B t)(a+bt).
\end{equation}
In fact the material derivative of $\theta-A$ is $-DA\,u$ and
$\linf{u-VA}\le4\sqrt\pi\,\linf{\theta-A}$. Gronwall gives the bound
without reference to a support radius.

Take $B=M$ and $D=1+M\exp((1+4\sqrt\pi M)S)$.
By Lemma~\ref{lem:slowcut}, the right side of
\eqref{eq:defectestimate} tends to zero uniformly during smooth
existence up to $S$. As long as $M(t)\le D$, apply \eqref{eq:lip}
to $\theta(t)-A$ at this small amplitude and slope bound $D+M$.
Then $\linf{Du-Dv}=o(1)$. Since $\Lip(v)\le4\sqrt\pi M$, there is
no first crossing of $D$, by the argument of
Proposition~\ref{prop:stable}. Continuation gives the whole interval.
The last term in \eqref{eq:shadowA} tends to zero by
Lemma~\ref{lem:slowcut} and the uniform second derivative bound on $A$.
\end{proof}

\subsection{Inserting an exact maximum of the derivative}

\begin{proof}[Proof of Theorem~\ref{thm:curve}]
We give the details that allow the coefficient of $M$ in
\eqref{eq:fixedcurve} to be one on both sides. The odd function
$a_0(t)=4t/(4+t^2)$ satisfies $a_0^2+(a_0')^2\le1$,
$a_0'(0)=1$ and $a_0(2)=1$. Thus $w_0(x)=a_0(x_1)a_0(x_2)$ has
gradient size at most one, by Cauchy--Schwarz. When
$|x|_\square\ge16$ the gradient has size less than $1/2$ by the
formula for $a_0$. Multiply $w_0$ by a smooth radial cutoff supported
in a fixed large ball, equal to one on $|x|_\square\le16$, with
values in $[0,1]$ and slope at most $1/2$. The result $w$ satisfies
\[
 x_1x_2w(x)\ge0,\qquad \gradsize(w)=\partial_1w(0,2)=1.
\]
With $M$ and hence $d$ fixed, let $S,\eps>0$ be given. We may
decrease $\eps$ to be smaller than $d$. Let $L$ bound the velocity
Lipschitz seminorms in Lemma~\ref{lem:slabshadow}, independently of
$R,a$ in the range of the lemma. Choose $R$ large and $a$ small
so that \eqref{eq:quiet} holds for every such solution and
\[
 \sup_t \Lip(DA\,u(t))\, S\e^{LS}\le M/2.
\]
By Lemmas~\ref{lem:slowcut} and~\ref{lem:slabshadow} and continuity
of $Dv$, after increasing $R$ and decreasing $a$ we have on a
square $|x|_\square\le b$ of positive radius
\begin{equation}\label{eq:nearlinear}
 \norm{Du(t,x)-\operatorname{diag}(-d,d)}_{\square\to\square}
       \le\eps\quad(0\le t\le S).
\end{equation}
Choose $b$ after $R$ and before specifying $f$.

Take $0<\rho<b\e^{-LS}$ small enough that $A$ vanishes on the square
$|x|_\square\le2\rho$. For sufficiently small $\alpha>0$ put
\[
 f(x)=A(x)+M\alpha\,w(x/\alpha).
\]
The added term is supported in $|x|_\square<\rho$ and has amplitude
at most $\min(a,1)$. Hence $f\in\calA_\infty$ and
$\gradsize(f)=\partial_1 f(0,2\alpha)=M$.
The solution exists through $S$ by Lemma~\ref{lem:slabshadow}.
Both axes are invariant and $u(t,0)=0$.
Write $X(t,z)$ for the position of label $z$ and
$Y(t,z)=D_z X(t,z)$. For $|z|_\square\le\rho$ the whole trajectory
stays strictly inside the square of \eqref{eq:nearlinear}. There
$\norm{Y(t,z)^{-1}}_{\square\to\square}\le\e^{(d+\eps)t}$, giving
the required upper bound along each such trajectory.

On the vertical axis $u_1=0$ and $\partial_2u_1=0$. The first row
of $Y(t,(0,2\alpha))$ is therefore
\[
 \left(\exp\int_0^t\partial_1 u_1(s,X(s,(0,2\alpha)))\dd s,\,0\right).
\]
Since $D\theta(t,X(t,z))Y(t,z)=Df(z)$, the horizontal derivative
on this particular trajectory is at least $M\e^{(d-\eps)t}$.

Finally, for a label with $|z|_\square>\rho$, the difference
$\theta-A$ vanishes initially near the label and its material
derivative is $-DA\,u$. Differentiating the integral of this
identity along the backward flow from $X(t,z)$ gives
\[
 |D(\theta(t)-A)(X(t,z))|_{\square\to\R}
   \le \int_0^t \Lip(DA\,u(s))\e^{L(t-s)}\dd s\le M/2 .
\]
Adding the derivative of $A$ bounds the slope there by $M$.
This proves \eqref{eq:fixedcurve}. Equation~\eqref{eq:nearlinear}
implies \eqref{eq:fixedorigin}.
\end{proof}

\begin{corollary}\label{cor:slowtime}
In Theorem~\ref{thm:curve} one can also impose
$\sup_{0\le t\le S}\linf{\partial_t\theta(t)}\le\eps$.
\end{corollary}
\begin{proof}
Outside the transported marker square, the last integral can be
made arbitrarily small by \eqref{eq:shadowA}. Use
$\linf{u}\le4\sqrt\pi$ and the smallness of $DA\,u$. On the
transported square, $\linf{u}$ restricted to that set is at most
$L\rho\e^{LS}$. Multiply by the upper bound in \eqref{eq:fixedcurve}
and choose $\rho$ sufficiently small before choosing $\alpha$.
\end{proof}

%% file: 14-renewal.tex
\section{Which particles can supply the strain?}\label{sec:renewal}

Here $m(r)=\log(1+r^2)$. Let $\theta$ be a smooth solution on
$[0,T)$, $0<T<\infty$, from an odd-odd Schwartz datum $f$.
In this section the signs in the open first quadrant $Q$ are arbitrary.
Fix $A\ge\max(1,\linf f)$. All the trajectories, scalar values and
velocities in the results below refer to this one solution. We use
$T$ as a comparison endpoint. The conclusions apply also on a
regular interval, in which case some of the selected sets can be empty.

\subsection{A material estimate for the product of the coordinates}

For $x\in Q$ put
\begin{equation}\label{renew:height}
 d=\min(x_1,x_2),\quad R=|x|_\square,\quad
 H(x)=1+\sum_{i=1}^2\big(2\log(1+x_i)-\log x_i\big).
\end{equation}
Thus $H\ge 1+\sum_i|\log x_i|$ and $H$ differs from
$1+\log(1/(x_1x_2))$ by a bounded amount in the unit square. In
particular $H\ge 1+\log(R/d)$. The common diagonal strain
$(-\sigma x_1,\sigma x_2)$ cancels from the derivative of
$\log(x_1x_2)$. We will measure the error in this cancellation.

For a field $g$ and $K\ge1$ consider the following test at $x$.
Write $i$ for the long coordinate and $j$ for the short one, with
either choice at a tie. If $R\le Kd$ the test passes automatically.
Otherwise require
\begin{equation}\label{renew:probe}
 R\,|g(w+z)-g(w+z_j e_j)|\le K|z|_\square
 \quad( w=R e_i+b e_j,\ 0\le b\le d,\ |z|_\square\le R).
\end{equation}
Only a difference in the long direction occurs. The whole test follows
from the two inequalities
\begin{equation}\label{renew:tangent}
 |y_i|\,|g(y+r e_i)-g(y)|\le K |r|
 \qquad (y\in\R^2,\ |y_j|\le 2|y_i|,\ r\in\R,\ i\ne j).
\end{equation}
We call the version with the cone restrictions dropped the
\emph{relative increment bound}.

\begin{theorem}\label{renew:travel}
Set $C_*=16384\e+16\sqrt\pi$. For a first-quadrant characteristic
$X$, write $H_s=H(X(s))$. Whenever the test \eqref{renew:probe}
passes at $X(s)$ for $g=\theta(s)$ and $K=\e^G$, $G\ge1$, one has
\begin{equation}\label{renew:rate}
 H_s'\le C_* A G H_s.
\end{equation}
In particular $H_s'\le C_* A H_s^2$ always. There is a constant
$B_0\ge A$ depending on $f,A$ such that for every continuous
$G\ge1$ passing this test along $X$ on $[0,t]$,
\begin{equation}\label{renew:travelbound}
 |\theta(t,X(t))|\le B_0
    \exp\left(-H_t\exp\left[-C_*A\int_0^t G(s)\dd s\right]\right).
\end{equation}
If \eqref{renew:tangent} holds throughout $[0,T)$ with
$K(s)=\e^{G(s)}$ and $\int_0^T G<\infty$, the scalar retains
positive power decay at both axes, uniformly in time.
If the relative increment bound holds on $[0,t]$, then
\begin{equation}\label{renew:expense}
 1+\log^+ M(t)\le C_f\exp\left(C_f\int_0^t G(s)\dd s\right)
\end{equation}
with $C_f$ independent of the interval and of the budget. Thus the
relative increment bound with an integrable $G$ on $[0,T)$ assures
smooth continuation across $T$.
\end{theorem}

\begin{proof}
Use heat time $h$ and write $\ell=\sqrt h$. By
Proposition~\ref{prop:heat} the velocity is the integral of
\[
 V_h g(x)=\int_{\R^2} g(x-z)\frac{(z_2,-z_1)}{8\pi h^2}
                      \e^{-|z|^2/(4h)}\dd z
\]
against $\rho(h)\dd h$, where
$\rho(h)=\int_h^\infty\e^{-v}\dd v/v$.
An equivalent integral is over $(\alpha,v)\in(0,1)\times(0,\infty)$
with $h=\alpha v$ and weight $\e^{-v}$. We will use
\begin{align}
 B_h(z)&=\frac{z_1z_2}{16\pi h^3}\e^{-|z|^2/(4h)},&
 D_h g(w)&=\int_{\R^2}g(w+z)B_h(z)\dd z.\label{renew:mixed}
\end{align}
For $\linf g\le A$ the following generous bounds follow by scaling,
separating Gaussian moments and using $q\e^{-q}\le1$ for $q\ge0$.
\[
 \linf{V_h g}\le 2A/\ell,\quad
 h\|B_h\|_1\le100,\quad
 h\int|z|_\square|B_h(z)|\dd z\le100\ell,\quad
 |B_h|\le h^{-2}.
\]
The same calculation on one more derivative gives
$\sum_i\|\partial_iB_h\|_1\le 256h^{-3/2}$. The mixed derivatives
have opposite signs in the two diagonal entries. By oddness and the
mean value theorem there are $a\in[0,x_1]$, $b\in[0,x_2]$ with
\[
 (V_hg)_1(x)/x_1=-D_hg(a,x_2),\qquad
 (V_hg)_2(x)/x_2= D_hg(x_1,b).
\]
Write $J_h=-h\sum_i(V_hg)_i(x)/x_i$. The two test points are at
distance at most $R$ in the maximum norm. Translating the kernel
and using the last derivative estimate shows that
$|J_h|\le256A\min(1,R/\ell)$. The speed bound gives
$|J_h|\le4A\ell/d$. If $R>Kd$, estimate the short-coordinate term
by subtracting $g(w+z_j e_j)$ in \eqref{renew:mixed}. Its integral
against $B_h$ vanishes. The resulting difference is bounded by
$2AK|z|_\square/R$, including $|z|_\square>R$. Estimate the long
term by speed. If $R\le Kd$, use the bound with $d$ directly. Thus
\begin{equation}\label{renew:pointwise}
 |J_h|\le 256A\min(F\ell,1,R/\ell),\qquad
 F=F(G)=\max(1,\min(\e^G/R,d^{-1})).
\end{equation}
For $F\ge1$, $FR\ge1$ the resulting heat integral satisfies
\begin{equation}\label{renew:window}
 W(F,R)=\int_0^\infty\min(F\sqrt h,1,R/\sqrt h)
                   \rho(h)\frac{\dd h}h
 \le 32\e(1+\log F)(1+\log(FR)).
\end{equation}
Indeed on $h<1$ use $\rho(h)\le 1+\log(1/h)$. Up to $F^{-2}$
the first factor in the minimum gives at most $6+4\log F$.
From $F^{-2}$ to one use $\rho\le1+2\log F$ and integrate the last
two factors to obtain at most $2(1+2\log F)(1+\log(FR))$. Above one
use $\rho(h)\le\e^{-h}$. For $F(G)$ the product of logarithmic
factors is at most $2GH$. This follows from $F\le d^{-1}$ and
$FR\le\e^G$ when $F>1$, and from $1+\log R\le H$ when $F=1$.
In all cases $FR\ge1$.

Consequently the absolute value of the sum of the two velocity
ratios is at most $16384\e A G H$. In differentiating
\eqref{renew:height} the additional terms cost at most
$4\linf{u}\le16\sqrt\pi A$, by the velocity moment. This proves
\eqref{renew:rate}. The automatic choice $G=H$ follows from
$\log(R/d)\le H$. Initially
\begin{equation}\label{renew:initial}
 |f(x)|\le B_0\e^{-H(x)}.
\end{equation}
To see this, multiply $f$ by $\prod_i(1+x_i^2)$ and integrate the
bounded mixed derivative over $[0,x_1]\times[0,x_2]$. Both axis
traces vanish and $(1+x_i)^2\le2(1+x_i^2)$.
Transport, invariance of $Q$ and integration of the logarithmic
derivative in \eqref{renew:rate} give \eqref{renew:travelbound}.
For the uniform assertion we can therefore use
$|\theta(s,x)|\le B_0\e^{-bH(x)}$, $0\le s\le t$, with
$b=\exp(-C_* A\int_0^t G)>0$.

Here is the additional argument needed for continuation. Write
$L(s)=1+\log^+ M(s)+b^{-4}$, with $\log^+ 0=0$.
A smooth component of amplitude bounded by $D>0$ and gradient
bounded by $D\e^q$, $q\ge0$, has velocity derivative bounded by
$C D(1+q)^2$. Indeed move the derivative to the scalar or the
kernel according to whether $\ell$ is less or greater than
$\e^{-q}$, and integrate as in \eqref{renew:window}, using the
integrable tail. Thus when $G(s)\ge L(s)$, the full derivative is
bounded by $C A G(s)L(s)$.
Otherwise let $w=b^{-1}L(s)^{1/4}\le\sqrt{L(s)}$. Multiply
$\theta(s)$ by smooth cutoffs removing the strips
$|x_i|\le \e^{-w}/2$, equal to one in each coordinate above
$\e^{-w}$, with derivatives $O(\e^w)$. The retained scalar has
gradient at most $C A\e^{G(s)+w}$ by the relative increment bound.
Its velocity derivative costs at most $C A G(s)L(s)$.
The remainder has amplitude at most
$B_0\e^{-L(s)^{1/4}}$ by the uniform decay just proved, including
both strips by reflection. Its gradient costs at most
$C A \e^{2L(s)}$. Taking $D=C B_0\e^{-L(s)^{1/4}}$ and $q=3L(s)$
bounds its velocity derivative by $C B_0$.
The gradient equation along the flow now yields $L'\le C_f G L$
almost everywhere, in the Lipschitz sense on compact time intervals.
Here and below one can fix $A=\max(1,\linf f)$ for this estimate.
Since $b^{-4}$ already has the required exponential bound, Gronwall
gives \eqref{renew:expense}. Apply the continuation criterion of
Section~\ref{sec:local}.
\end{proof}

\subsection{First crossings and signed material}

Set $c=(5C_* A)^{-1}$. For a positive amplitude $w\le A$ and a
cutoff parameter $B\ge A$ let $k_B(w)=(1+\log(B/w))^2$.
For a field $g$ use two selections in $Q$,
\begin{align*}
 \mathcal I_B(g)&=\{x:g(x)\ne0,\quad -\log d> k_B(|g(x)|)\},\\
 \mathcal R_B(g)&=\{x:g(x)\ne0,\quad -\log R> k_B(|g(x)|)\}.
\end{align*}
The radial selection $\mathcal R_B$ is contained in the
short-coordinate selection $\mathcal I_B$. Denote by $g_B$ the
restriction to the radial selection extended by zero in the rest
of $Q$ and then by odd reflections. For integrable contributions set
\[
 \mathcal C(g)=\int_0^\infty D_hg(0)\,\rho(h)\dd h,\qquad
 \mathcal C_{\rm abs}(g)=\int_0^\infty\int_{\R^2}
          |g(z)B_h(z)|\dd z\,\rho(h)\dd h .
\]
In particular $\mathcal C(\theta(t))=-\partial_1u_1(t,0)$.
The radial selection tests supply to the origin. The
points of $\mathcal I_B$ can supply compression to other particles
at a distance from the origin.

\begin{theorem}[Successive supplies on one history]\label{renew:main}
Given $0\le t_0<T$ and an integer $n\ge0$, there exist
$t_0<a<T$ and $A\le B_0<B_1<\cdots$, $B_{j+1}\ge B_j+1$,
with the following properties. Here $B_0$ may be enlarged for the
snapshot at $a$. Put $G_s=c/(8(T-s))$. Then $G_s\ge n+1$ on
$(a,T)$. For each $j\ge0$ there is a finite $C_j$ such that on
this whole interval
\begin{equation}\label{renew:rep}
 |-\partial_1u_1(t,0)-\mathcal C(\theta(t)_{B_j})|
 \le \mathcal C_{\rm abs}(\theta(t)-\theta(t)_{B_j})\le C_j.
\end{equation}
In particular $|\partial_1u_1(t,0)|>C_j$ forces
$\mathcal I_{B_j}(\theta(t))\ne\varnothing$.

Let $a<t<T$ and $x\in\mathcal I_{B_{j+1}}(\theta(t))$. Follow
the characteristic ending at $X(t)=x$, and write $w=|\theta(t,x)|$.
For every
\begin{equation}\label{renew:range}
 c k_{B_{j+1}}(w)<r<c(-\log d(x))
\end{equation}
there is a first $s\in(a,t)$ where
\[
 (T-s)H_s^2+c H_s=r .
\]
At that time set $H=H_s$, $G=G_s$, $\lambda=G/H$ and take $d,R,i,j'$
at $X(s)$, with $j'$ the short index. Then
\begin{equation}\label{renew:contact}
 (T-s)H\ge 2c,\qquad (T-s)H_s'\ge 2H/5,\qquad H<(-\log d(x))/3.
\end{equation}
For $g=\theta(s)$ there are at least $\lfloor G\rfloor$ distinct heat
times, each with the following properties. Their radii $\ell=\sqrt h$
are separated by factors of at least two and
\begin{equation}\label{renew:pulse}
 d\le\ell\le\min(R\e^{-G},\e^{-\sqrt H}),\qquad
 J_h(X(s))\ge A\lambda+1024A\ell/R.
\end{equation}
For each $h$ there is a point $w_h=R e_i+b_h e_{j'}$,
$0\le b_h\le d$, and a measurable set of displacements of area
at least $\lambda h/64$. On this set $|z|_\square\le
\min(R/2,1024H\ell)$. Write $p=w_h+z$, $q=p-2z_i e_i$, put
$\varepsilon=-1$ for $i=1$ and $\varepsilon=1$ for $i=2$, and
let $\eta=A\lambda/1024$. Then
\begin{equation}\label{renew:wing}
 \varepsilon g(p)B_h(z)>\eta |B_h(z)|,\qquad
 \varepsilon(g(p)-g(q))B_h(z)>\eta |B_h(z)|.
\end{equation}
Every $(|p_1|,|p_2|)$ belongs to $\mathcal I_{B_j}(g)$. Thus the
test applies recursively to this positive-area supply.
\end{theorem}

Note that $J_h$ uses the signed product rate. Large derivatives at
isolated points alone would give no such estimate. Also $s$ can
depend on the chosen trajectory and the intermediate value.
\begin{proof}
\emph{The complementary charge.}
On the complement of the radial selection, for $|z|_\square<1$,
\[
 |g(z)-g_B(z)|\le B\e^{1-\sqrt{-\log|z|_\square}}.
\]
Use the trivial bound $A$ elsewhere. For $0<\ell<1$, split
\eqref{renew:mixed} at $|z|_\square=\sqrt\ell$. After multiplying
by $h$, absolute integration costs at most
\[
 100B\exp\big(1-\sqrt{\tfrac12\log(1/\ell)}\big)
       +100A\sqrt\ell
\]
by the first moment bound. This is integrable against
$\rho(h)\dd h/h$, with a bound independent of $s$. The tail
$\ell\ge1$ is integrable by the zeroth moment. For smooth odd-odd
$g$ the full charge is absolutely integrable, using the Lipschitz
bound near zero and the first moment. This proves \eqref{renew:rep}
including existence of all integrals. The independent formal proof
uses instead a finite majorant with a summable estimate uniform in
the number of terms, by grouping amplitudes of size $B\e^{-k}$.
If the signed integral of $g_B$ is nonzero there must be a nonzero
point in $Q$ by reflection.

\emph{The time of contact.}
Fix $a$ so close to $T$ that $T-a\le c/(8(n+1))$.
Choose $B_0$ to give \eqref{renew:initial} at $a$. If
$B\ge B_0$, the transported amplitude along the carrier satisfies
$H_a\le\log(B/w)$. With $\mathcal E(v)=(T-v)H_v^2+cH_v$ this yields
\[
 \mathcal E(a)\le c k_B(w),\qquad
 \mathcal E(t)\ge c H_t>c(-\log d(x)).
\]
At a first passage with $c k_B(w)<r<c(-\log d(x))$, write
$\tau=T-s$. From $\mathcal E'(s)\ge0$ and
$H_s'\le H^2/(5c)$ we obtain
\[
 H^2\le (2\tau H+c)H_s'\le 2\tau H H_s'+H^2/5.
\]
Hence $\tau H_s'\ge2H/5$ and $\tau H\ge2c$. In particular
$r\ge3cH$ and \eqref{renew:contact} holds. We will use
$G\ge1$, $G\le H/16$ and $H_s'>10C_* A G H$.
The same computation with a higher-degree potential gives a
useful pointwise version. For $k\in\N\cup\{0\}$, let
$c_k=[(2k+3)C_* A]^{-1}$. An increase of
$(T-s)H_s^{k+2}+c_k H_s^{k+1}$ on an interval with $T-s\le c_k$
forces failure of \eqref{renew:probe} at some interior time with
$K=\exp(c_k/(T-s))$. Otherwise apply \eqref{renew:rate} first with
$G=c_k/(T-s)$ and then with $G=H_s$ to the two differentiated powers.
Their sum costs at most $H_s^{k+2}$, canceled by the time derivative
of the coefficient.

\emph{Counting productive radii.}
At the contact, suppose a family of fewer than $G$ previously selected
radii satisfying \eqref{renew:pulse} covers every productive radius
by the intervals $[\ell_j/2,2\ell_j]$. We bound the integrated
$J_h$ from above. Outside the radius range in \eqref{renew:pulse}
use \eqref{renew:pointwise} with $F(H)$.
With $d_*=\min(1,d)$ the cost divided by $256A$ is bounded by
\[
 W(F(G),R)+ W(\e^{\sqrt H},1)+W(d_*^{-1},d_*)\le224\e G H .
\]
Indeed for $\ell\ge1$ the first window already controls
$\min(1,R/\ell)$. For $\ell<d_*$ the third controls $F(H)\ell$.
Of the remaining radii, those above $\e^{-\sqrt H}$ are covered by
the second, and when $\ell>R\e^{-G}$ and $\ell\ge d$ we have
$F(G)\ell\ge1$.

Inside the range the right hand threshold for $J_h$ in
\eqref{renew:pulse} costs at most
\[
 A\lambda W(F(H),R)+1024 A W(F(1),R)\le65600\e A G H,
\]
since $F(H)\ell\ge1$ and the second window weight dominates
$\ell/R$. On every covering interval use $|J_h|\le256A$, paying
at most $256A\cdot 2W(1/\ell_j,\ell_j)\le256A\cdot64\e H$
by $1-\log\ell_j\le H$. Summing gives
\[
 \int J_h\,\rho(h)\frac{\dd h}h\le139328\e A G H.
\]
Adding $16\sqrt\pi A$ still gives less than $10C_* A G H$,
a contradiction. Starting from the empty set, select another
uncovered radius each time until the required cardinality is reached.

\emph{Area with the correct sign.}
At any selected $h$, the long velocity term in $J_h$ costs at most
$2A\ell/R$. The short term, by the segment identity, is
$h\varepsilon D_hg(w_h)$, so
\begin{equation}\label{renew:short}
 h\varepsilon D_hg(w_h)\ge A\lambda+1022 A\ell/R.
\end{equation}
Let $E$ consist of the displacements in the two stated boxes where
both inequalities \eqref{renew:wing} hold. For the reflection
$z^*=z-2z_i e_i$ write $L(z)=\varepsilon g(w_h+z)B_h(z)$.
If both $z,z^*$ are outside $E$ but inside the boxes, their sum
$L(z)+L(z^*)$ is at most $2\eta|B_h(z)|$. Otherwise a larger sum
would give the second strict inequality for both points and the
first for at least one. Outside either box use the first moment
with the appropriate reciprocal radius. Integrating this paired
estimate, and using reflection invariance of area, gives
\[
 h\varepsilon D_hg(w_h)\le100\eta+
 400A\ell/R+\frac{200A}{1024H}+2Ah\int_E |B_h(z)|\dd z .
\]
If $|E|\le h\lambda/64$, the last term is at most
$A\lambda/32$, contradicting \eqref{renew:short}. The strict
inequalities also exclude zero displacements along either coordinate.

\emph{Recursion.}
Every $p=w_h+z$ in this selection has $|g(p)|>\eta$ and
$d(|p_1|,|p_2|)\le1025H\e^{-\sqrt H}$. Neither coordinate vanishes,
and absolute values of scalar values are preserved by the two
reflections. For every $B\ge B_0$ choose $L_B\ge1$ so large that
for $H\ge L_B$
\begin{equation}\label{renew:rec}
 (1+\log(2048BH))^2<\sqrt H-\log(1025H).
\end{equation}
Since $G,A\ge1$, each of the folded points then lies in
$\mathcal I_B(g)$. Take $B_{j+1}=B_j\exp(L_{B_j}+1)$.
For \eqref{renew:range},
$r>c(L_{B_j}^2+L_{B_j})$, whereas $r\le c(H^2+H)$. Thus the
lower depth bound needed at the contact is automatic. This also
shows why the reference time is independent of the number of
iterations.
\end{proof}

\begin{corollary}\label{renew:nonempty}
If $|\partial_1u_1(t,0)|$ is unbounded as $t\uparrow T$, every
final time interval contains nonempty families as in
Theorem~\ref{renew:main} of arbitrarily large finite depth and
branching number. The sampled material labels can all be chosen
distinct within any one finite family.
\end{corollary}

\begin{proof}
First fix the branching number and $a$. For depth $m$, take
$t>a$ with $|\partial_1u_1(t,0)|>C_m$. The test interval
\eqref{renew:range} is nonempty at every selected point in
$\mathcal I_{B_m}$ and likewise at the subsequent levels.
At each step the folded source has positive area. Omit the images
at this time of the finitely many labels chosen so far.
This operation removes zero area.
\end{proof}
\subsection{Disjoint material retaining a signed contribution}\label{renew:disjoint}

We next make a disjoint choice of positive-area sets at a single
contact, preserving a lower bound on the integrated compression.
This refinement uses the two physical endpoints of a pair, averaged
over the full short-coordinate segment. Its proof is analytic.

\begin{proposition}\label{renew:allocation}
For each family \eqref{renew:pulse} at the same contact, write the
coordinates in the order (long, short) and keep the sign
$\varepsilon$ of Theorem~\ref{renew:main}. In the positive $(u,y)$
quadrant put
\begin{align*}
 \Delta(u,y)&=\varepsilon\big(g(R+u,y)-g(R-u,y)\big),\\
 K_h(u,y)&=\frac{u}{8\pi h d}
 \exp\left(-\frac{u^2+(y-d)^2}{4h}\right)(1-\e^{-yd/h}).
\end{align*}
In the notation $g(\cdot,\cdot)$ the arguments here follow that
coordinate order. There exist pairwise disjoint measurable sets
$P_h$ on which $\Delta>2\eta$ and
\begin{equation}\label{renew:box}
 \frac{\lambda\ell}{65536H}\le\min(u,y)\le\max(u,y)
      \le\min(R/2,1024H\ell),\qquad
 \int_{P_h}\Delta K_h\dd u\dd y\ge A\lambda/512.
\end{equation}
One can select a single endpoint of each such pair giving at least
half its signed contribution. The selected sets of endpoints are
disjoint in $Q$, have area at least $\lambda h/2048$ for each $h$,
and belong to $\mathcal I_{B_j}(g)$. Their initial material sets
have these same areas and are pairwise disjoint.
\end{proposition}

\begin{proof}
Folding the short coordinate using oddness and pairing the long
displacements $\pm u$ in the velocity formula gives
\[
 -h(V_hg)_{j'}(X(s))/d
       =\int_{(0,\infty)^2}\Delta(u,y)K_h(u,y)\dd u\dd y .
\]
Equivalently,
$K_h=(h/d)\int_0^d [B_h(u,y-b)+B_h(u,y+b)]\dd b$,
where either coordinate order gives the same $B_h$.
In particular $K_h\ge0$, $\int K_h\le100$ and $K_h\le2/h$.
The last estimate follows from $1-\e^{-yd/h}\le yd/h$,
$u\e^{-u^2/(4h)}\le\ell$ and $y\e^{-(y-d)^2/(4h)}\le2\ell$.

Keep only the box of \eqref{renew:box} and $\Delta>2\eta$.
Denote the resulting nonnegative integrand by $F_h$. If the upper
restriction fails, before folding the displacement must have maximum
norm greater than $R/8$ or $1023H\ell$, respectively, since
$d\le\ell\le R/\e$. Pull the discarded region back to the full
mixed derivative integral before applying the first moment estimate.
The loss is at most $800 A\ell/R+100A/(1023H)$.
The two narrow strips violating the lower restriction in the box
have area at most $\lambda h/32$, so cost at most $A\lambda/8$
using $|\Delta K_h|\le4A/h$. The low or negative differences cost
at most $200\eta$ as an upper bound. By \eqref{renew:short},
$\int F_h\ge A\lambda/2$.

Order the selected times increasingly as $h_k$. For arbitrary
nonnegative weights $\alpha_k$ we claim
\begin{equation}\label{renew:support}
 \int\max_k\alpha_k F_{h_k}\ge (A\lambda/256)\sum_k\alpha_k .
\end{equation}
Retain the positive weights at indices $k$ with
$\sum_l2^{-|k-l|}\alpha_l\le6\alpha_k$. Summing this convolution
over all indices shows that at least half the total weight remains.
For each retained $k$, $\alpha_l/\alpha_k\le6\cdot2^{|l-k|}$.
Fix $(u,y)$ and keep among these indices only those for which
$F_{h_k}>0$. The common positive factor $\Delta$ cancels from
all ratios. Write $b=(u^2+(y-d)^2)/4$ and suppose $i<j$, so
$r=h_j/h_i\ge4^{j-i}$. When $h_j\le b/8$, concavity of
$1-\e^{-z}$ gives
\[
 K_{h_i}/K_{h_j}\le r^2\e^{-8(r-1)}\le1/r.
\]
When $h_i\ge b$, monotonicity gives $K_{h_j}/K_{h_i}\le\e/r$.
At most two times lie in $(b/8,b)$. Compare the smaller times
with their largest active member and the larger times with their
smallest active member, ignoring empty groups. The sum of retained
weighted values is at most $(12+12\e+2)\max_k\alpha_k F_{h_k}$.
This coefficient is less than $64$, proving \eqref{renew:support}
by integration.

Approximate each $F_{h_k}$ in $L^1$ by a nonnegative simple
function $S_k$ to error less than $A\lambda/1024$, on a common
bounded domain. The vectors $(\int_{P_k}S_k)_k$ for disjoint
measurable pieces form a compact convex set, by splitting the cells
of the common finite partition in arbitrary proportions using
nonatomicity of area. Its support function in any direction
$\alpha\ge0$ is $\int\max_k\alpha_k S_k$, at least
$(3A\lambda/1024)\sum_k\alpha_k$.
Strict separation from the orthant with all coordinates at least
$3A\lambda/1024$ would give a nonnegative separating vector,
contradicting this inequality. Choose a vector in the intersection,
pass back to $F_{h_k}$, and restrict the pieces to its positivity
sets. This proves \eqref{renew:box}.

Select the larger of $\varepsilon g(R+u,y)$ and
$-\varepsilon g(R-u,y)$, breaking ties to the right. This gives
an area-preserving injection on their union, since the two images
lie on opposite sides of $R$. The amplitude exceeds $\eta$.
Equations \eqref{renew:box} and \eqref{renew:rec} give the claimed
membership. Area follows from $\Delta K_h\le4A/h$, and the
pullback assertion follows from incompressibility.
\end{proof}

The selected labels also have a quantitative history. If $P(v)$
is any such characteristic, $M_a=\max(1,M(a))$, then oddness at
$a$ gives $P_{j'}(a)\ge A\lambda/(1024M_a)$. Hence
\begin{equation}\label{renew:cost}
 \int_a^s\frac{-u_{j'}(v,P(v))}{P_{j'}(v)}\dd v
  =\log\frac{P_{j'}(a)}{P_{j'}(s)}
 \ge \log(1/\ell)-\log(1024^2 M_a H^2/A).
\end{equation}
For sufficiently large $H$ this is at least $\frac12\log(1/\ell)$
by \eqref{renew:pulse}. The lower bound holds label by label and
persists on integration over each of the disjoint initial sets.
\begin{corollary}[One cutoff for a long sequence of passages]\label{renew:one}
Fix the tail and one $B\ge B_0$. For an incoming point of short
depth $L=-\log d(x)$ sufficiently large, choose the midpoint
$r=c(k_B(w)+L)/2$. At that contact every selected endpoint in
Proposition~\ref{renew:allocation} is again incoming for this same
$B$. Its short depth $L'$ satisfies
\begin{equation}\label{renew:child}
 L^{1/4}/4\le L'<L/2.
\end{equation}
The test at this one cutoff can thus be iterated for at least
$\lfloor\log_4(\log L)\rfloor-O_B(1)$ generations from such a point.
If the origin strain is unbounded, starting points with arbitrarily
large $L$ exist even on an arbitrarily late tail.
\end{corollary}

\begin{proof}
In the proof of Theorem~\ref{renew:main} the crossing argument
already applies for $c k_B(w)<r<cL$. Here
$cL/2<r<cL$, $3cH\le r\le c(H^2+H)$, so
$\sqrt L/2<H<L/3$. This ensures \eqref{renew:rec} for $B$ when
$L$ is large. In \eqref{renew:box} both long coordinates are at
least $R/2>\ell$ and $-\log\ell\le H-1$. Hence
\[
 \sqrt H-\log(1024H)\le L'
       \le H-1+\log(65536H^2),
\]
which implies \eqref{renew:child}. Iterate
$\log L'\ge(\log L)/4-\log4$. Finally, use
\eqref{renew:rep} with arbitrarily large cutoffs to find points
with $L>k_{B_j}(A)\to\infty$, which pass the test for $B$ once
$B_j\ge B$.
\end{proof}

These estimates separate the mechanism producing the product gain
from the common strain already present at the origin. Even with
disjoint sources inside each contact, the sum of the heat times is
at most $\tfrac43\e^{-2\sqrt H}$. The guaranteed areas can therefore
be very small. Their contraction costs in \eqref{renew:cost} do not
yet force a contradiction with area preservation. Conversely, the
argument starts at an observed high level. It gives no forward
propagation of that level from one fixed smooth datum.

%% file: 18-filling.tex
\section{Filling a vacant strip and creating a sharper transition}\label{fill:sec}

For this section take $m(r)=\log(1+r^2)$ and write $x,y$ for the
two coordinates. Put
\[
 l_j=2^{-j-1},\qquad S_j=(l_j,2l_j)^2,\qquad
 g_*=\frac{\e^{-3}}{1024\pi}.
\]
We will track separately the strain supplied by the particles inside
these squares and the strain of the remaining particles. A high
gradient near a square will be witnessed by two exact scalar values.

\begin{theorem}\label{fill:thm}
There are fixed integers $1\le K<D$ and constants $C,c>0$ with
the following property for every integer $r\ge1$. Set
\[
             a=2^{-Kr},\qquad w=2^{-Dr},\qquad T=c/r .
\]
There is a datum $f\in\calA$ with
\begin{align}
 f(x,y)&=0\quad (|x|\le a),\qquad
 f(x,y)=1\quad (a+w\le x\le1,\ w\le y\le1),\label{fill:input}\\
 w^{-1}&\le M(0)\le C w^{-1},\qquad T<T_*(f).
\end{align}
For every $t\in[T/2,T]$ and every $Kr\le j<Kr+r$,
$\theta(t)=1$ on $S_j$. For each such $t,j$ there exist
$y\in(l_j,2l_j)$ and $0\le x<z\le l_j$ with
\begin{equation}\label{fill:pair}
  \theta(t,x,y)=0,\qquad \theta(t,z,y)=1,\qquad
                         z-x\le 2^{-r}w.
\end{equation}
Consequently $M(t)\ge 2^r/w$. With $U=\bigcup_{Kr\le j<Kr+r} S_j$
one also has
\begin{equation}\label{fill:force}
  g_* r^2\le\int_U H(X)\theta(t,X)\dd X
     \le -\partial_1u_1(t,0),\qquad T/2\le t\le T .
\end{equation}
\end{theorem}

Each square is inside the initially vacant strip. The vertical range
of the initial plateau reaches below these squares. This last fact
matters for iteration. The proof spends some of that range to create
the new horizontal transitions.

\subsection{A comparison of the material and its contribution}

Here and in Section~\ref{transfer:sec}, counting material in a moving
region requires the sign for \emph{entry} through its sides. We record
the smooth statement in the form used for formal verification.
For a finite list of continuous functions $F_i$ on $[b_0,b_1]\times\R^2$
put
\[
  U_s=\{X=(x,y)\mid y>0,\ F_i(s,X)>0\ \forall i\},
  \qquad V_s=\{X=(x,y)\mid y>0,\ F_i(s,X)\ge0\ \forall i\}.
\]

\begin{proposition}\label{fill:faces}
Let a smooth solution from odd-odd data exist on $[0,b_1]$, with
$0\le b_0\le b_1$. At $b_0<s<b_1$, $X\in V_s$ and $F_i(s,X)=0$
assume $F_i$ is differentiable with
\[
                 D F_i(s,X)(1,u(s,X))<0.
\]
For every Borel set $B\subset\R$,
\begin{equation}\label{fill:retained}
 |U_{b_1}\cap\{\theta(b_1)\in B\}|
        \le |V_{b_0}\cap\{\theta(b_0)\in B\}|.
\end{equation}
In particular, let $l,k$ be integers with $l\ge1$, $k\ge0$ and
$V=\bigcup_{k\le j<k+l} S_j\subset U_{b_1}$. If $v>0$ and the
right side for $B=(-\infty,v)$ is at most $l_{k+l-1}^2/2$, then for
$g=\theta(b_1)\one_{V\cap\{\theta(b_1)\ge v\}}$ we have
\[
  l_j^{-2}\int_{S_j}g\ge v/2 \quad(k\le j<k+l),\qquad
  \int_{\R^2}H g\ge g_*(v/2)(k+1)l .
\]
This is a summand in the actual horizontal compression. The other
summand is $\int H(\theta(b_1)-g)$, possibly of either sign.
\end{proposition}

\begin{proof}
A backward trajectory starting in $U_{b_1}$ stays above the axis
by uniqueness. If a side inequality were violated strictly at $b_0$,
there would be a last time in $(b_0,b_1)$ when some margin was
nonpositive. At that time every margin is nonnegative and one is
zero with nonnegative right derivative. This contradicts the sign,
even at an intersection of sides. Scalar conservation and preservation
of area give \eqref{fill:retained}. The hypothesis on the missing
area now gives the first assertion for $g$.

To see the constant, the formula
$\log(1+q)/q=\int_0^1\int_0^\infty\e^{-s}\e^{-bsq}\dd s\dd b$
gives $H(X)$ off zero by mixing
\[
       \frac{xy}{16\pi h^3}\exp\!\left(-\frac{|X|^2}{4h}\right),
       \qquad h=bs ,
\]
with $\e^{-s}\dd s\dd b$. The same formula with absolute values is
valid for $|H|$ by the pointwise sign. The integrals against both
pieces are absolutely convergent by oddness and smoothness of the
original scalar at zero and rapid decay at infinity. For $X\in S_j$
use the $j+1$ disjoint rectangles
\[
    l_i<b<2l_i,\qquad l_j^2/l_i<s<2l_j^2/l_i,\qquad 0\le i\le j .
\]
Each has area $l_j^2$, $s\le1$, and $l_j^2<h<4l_j^2$.
Hence $H(X)\ge g_*(j+1)l_j^{-2}$. Integration and \eqref{eq:mixed}
give the assertion.
\end{proof}

\subsection{A signed rate throughout the occupied ball}

\begin{proof}[Proof of Theorem~\ref{fill:thm}]
We give the choices in binary scales. Take integers $A\ge6$, $P\ge1$
and set
\[
      n=Pr,\quad m_0=An,\quad k=4m_0-4n,\quad
      K=4(A-1)P,\quad D=4AP.
\]
Use the one-dimensional cutoff $b_0$ in \eqref{eq:profiles}. Multiply
$f_{1/w}$ from that formula by
$b_0((x-a)/w)+b_0((-x-a)/w)$. The two terms have disjoint positive
sets and their sum is even in $x$. This gives \eqref{fill:input}
with the stated support and upper gradient bound. The points $(1,0)$
and $(1,w)$ give the lower gradient bound.

Choose $P$ sufficiently large to have $C\le2^P$. There is an absolute
$L_0>0$ such that with
\[
  L=L_0 m_0^2,\qquad T=n\log(2)/L,\qquad c=\log(2)/(L_0 A^2P)
\]
the solution lasts through $T$, obeys $M(t)\le 2^{4m_0+2n}$, and has
velocity Lipschitz constant at most $L$ on this interval.
Indeed the bound on $M$ gives the latter estimate by \eqref{eq:lip}
for $L_0$ large. Up to a first exit, inverse transport gives
$M(t)\le M(0)\exp(Lt)$. Take $P$ with $C<2^P$ to make the estimate
strict, and apply Proposition~\ref{prop:local}.
Distances to either axis thus change by factors in $[2^{-n},2^n]$
between any two times, and the signs are preserved.

At each time the squares $S_i$, $m_0\le i<2m_0$, have value one.
Indeed both initial coordinates of every point there lie between
$2^{-2m_0-n}\ge a+w$ and $2^{n-m_0}\le1$. Thus by the kernel lower
bound in the preceding proof and the quadrant sign,
$-\partial_1u_1(t,0)\ge g_*m_0^2$. Set
\[
                R=2^{2n}a,\qquad d=g_*m_0^2/2 .
\]
We claim
\begin{equation}\label{fill:ball}
       -\partial_1u_1(t,X)\ge d,\qquad |X|_\square\le R,\quad
                         0\le t\le T .
\end{equation}
For clarity, the oscillation bound needed here is
\begin{equation}\label{fill:window}
 |\partial_1u_1(t,X)-\partial_1u_1(t,0)|
 \le C_1(1+\log B)(1+\log(BR)),\qquad B=2^{4m_0+2n}.
\end{equation}
Use symmetric truncations of the mixed kernel against the difference
$\theta(t,X-\cdot)-\theta(t,-\cdot)$. Below radius $B^{-1}$
subtract its value at the origin by annular cancellation. The
remaining factor is at most $C B|z|$, giving $O(1+\log B)$.
Between $B^{-1}$ and $4R$ use boundedness and the size of $H$.
Above $4R$ translate the kernel instead, at cost $O(1+\log(1/R))$
by the derivative estimate \eqref{eq:hr} and the smooth tail.
The mismatch of the two cutoff disks is contained in the annulus
$2R<|z|<6R$, with the same cost. This proves \eqref{fill:window}.
Here $BR=2^{8n}$, so the right hand side is at most $C_2m_0 n$.
Take $A$ large, independently of $P$, to obtain \eqref{fill:ball}.

Divergence freedom and the axes give $u_1(t,x,y)\le-dx$ and
$u_2(t,x,y)\ge dy$ in the positive quadrant of this ball. For any
point $(x,y)\in(0,a]^2$ at time $t$ the entire earlier trajectory
stays in this ball by the two axis bounds. If $(x_0,y_0)$ denotes
its initial position, we obtain
\begin{equation}\label{fill:inverse}
 \e^{dt}x\le x_0\le2^n x,\qquad
                   2^{-n}y\le y_0\le \e^{-dt}y.
\end{equation}
Increase $P$ if necessary so that
$\exp(dT/2)\ge 2^{r+2}$ for every $r\ge1$. This is possible since
$dT/2=g_*Pr\log(2)/(4L_0)$.

Fix any $T/2\le t\le T$ and $k\le j<k+r$, and write $Y=l_j$.
We have $2Y\le a$, $2^{-n}Y\ge w$, and
$\e^{dt}Y\ge a+w$. Hence \eqref{fill:inverse} gives unit value
throughout $[Y,2Y]\times(Y,2Y)$. On $(0,Y)\times(Y,2Y)$ all points
with values strictly between zero and one must have come from
\[
                    (a,a+w)\times (0,2Y\e^{-dt}).
\]
Their area is at most $2wY\e^{-dt}$ by incompressibility. On some
horizontal section the set of intermediate values has length at most
$4w\e^{-dt}$. Along this line take the first point of value one and
the last point of value zero preceding it. Such points exist since
the axis has value zero. All values strictly between these points
are intermediate. This gives \eqref{fill:pair} since
$4w\e^{-dt}\le2^{-r}w$. The gradient assertion follows from the
mean value theorem. Summing $g_*(j+1)$ over the new squares and using
the sign on their complement proves \eqref{fill:force}.
\end{proof}

%% file: 15-trains.tex
\section{Successive intervals of large strain on disjoint annuli}\label{train:sec}

We return to $m(r)=\log(1+r^2)$. Can the strain at the origin
fall and rise again, with each selected rise supplied by a new range of
radii? We construct arbitrarily long finite sequences of such rises
in smooth Cauchy solutions. A single particle records the effect of
all the rises on the gradient. We track the initial locations of
the particles supplying the successive annuli.

For data in $\calA$, write $H$ for the kernel in \eqref{eq:h} and put
\[
 Q(t)=\partial_2 u_2(t,0)=-\partial_1u_1(t,0)
       =\int_{\R^2}H(w)\theta(t,w)\dd w,\qquad
 \ell(t)=\log(\e+M(t)).
\]
We use a second measure of concentration at the origin,
\[
 \ell_c(t)=\log\left(\e+
      \sup_{w\ne0}\frac{|\theta(t,w)|}{|w|}\right).
\]
The two symmetries imply $\nabla\theta(t,0)=0$. The particle
carrying the large gradient starts off the axes.

\subsection{The strain, the supplying annuli and the gradient}

Fix $0\le\sigma_0\le\sigma<1$. These exponents describe the scalar
amplitude. Set
\[
 \eta=\frac{\sigma-\sigma_0}{2-\sigma},\qquad
 \beta=(1+\eta)(1-\sigma)=1-\sigma_0-\eta>0 .
\]
For a large integer $n$ and fixed constants $S_1,D>1$, put
\begin{equation}\label{train:scales}
 S_j=4^{j-1}S_1,\quad R_j=nS_j^{1+\eta},\quad
 \Delta_j=D R_j^{\sigma-1},\quad t_j=2\sum_{i<j}\Delta_i .
\end{equation}
Stage $j$ consists of the active interval $[t_j,t_j+\Delta_j]$
and the pause $[t_j+\Delta_j,t_{j+1}]$. Call the middle third of
the active interval its plateau. The annuli and their contributions
to the strain are
\[
 E_j=\{w\ne0\mid nS_j<\log(1/|w|)<2nS_j\},\qquad
 Q_j(t)=\int_{E_j} H(w)\theta(t,w)\dd w .
\]

\begin{theorem}[Finite sequences of strain pulses]\label{train:thm}
One can fix $S_1,D$ and $b,\kappa>0$ such that for all sufficiently
large $n$ there are $k=k(n)\asymp\log\log n$ and $f_n\in\calA$
with $T_*(f_n)>t_{k+1}$ and the following properties.
Uniformly for $1\le j\le k$,
\begin{align}
 Q_j(t)&=\kappa R_j^{2-\sigma}+o(n^{2-\sigma}),
       &Q(t)-Q_j(t)&=(b+o(1))n^{2-\sigma}
       &&\text{on the plateau},\label{train:plateau}\\
 Q(t)&=(b+o(1))n^{2-\sigma},
       &Q_j(t)&=o(n^{2-\sigma})
       &&\text{on the pause}.\label{train:pause}
\end{align}
Also $Q_j(t)=o(n^{2-\sigma})$ for $0\le t\le t_j$.
On each fixed closed angular interval inside the first quadrant,
and for $\log(1/|w|)/(n S_j)$ in a fixed nondegenerate closed
subinterval of $(1,2)$ chosen in the construction,
\begin{equation}\label{train:amplitude}
 \theta(t,w)=n^{-\sigma}S_j^{-\sigma_0}
 \begin{cases}
  1+o(1)&\text{on the plateau},\\
  o(1)&0\le t\le t_j\ \text{or on the pause}.
 \end{cases}
\end{equation}
Throughout stage $j$ we have $\ell_c(t)\asymp n S_j$.
One material path $c_n$ satisfies, on $[0,t_{k+1}]$,
\begin{equation}\label{train:read}
 \ell(t)=\log|\partial_1\theta(t,c_n(t))|+O(1)
        =8n S_k+\int_0^t Q(v)\dd v+O(1).
\end{equation}

If $\eta>0$, fix $1/(1+\eta)<\alpha<1$. Uniformly for
$\lceil\alpha k\rceil\le j\le k$,
\begin{equation}\label{train:late}
 \ell(t_j)\asymp R_j,\qquad
 \frac{\ell(t_j+\Delta_j)}{\ell(t_j)}=4^{1+\eta}+o(1),\qquad
 \frac{\ell(t_{j+1})}{\ell(t_j+\Delta_j)}=1+o(1).
\end{equation}
In this range $\ell(t_j)/\ell(0)\to\infty$ uniformly, and
$\ell(t_{k+1})/\ell(0)\asymp(\log n)^\nu$ for some $\nu>0$.
\end{theorem}

Since $Q\ge0$ by \eqref{eq:mixed} and the single-log sign,
\eqref{train:read} gives $\ell\asymp R_j$ throughout the stages in
\eqref{train:late}. Thus $Q\asymp\ell^{2-\sigma}$ on those plateaus,
while $Q/\ell^{2-\sigma}\to0$ on the pauses. For $\eta=0$ we have $R_j=nS_j$. Along every sequence
$j=j(n)\le k(n)$ tending to infinity,
$Q\asymp\ell_c^{2-\sigma}$ on the plateaus and
$Q/\ell_c^{2-\sigma}\to0$ on the pauses. We make no claim about
the ratios in \eqref{train:late} for $\ell_c$. In particular $\sigma=\sigma_0=0$ gives order-one
scalar amplitude in \eqref{train:amplitude}. In both cases the
physical observation time is $O(n^{\sigma-1})$. The data depend on
$n$ and hence on the number of stages.

\subsection{Prescribing crossings of the diagonal}

In the first quadrant write the spatial coordinates as $(x,y)$.
Introduce
\[
 \begin{gathered}
 A=n^{-\sigma},\qquad \tau=An t,\qquad
 X=\frac{\log(1/x)}n,\qquad Y=\frac{\log(1/y)}n,\\
 s=\frac{X+Y}{2},\qquad z=\frac{X-Y}{2},\qquad q=s-|z|=\min(X,Y).
 \end{gathered}
\]
We first construct a comparison profile on the full $(s,z)$ plane
by solving
\begin{equation}\label{train:transport}
 F_\tau+\Pi(\tau,s-|z|)F_z=0,\qquad
 \Pi(\tau,q)=\frac4\pi\int_0^{\max(q,0)} v F(\tau,v,0)\dd v .
\end{equation}
Put $d_j=An\Delta_j=D S_j^{-\beta}$, $a_j=An t_j$ and
$T=2\sum_{j\ge1}d_j$. We choose $D$ first, then $S_1$ so large
that $T<1$. We use $\Pi_\infty(\tau)=\Pi(\tau,+\infty)$.

Choose smooth functions with values in $[0,1]$ as follows.
Let $h_0,\omega$ have compact support in $(1,2)$, with $\omega=1$ on
a nondegenerate closed interval, and set
\[
 b=\frac4\pi\int_0^\infty v h_0(v)\dd v\in(0,1/8),\qquad
 \kappa=\frac4\pi\int_0^\infty v \omega(v)\dd v .
\]
Let $g$ be unimodal, supported compactly in $(0,3/4)$ and equal
to one on $[1/3,2/3]$. Choose $D$ with $D\kappa\int g>10$.
Let $g_1$ be a nonzero bump supported compactly in $(4/5,19/20)$.
Let $U$ increase from zero to one on $[7/2,4]$ and $W$ decrease
from one to zero on $[1/4,1/2]$, both constant on the complementary
rays. Write $g_j^*(\tau)=g((\tau-a_j)/d_j)$ and use the same
rescaling for $g_{1,j}^*$. Prescribe the trace $F(\tau,s,0)=h(\tau,s)$ by
\begin{equation}\label{train:trace}
 \begin{split}
 h(\tau,s)&=h_0(s)+\sum_{j=1}^k S_j^{-\sigma_0}\omega(s/S_j)g_j^*(\tau)\\
   &\quad+\lambda U(s)\sum_{j=1}^k S_j^{-\sigma_0-\eta}W(s/S_j)g_{1,j}^*(\tau).
 \end{split}
\end{equation}
For $\eta=0$ take $\lambda=0$. For $\eta>0$ the last term
will prevent repeated encounters with the steep parts of the main
pulses. Indeed for $q\ge S_j$ its time integral in $\Pi$ on stage $j$
is between $c\lambda S_j$ and $C\lambda S_j$, using
$[S_j/8,S_j/4]$ for the lower bound and
$2-\sigma_0-\eta-\beta=1$. Choose $\lambda$ so the lower bound
exceeds $10S_j$, then increase $S_1$ so $0\le h\le1$.
The extra term vanishes on every plateau and pause.

\begin{lemma}\label{train:marks}
There is a Lipschitz solution of \eqref{train:transport} with trace
\eqref{train:trace} on $[0,T]$, smooth at time zero as a function
of $(s,z)$. It takes values in $[0,1]$ and its support satisfies
\[
       s\le2S_k,\qquad \min(X,Y)\ge1/2,\qquad
       \max(X,Y)\le4S_k .
\]
Its space-time Lipschitz constant is at most $C S_k^C$.
\end{lemma}

\begin{proof}
Calculate $\Pi$ from $h$ and let $\Psi_{\tau,v}$ be the smooth
scalar flow of $q'=\Pi(\tau,q)$ from time $v$ to time $\tau$.
In the transport flow $s'=0$, $z'=\Pi(\tau,s-|z|)$, where
primes denote $\tau$ derivatives. A trajectory arriving at $z=0$
at time $v$ has $z\le0$ earlier,
so $q=s+z$ there. Its initial ordinate and time derivative are
\[
 z_0(v,s)=\Psi_{0,v}(s)-s,\qquad
 \partial_v z_0=-\partial_s\Psi_{0,v}(s)\Pi(v,s)<0\quad(s>3).
\]
Here $\Pi(v,s)\ge b$ for $s>3$. Prescribe the initial value at
$(s,z_0(v,s))$ to be $h(v,s)$ for $s>3$, $0\le v\le T$,
and zero at the other ordinates there. This is smooth by inversion.
For each finite $k$ the marks vanish near both time endpoints
and near $s=3$. Also $\Psi_{0,v}(s)>1$ since $q=1$ is stationary.
For $s\le3$ take $F(0,s,z)=h_0(s)\chi(z)$ with $0\le\chi\le1$
smooth, supported in $(-1/2,1/2)$ and one on $[-1/4,1/4]$.
The base profile has diagonal preimages within $bT<1/4$ of zero.
Transport these data by the stated flow.
Uniqueness of this Lipschitz flow gives precisely the prescribed
trace. The support bounds follow since $s$ is fixed and the
velocity vanishes at $q\le1$.

We show that along every such path and every scalar path of $\Psi$,
\begin{equation}\label{train:action}
       \int_0^T\Pi_q(\tau,q(\tau))\dd\tau\le C(1+\log S_k).
\end{equation}
For $\eta=0$ even the integral of the spatial supremum costs at
most $C+C\sum_{j\le k}S_j^{1-\sigma_0}d_j\le C(1+k)$.
For $\eta>0$ each path has at most one increasing and one decreasing
branch, with $q'=\pm\Pi$. On the extra parts of \eqref{train:trace}
and $q\ge8$ we have $\Pi_q\le C\Pi/q$, by integrating from $4$ to
$q$ and using monotonicity of $W$. As $\Pi_q=0$ above $2S_k$, this
costs $O(1+\log S_k)$ over both branches. For $q\le8$ the derivative
is bounded uniformly.

On an increasing branch at most one main pulse $j$ is encountered
with $S_j\le q\le2S_j$ during its time support. If the branch
continues to the next pulse, the intervening extra part increases
$q$ by more than $10S_j>2S_{j+1}$. This argument repeats at all
subsequent stages. A decreasing branch has at most one encounter
by the ordering of the supports. During an encounter
$\Pi=b+H_j(q)g_j^*$ with $0\le H_j\le B_j=C S_j^{2-\sigma_0}$.
On its time interval
\[
 \frac{\mathrm d}{\mathrm d\tau}\log\Pi(\tau,q(\tau))
     =\partial_\tau\log\Pi\ \pm\Pi_q,\qquad
 |\partial_\tau\log\Pi|\le
       \frac{B_j |(g_j^*)'|}{b+B_j g_j^*}.
\]
Unimodality bounds the integral on the right by
$2\log(1+B_j/b)$, and the endpoint difference of the logarithms
costs at most $\log(1+B_j/b)$. This proves \eqref{train:action}.

Consequently $\partial_s\Psi_{0,v}$ is between $C^{-1}S_k^{-C}$
and one. The inverse marking map has polynomially bounded first
derivatives, as does $h$. The flow on $(s,z)$ and its inverse have
Lipschitz constants at most $C S_k^C$ by the variational equation,
whose coefficient has norm at most $2\Pi_q$. To justify this at the
kink, first use the ordinary finite-$k$ bi-Lipschitz bound. For each
time the preimage of $z=0$ is null. Differentiating the integral
equation in the initial point almost everywhere and using Fubini
gives the variational equation for almost every label. The resulting
essential derivative bound gives the stated Lipschitz bound on the
plane. Finally $\Pi_\infty\le C S_k^2$ also controls the time
derivative of $F$ through \eqref{train:transport}.
\end{proof}

\subsection{Comparison on a smooth time interval}

Put $S=S_k$ and $\bar\theta=A F(\tau,s,z)$ in the first quadrant,
extending oddly in each coordinate. Write $\bar u=K*\bar\theta$.
In the following estimates $P$ denotes a bound of the form $C S^C$
and $E$ one of the form $\exp(C S^C)$, with constants allowed to
increase a finite number of times. They are independent of $n,k$.
We choose $k$ maximal with
\begin{equation}\label{train:choice}
                         S_k^{C_*}\le\log n
\end{equation}
for a sufficiently large fixed exponent $C_*$. Thus
$k\asymp\log\log n$ and all the finitely many bounds $E$ below
are $n^{o(1)}$. Equivalently the estimates can first be made for
each $k$ and all $n\ge\exp(C S_k^C)$, then \eqref{train:choice}
imposed.

Let $D_0=\operatorname{diag}(-1,1)$ and
$q_d=\max(0,\log(1/d))/n$ for $d>0$, with $q_0=+\infty$.
We claim, uniformly in $\tau$,
\begin{align}
 \int_{|w|>d} H(w)\bar\theta(t,w)\dd w
     &=An^2\Pi(\tau,q_d)+O(AnP),\label{train:polar}\\
 D\bar u(t,x,y)
     &=An^2\Pi(\tau,q_d)D_0+O(AnP),
      \qquad d=\max(|x|,|y|).\label{train:matrix}
\end{align}
Matrix errors use the Euclidean operator norm. To prove
\eqref{train:polar}, use polar radius $\e^{-nv}$. In the first
quadrant $X,Y$ differ from $v$ by $-\log(\cos\phi)/n$ and
$-\log(\sin\phi)/n$. Against $\cos\phi\sin\phi\dd\phi$ these
errors have integral $O(1/n)$. Both profiles vanish for $v>2S$,
since $s\ge v$, and the scalar is supported within the unit disk
for large $n$. Lemma~\ref{train:marks} allows replacement by the
diagonal value at cost $O(AnP)$. By \eqref{eq:hr} the radial
coefficient $r^4 h_*(r)$ is $(2nv+O(1))/\pi$ at $r=\e^{-nv}$.
The four quadrants and the angular integral $1/2$ give the factor
$4/\pi$ in \eqref{train:transport}.

For \eqref{train:matrix} take first $0<d<1/10$. In the source
variable cut off smoothly to the exterior of $2d$, using a radial
factor equal to one outside $3d$. Hold the cutoff fixed when
differentiating. At zero this exterior derivative is diagonal with
the required leading term by parity and \eqref{train:polar}.
The transition annulus costs $O(A(1+\log(1/d)))$ when it meets the
support. Moving the derivative to $(x,y)$ costs at most
\[
 CA\left(1+d\int_{\max(2d,\e^{-4Sn})}^1
                   \frac{1+\log(1/r)}{r^2}\dd r\right)\le AnP
\]
by \eqref{eq:globalK}. The local part is absent if $3d<\e^{-4Sn}$.
Otherwise assume $|x|=d$. In the disk of radius $d/4$ about $(x,y)$
the horizontal derivative of the scalar is bounded a.e. by
$AP/(nd)$. Transfer this derivative to the scalar using a smooth
disk cutoff with derivative $O(1/d)$. The local $L^1$ norm of $K$
is $O(d(1+\log(1/d)))$, and the remaining annulus of comparable
radii costs $O(A(1+\log(1/d)))$ by the first kernel derivative.
This proves \eqref{train:matrix} for the first column.

Since $\operatorname{tr}D\bar u=0$, it remains to control the curl.
Use
$\partial_1\bar u_2-\partial_2\bar u_1=-\log(1-\Delta)\bar\theta$.
For a bounded Lipschitz scalar $v$ the identity
\[
 \log(1-\Delta)v=\int_0^\infty(v-G_h*v)\e^{-h}\frac{\dd h}h
\]
follows from the Fourier symbol by integrating
$(1-\e^{-h|\xi|^2})\e^{-h}/h$, or by smoothing first. The difference
is bounded by $C\min(\linf v,\sqrt h\,\Lip(v))$. Here
$\linf{\bar\theta}\le A$ and $\Lip(\bar\theta)\le AP\e^{4Sn}$,
so the curl costs $O(AnP)$. All these derivatives are continuous
by translation continuity of $K\in L^1$ acting on the bounded
weak derivatives of $\bar\theta$. For $|y|=d$ start with the
vertical column. At zero use parity directly, and at $d\ge1/10$
use separation from the support. This proves \eqref{train:matrix}.

Integrating each diagonal derivative from its coordinate axis gives
\begin{equation}\label{train:ratio}
 \left(-\frac{\bar u_1}{x},-\frac{\bar u_2}{y}\right)
       = An^2\Pi(\tau,s-|z|)(1,-1)+O(AnP)
\end{equation}
when $1/4\le X,Y\le5S$. Indeed, multiplying one coordinate by
$v\in(0,1]$ changes $q_d$ by at most $|\log v|/n$, and
$\linf{\Pi_q}\le CS$. For a bounded odd-odd error $e_0$ on the
plane the analogous absolute sum of velocity ratios in this region
is at most $P n^2\linf{e_0}$. For a separation $h<1/2$, the near
integral of $K$ costs $Ch(1+\log(1/h))$ and the exterior difference
costs $Ch(1+\log^2(1/h))$ by \eqref{eq:globalK}. Apply this modulus
to the point and its projection onto the corresponding axis.

\subsection{Initial data and continuation through all the stages}

Define
\[
 B(\tau)=\int_0^\tau\Pi_\infty(v)\dd v,\qquad
 r_n=\exp\big(-n(20S+4+B(T))\big),\qquad
 \delta_n=r_n\e^{-8Sn}.
\]
Choose a nonnegative smooth $\psi$ supported compactly in
$(1/2,3/2)^2$ with $\nabla\psi(1,1)=(1,0)$. In the first quadrant
set
\begin{equation}\label{train:marker}
 p_n(x,y)=r_n\psi\left(1+\frac{x-r_n}{\delta_n},
                        1+\frac{y-r_n}{\delta_n}\right)
\end{equation}
and extend by odd reflections. This small component will record the
gradient. To prescribe a fixed background, take any $\Theta\in\calA$.
Multiply $\Theta$ by a fixed smooth radial cutoff between zero
and one evaluated at $w/h_n$, with $h_n=n^{-(1-\sigma)/2}$.
Choose it so the result $\Theta_n$ vanishes within radius $h_n$
and agrees with $\Theta$ outside radius $2h_n$.
Since $\Theta$ is odd in both coordinates,
$\Theta=O(|w|^2)$ and $D\Theta=O(|w|)$ near zero, whence
$\Theta_n\to\Theta$ in $C^1$. Put
\[
                  f_n=\bar\theta(0)+p_n+\Theta_n .
\]
The three supports are disjoint. Thus $f_n\in\calA$ for large $n$,
and $\ell(0)=8Sn+O(1)$.

\begin{lemma}\label{train:life}
The solution is smooth through $T/(An)$. Write $\theta_i$ for
the transport of $\bar\theta(0)+p_n$ by the true velocity. Throughout
this interval
\begin{align}
 \linf{\theta_i-\bar\theta}&\le AE/n,\label{train:sup}\\
 \sup_{x,y}|Du(t,x,y)-An^2\Pi(\tau,q_d)D_0|_{\rm op}
       &\le AnE,\qquad d=\max(|x|,|y|).\label{train:true}
\end{align}
On every path starting in the support of $\bar\theta(0)$ the
coordinates $(X,Y)$, taken after reflection into the first
quadrant, stay within $E/n$ of their values
under \eqref{train:transport} from the same initial label.
\end{lemma}

\begin{proof}
Work on the common smooth interval given by
Proposition~\ref{prop:local}. The speed is bounded uniformly since
$K\in L^1$ and the amplitude is at most one. The elapsed physical
time is $O(n^{\sigma-1})=o(h_n)$. Thus the outer transport
$\theta_o=\theta-\theta_i$ stays at distance at least $h_n/2$
from zero and the inner support lies within radius $h_n/4$.
On the outer support the derivative of the inner velocity is at most
$C h_n^{-2}(1+\log(1/h_n))\norm{\theta_i(0)}_1=o(1)$ by separation
and the exponentially small initial area. The outer gradient
$G_o=\linf{\nabla\theta_o}$ therefore satisfies
$G_o'\le G_o(C G_o+1)$ a.e., using $K\in L^1$. It stays bounded
on this slab from its uniform initial bound. The outer velocity
derivative and both its axis ratios are consequently $O(1)$.

Let $\mathcal R(\tau)=A^{-1}\linf{\theta_i-\bar\theta}$.
On $1/4\le X,Y\le5S$ the preceding velocity estimates give
\begin{equation}\label{train:defect}
 |s'|+|z'-\Pi(\tau,s-|z|)|\le P(n^{-1}+\mathcal R(\tau))
\end{equation}
along the true flow, with derivatives in $\tau$. The outer term
costs $O(1/(An^2))\le O(1/n)$. The right side of
\eqref{train:defect}, multiplied by a further factor $P$, bounds
the defect of $A^{-1}\bar\theta$ along the flow. Outside the
profile support its derivatives vanish almost everywhere. The
integrated bound follows by the Lipschitz chain rule on almost
every path, using Fubini and area preservation, then continuity.
Since $\mathcal R(0)\le1/n$, Gronwall proves \eqref{train:sup} without
a derivative assumption on the actual scalar. A second Gronwall
estimate in \eqref{train:defect} gives the label comparison up
to first exit from this region. The ideal support bounds of
Lemma~\ref{train:marks} and $E/n=o(1)$ exclude such an exit.

For a bounded Lipschitz error $v$ and $0<\rho<1/2$, splitting
the derivative convolution with a smooth cutoff at $\rho$ gives
\begin{equation}\label{train:cut}
 \linf{D(K*v)}\le C\rho(1+\log(1/\rho))\Lip(v)
       +C(1+\log^2(1/\rho))\linf v .
\end{equation}
The first term places the derivative on $v$ near zero. Integrating
the exterior derivative and differentiating the cutoff costs the
second term by \eqref{eq:globalK}. Take $B_0=10S+10+2B(T)\le P$.
While $\ell(t)\le B_0 n$, use $v=\theta_i-\bar\theta$ and
$\rho=\exp(-(B_0+4S+2)n)$. The first term is exponentially small
and \eqref{train:sup} bounds the second by $AnE$. This proves
\eqref{train:true} using \eqref{train:matrix} and the outer bound.
Integrating the Euclidean gradient inequality along characteristics,
then converting to $\gradsize$ with a fixed factor, gives
\[
            \ell(t)\le 8Sn+nB(\tau)+O(E)<B_0 n .
\]
Here $\Pi(\tau,q_d)\le\Pi_\infty(\tau)$ is essential for the
coefficient of $nB$. This strict bound closes the bootstrap.
The continuation criterion of Proposition~\ref{prop:local}
gives the entire interval, including its right endpoint.
\end{proof}

\subsection{Reading the strain on the solution}

\begin{proof}[Proof of Theorem~\ref{train:thm}]
Lemma~\ref{train:life} applies beyond $t_{k+1}$ since
$An t_{k+1}=2\sum_{j=1}^k d_j<T$. At the origin
\eqref{train:true} gives
\begin{equation}\label{train:origin}
 Q(t)=An^2\Pi_\infty(\tau)+O(AnE),\qquad
 \int_0^t Q(v)\dd v=nB(\tau)+O(E).
\end{equation}
The trace \eqref{train:trace} equals $h_0$ on every pause.
During plateau $j$ it contributes exactly
$\kappa S_j^{2-\sigma_0}$ above $b$ to $\Pi_\infty$.
Since $An^2 S_j^{2-\sigma_0}=R_j^{2-\sigma}$, this gives the
assertions about $Q$. Subtract \eqref{train:polar} at the two
bounding radii of $E_j$. In that annulus the outer scalar vanishes,
and the cost of replacing $\bar\theta$ by $\theta$ is bounded by
$C(AE/n)(n S_j)^2$ by \eqref{train:sup} and \eqref{eq:hr}.
This is $o(n^{2-\sigma})$ uniformly. Before stage $j$ all the
earlier trace terms vanish on $S_j<v<2S_j$. This proves the claims
about $Q_j$. On later stages only the extra term can contribute
to its diagonal integral, at cost at most
$C\lambda S_j^{-\eta}R_j^{2-\sigma}$ in addition to the same error.
In the specified cones the two log coordinates differ
from $\log(1/|w|)/n$ by $O(1/n)$. Evaluating the trace where $\omega$
in \eqref{train:trace} equals one, with the scalar error and the
Lipschitz error bounded by $AE/n$, proves \eqref{train:amplitude}.

We next compare the marker with the exact origin strain, keeping
an additive bounded error in \eqref{train:read}. Every particle of
the marker stays in the disk of radius $\e^{-10Sn}$, by the bound
$C r_n\exp(nB(\tau)+O(E))$ obtained from \eqref{train:true} and
$u(t,0)=0$. By the label comparison the transported profile has
distance at least $\e^{-5Sn}$ from zero. The same is true of the
outer part. Their velocity derivatives vary on the marker disk by
at most
\[
       C\e^{-10Sn}\int_{|w|>\e^{-5Sn}/2}|D^2K(w)|\dd w
                 \le C(1+Sn)\e^{-5Sn}.
\]
The transported marker itself has supremum $O(r_n)$ and Lipschitz
constant at most $C\e^{B_0 n}$ by the gradient estimate along its
particles. Applying \eqref{train:cut} with the same $\rho$ as before
bounds its velocity derivative by $O(\e^{-n})$. Thus by parity
\[
          Du(t,x,y)=Q(t)D_0+O(\e^{-n})
                    \qquad (|(x,y)|\le\e^{-10Sn}).
\]
In particular $Q(t)\ge bAn^2/2$ for large $n$ by \eqref{train:origin}.
Along $c_n$ from $(r_n,r_n)$ the gradient $v$ starts from
$(\e^{8Sn},0)$ and satisfies $\dot v=-Du^\top v$.
The slope $\xi=v_2/v_1$ satisfies
$\dot\xi=-2Q\xi+O(\e^{-n})(1+|\xi|)^2$. At both boundaries
$\xi=\pm1/2$ the vector field points inward. Integration of
$\dot v_1/v_1=Q+O(\e^{-n})$ keeps $v_1>0$ and gives the lower
bound in \eqref{train:read}. The operator norm on the disk gives
the matching upper bound for all marker gradients. For the profile
the initial gradient is at most $AP\e^{4Sn}$, so its transported
logarithm is at most $4Sn+nB(\tau)+O(E)$, strictly below the
marker bound by \eqref{train:origin}. The outer gradient is bounded.
This proves \eqref{train:read}.

To evaluate $\ell_c$, follow the labels of the comparison profile
and first use ideal log coordinates. A mark from stage $l$ has
$s\le2S_l$, and before its crossing $X=q$ increases. If a complete
pulse $i$ precedes the crossing and the value of $X$ at its end
is at most $2S_{i+1}$, then $X\le2S_i$ at its start. Otherwise
the main pulse alone would add at least
$D\kappa(\int g)S_i^{1+\eta}>2S_{i+1}$. Iterating backwards from
$l-1$ gives $X(0)\le2S_1$ for every mark. During stage $j$ the
marks from $l\ge j+1$ have $X\le2S_{j+1}$, and the others have
$q\le s\le2S_j$. The base labels have $s\le2$. These bounds
transfer to the true paths with errors at most $E/n$.
On the marker disk $\partial_2u_2>0$. The vertical velocity vanishes
on the horizontal axis, so marker heights in absolute value stay at
least $r_n/2$. The centered quotient of this part remains bounded,
as does that of the outer part by its gradient bound.
Since $\e^{-nq}\le |(x,y)|\le\sqrt2\,\e^{-nq}$, these facts give
$\ell_c(t)\le C n S_j$ throughout stage $j$.

For a lower bound take a label crossing the diagonal on plateau $j$
at $s/S_j$ where $\omega=1$. Its ideal $q$ there is at least $S_j$.
Whenever $q<S_j$ on this stage, in either time direction,
\[
        |q'|\le b+C\lambda S_j^{-\sigma_0-\eta}q^2 .
\]
Traversing $[cS_j,2cS_j]$ would require a change of $cS_j$,
whereas integration on this range gives at most
$bT+C\lambda D c^2 S_j<cS_j$, taking $c>0$ small and $S_1$ large.
Thus $q\ge c S_j$ on the entire stage. The true label has amplitude
$A S_j^{-\sigma_0}$, and the cost of its logarithm is
$O(\log n+\log S)=o(n)$. The label comparison gives the desired
lower bound, including on the final pause.

Finally let $C_1=D\kappa\int g$. The integrated main contribution
of pulse $i$ to $nB$ is $C_1 R_i$, while the extra term contributes
at most $C nS_i$. Summing the geometric progressions and using
\eqref{train:read} and \eqref{train:origin} gives
\begin{align*}
 \ell(t_j)&=8Sn+C_1\frac{R_j-R_1}{4^{1+\eta}-1}+O(n S_j+E),\\
 \ell(t_j+\Delta_j)-\ell(t_j)&=C_1 R_j+O(n S_j+E).
\end{align*}
The change during the pause is $O(n+E)$. For $\eta>0$ and
$j\ge\alpha k$ we have $nS+nS_j+E=o(R_j)$ uniformly. This proves
\eqref{train:late}. The final ratio is comparable to
$S_k^\eta\asymp(\log n)^{\eta/C_*}$ by \eqref{train:choice}.
\end{proof}

\subsection{Initial cost of the supply}

For $\rho\ge0$ put
\[
 [f]_\rho=\sup_{0<|x-y|\le1/2}
          \log^\rho(\e/|x-y|)\,|f(x)-f(y)|.
\]
For $\sigma>0$ the data constructed from any fixed $\Theta\in\calA$
satisfy
\[
 \linf{f_n-\Theta}+[f_n-\Theta]_\rho\longrightarrow0
             \quad(0\le\rho<\sigma),\qquad
 [f_n-\Theta]_\sigma\ge c S_k^{\sigma-\sigma_0}.
\]
Indeed the outer difference tends to zero in $C^1$. For the inner
part use the amplitude $A$ and slope at most $\e^{9Sn}$, splitting
at separation $A\e^{-9Sn}$. This gives
$C_\rho A(1+Sn+|\log A|)^\rho=o(1)$ for $\rho<\sigma$.
For the reverse bound take the initial label marked on the final
plateau where $\omega=1$. At that label $s\ge S_k$, so the distance to
one axis is at most $\e^{-nS_k}$. Its scalar is $A S_k^{-\sigma_0}$,
while the background there is $O_\Theta(\e^{-nS_k})$. Compare
with the projection onto that axis.

The ideal flow conserves $s$. Hence on all true profile paths the
label estimate also gives
\[
  \left|\log\frac{x(t)y(t)}{x(0)y(0)}\right|\le C E=o(n)
\]
in the first quadrant. All pulse labels begin in the common
horizontal range $1/2\le X(0)\le2S_1$, with $Y(0)=2s-X(0)$.
Thus the initial vertical coordinate already supplies the large
product depth. For one fixed smooth odd-odd datum the inequality
$|f(x,y)|\le xy\linf{\partial_{12}f}$ would force a gain of at least
$2R-O_f(\log R)$ in $\log(1/(xy))$ to deliver a scalar of size
$R^{-\sigma}$ to radius $\e^{-R}$. This transfer remains open for a
single smooth datum.

%% file: 17-transfer.tex
\section{Transport beyond the initial coordinate depths}\label{transfer:sec}

Take $m(r)=\log(1+r^2)$ on the whole plane. The paths in
Section~\ref{train:sec} nearly
conserve the product of the coordinates on the logarithmic scale.
We now use a second center of strain on the horizontal symmetry axis.
This produces a gain in the logarithm of the reciprocal product.
With a signed preparation we also obtain a gain over both initial
coordinate depths. We give smooth-solution alternatives throughout
this section.

Use $H$ in the sense of \eqref{eq:h}, so that for the odd-odd
solutions considered here
\[
 Q(t)=-\partial_1u_1(t,0)=\int_{\R^2}H(w)\theta(t,w)\dd w
\]
by \eqref{eq:mixed}. Write
\[
 h(x,y)=\log\frac1{|xy|},\qquad
 h_1(x,y)=\log\frac1{|x|},\qquad h_2(x,y)=\log\frac1{|y|}
\]
off the axes. For $0<U<V$ let
\[
 \mathcal B(U,V)=\big\{w=(x,y)\in(0,\infty)^2\ \big|\
       U\le\log(1/|w|)\le V,\quad 1/4<y/x<1/2\big\}.
\]

\begin{theorem}[Gain in product depth]\label{transfer:thm}
For all sufficiently large integers $N$ there are odd-odd
$f_N\in C_c^\infty((-1,1)^2)$, supported away from the axes, and
times $\mathcal T_N\asymp(\log N)/N$ with the following properties.
The data satisfy $0\le f_N\le1$ in the first quadrant,
$\linf{f_N}=1$, $\log(\e+\gradsize(f_N))\le CN$, and
\[
                       H_N=\sup_{f_N(w)\ne0}h(w)\asymp N .
\]
Either $T_*(f_N)\le\mathcal T_N$, or the smooth solution has an
interval $I_N\subset[0,\mathcal T_N]$ and a single band
$\mathcal B_N=\mathcal B(U_N,V_N)$ such that
\begin{gather}
 |I_N|\ge c/N,\qquad \inf I_N\ge c(\log N)/N,\qquad
 U_N\asymp N,\qquad V_N-U_N\asymp N,\label{transfer:scales}\\
                    \inf_{\mathcal B_N} h\ge H_N+cN .\label{transfer:product}
\end{gather}
For every $t\in I_N$,
\begin{align}
 |\{w\in\mathcal B_N\mid\theta(t,w)\ne1\}|
            &\le \e^{-2V_N-cN},\label{transfer:area}\\
 Q(t)\ \ge\ \int_{\mathcal B_N} H(w)\theta(t,w)\dd w
            &\ge cN^2 .\label{transfer:strain}
\end{align}
Here and below the positive constants are independent of $N$.
\end{theorem}

The first alternative implies $\limsup_{t\uparrow T_*}\gradsize(\theta(t))=\infty$
by Proposition~\ref{prop:local}. The proof does not decide which
alternative occurs. In the second, the gain holds on a whole band
at once, with an exceptional area exponentially small even relative
to the innermost unit interval of radial log depths.

\subsection{Two regions and the time scales}

We give the construction at a time called the setup time, taken
as zero for Theorem~\ref{transfer:thm}. The datum is a sum of two
odd-odd components, each subsequently transported by the full
velocity. An exterior component prescribes, to leading order, a
time-dependent diagonal strain in the small disk containing the
local component. We will use only its total strain there. This
allows a change to a signed exterior in Theorem~\ref{transfer:normal}.

Put $\tau=Nt$ and use primes for derivatives in $\tau$. Fix
\[
 \kappa=2/\pi,\quad X_0=50,\quad a_0=\e^{-NX_0},\quad
 a_*=10^{-4},\quad b_N=b_*/\log N,\quad 0<b_*\le10^{-3}.
\]
The exact choice of $b_*$ will be made late in the proof. Define
\begin{equation}\label{transfer:clock}
 \begin{split}
 p_0(\tau)&=b_N+a_*\e^{-\tau},\qquad
 X_p(\tau)=X_0+\int_0^\tau p_0(v)\dd v,\\
 E(\tau)&=N\exp\left(-\kappa\int_0^\tau X_p(v)\dd v\right).
 \end{split}
\end{equation}
For large fixed $R_c$, small fixed $\rho>0$ and fixed waiting
time $D>0$, put
\begin{equation}\label{transfer:times}
 \begin{gathered}
 E(T)=R_c/\rho^3,\qquad T_s=T+D,\qquad T_f=T_s+2,\\
 T_h=T_f+\log N,\qquad \mathcal T_N=T_h/N .
 \end{gathered}
\end{equation}
The equation for $T$ has a unique positive solution for large $N$.
We have $T\asymp\log N$, $T_s<\log N$. Fix a nonnegative smooth
$g$ supported compactly in $(0,2)$, with integral one and
$\linf g\le1$. Set
\begin{equation}\label{transfer:p}
 p(\tau)=p_0(\tau)+g(\tau-T_s),\quad
 X_*(\tau)=X_0+\int_0^\tau p(v)\dd v,\quad X_f=X_*(T_f).
\end{equation}
In particular $X_p(T_s)<50.01$, $51<X_f<51.01$ and
$\int_0^{T_h}p<2$. The displacement by one between $T_s$ and
$T_f$ will be used only after a thin set of labels has spread
horizontally relative to the moving center.

We use the following direct consequences of \eqref{eq:globalK},
\eqref{eq:asymK} and \eqref{eq:hr}. For $0<r=|w|\le1/2$,
\begin{equation}\label{transfer:kernel}
 \begin{split}
 |D^jK(w)|&\le C_j(1+\log(1/r))r^{-1-j}\quad (0\le j\le3),\\
 K(w)&=-\frac{Jw}{\pi r^2}\log(1/r)+O(r^{-1}),\\
 H(w)&=\big(\kappa\log(1/r)+O(1)\big)\frac{w_1w_2}{r^4}.
 \end{split}
\end{equation}
The tails of these kernels are integrable. The radial coefficient
of $H$ is positive at all radii by Section~\ref{sec:strain}.

\subsection{Controlling a profile over a growing interval}

We prove the exterior estimate on $[0,T_h]$ in scaled time. Throughout
the construction, estimates about an evolution are restricted to
the interval on which the smooth solution exists. Write $u_e$ for
the velocity of the transported exterior component, and
$p_e=N^{-2}\partial_2(u_e)_2(t,0)$.

\begin{lemma}\label{transfer:exterior}
There are smooth odd-odd exterior data $f_e$ with values in $[0,1]$
on the first quadrant, with $\log(\e+\gradsize(f_e))\le CN$, for
which the following holds on any interval from setup on which
the local component is odd in each coordinate, has support in $|w|\le\e^{-30N}$
and has amplitude at most one. The exterior support, after reflection
to the first quadrant, stays in
\begin{equation}\label{transfer:box}
 1/4<X,Y<12,\qquad
 X=N^{-1}\log(1/x),\qquad Y=N^{-1}\log(1/y).
\end{equation}
Uniformly for $0\le\tau\le T_h$,
\begin{equation}\label{transfer:forcing}
 p_e=p+O(N^{-1/10}),\qquad
 Du_e(t,w)=N^2p_e\operatorname{diag}(-1,1)+O(\e^{-N})
              \quad (|w|\le\e^{-15N}).
\end{equation}
\end{lemma}

The comparison needs some care since $T_h$ grows with $N$. We
first give estimates in the coordinates of \eqref{transfer:box}.
For a smooth $G(X,Y)$ supported there, extend by zero in the
logarithmic variables and by odd reflections in physical space.
Use $u_G$ for its physical velocity. Put $q=\min(X,Y)$,
$0<\alpha<1/4$, and
\[
 \mathcal H=1+\|G\|_{C^{1,\alpha}},\qquad m_G=\sup_v|G(v,v)|,
\]
\[
 B_G=\left(-\frac{(u_G)_1}{N^2x},-\frac{(u_G)_2}{N^2y}\right),
 \qquad
 \Pi_G(q)=\frac4\pi\int_0^{\max(q,0)}vG(v,v)\dd v .
\]
On the enlarged box $1/8<X,Y<13$ we have
\begin{align}
 \linf{B_G-(\Pi_G(q),-\Pi_G(q))}&\le C\mathcal H/N,\label{transfer:value}\\
 \linf{\nabla B_G}&\le C(m_G+\mathcal H/N),\label{transfer:first}\\
 [\nabla B_G]_{C^\alpha}&\le C N^\alpha
              (\linf G+\mathcal H/N).\label{transfer:holder}
\end{align}
Here derivatives and the Hölder seminorm are in $X,Y$.
The proof of \eqref{train:polar}--\eqref{train:ratio} on a fixed
box gives \eqref{transfer:value}, and the normalized origin strain
equals $\Pi_G(+\infty)+O(\mathcal H/N)$. Indeed the angular
replacement costs $C\mathcal H/N$ after normalization. All
cutoff errors before division by $N^2$ cost $CN\mathcal H$,
including the curl by the heat formula.

We verify the derivative estimates. Suppose $x\ge y$, fix
$d=x$ at the observation point, and use normalized physical
variables $(\xi,\zeta)$ at $(d\xi,d\zeta)$ on
$3/4<\xi<5/4$, $0<\zeta<2$. From $u_G/(dN)$ subtract the linear
field at zero of the exterior sources cut off smoothly between
radii $4d$ and $6d$. This diagonal field contributes constants to
the ratios. Denote the remainder by $V$. Logarithmic differentiation
of the ratios cancels a factor $1/N$, so it suffices to bound
\begin{equation}\label{transfer:entries}
 \frac{V_1}{\xi},\quad\partial_\xi V_1,\quad
 \zeta\partial_\zeta V_1,\quad\frac{V_2}{\zeta},\quad
 \frac{\partial_\xi V_2}{\zeta},\quad\partial_\zeta V_2
\end{equation}
by $C(m_G+\mathcal H/N)$ in supremum and by
$C(\linf G+\mathcal H/N)$ in local $C^\alpha$ in
$(\log\xi,\log\zeta)$. We need only $|\log\zeta|\le14N$.
This proves \eqref{transfer:first}--\eqref{transfer:holder} for
increments below $c/N$ in the scaled box. Larger increments use
the supremum, and interchanging the two coordinates covers $y\ge x$.

For the exterior Taylor remainder the normalized derivatives up to
order three cost $C(m_G+\mathcal H/N)$. Indeed on any circle the
absolute angular mean of the physical scalar is at most this bound,
by comparison with the diagonal value and integrability of the two
angular logarithms. For the second derivative the annuli at radii
$2^j d$ cost at most $C 2^{-j}$ times this bound by
\eqref{transfer:kernel}, and the third derivative costs a further
factor $2^{-j}$. Taylor's formula gives the lower orders. The
second component is odd in $\zeta$, so one obtains both quotients
by $\zeta$ by averaging a vertical derivative. The same smooth
bounds apply to local sources separated horizontally from the patch,
in particular those with absolute horizontal coordinate below $d/2$.
Use cutoffs even in each coordinate, taking the horizontal transition
between $d/2$ and $5d/8$ in absolute value.

The remaining scalar $f$ in normalized variables is localized
where the absolute horizontal coordinate is bounded above and
away from zero. Its kernel $K_d(v)=dK(dv)/N$ satisfies, on bounded
disks,
\[
 |D^jK_d(v)|\le C_j |v|^{-1-j}L_d(|v|),\qquad
         L_d(r)=1+N^{-1}\log^+(1/r).
\]
We have $|f|\le C m_G+C(\mathcal H/N)(1+|\log|\zeta||)$.
When a horizontal derivative hits the scalar rather than the
cutoffs, the resulting function $a$ satisfies
$\sup_\zeta\|a(\cdot,\zeta)\|_{C^\alpha}\le C\mathcal H/N$.
Terms differentiated on the cutoffs are separated from the whole
vertical segment of the patch down to zero and have the preceding
smooth bounds. These facts bound $V_1,\partial_\xi V_i$ by moving
the horizontal derivative onto the source. The vertical logarithm
is uniformly integrable against the translated kernel on bounded
disks by Hölder with kernel exponent $3/2$. The kernel translation
cost in $L^1$ at distance $l<1/2$ is at most
$Cl(1+\log^2(1/l))$ on these disks, by splitting at $2l$.
This gives the desired Hölder bounds. Use
$\partial_\zeta V_2=-\partial_\xi V_1$ and vertical averaging for
$V_2/\zeta$.

For $\partial_\xi V_2/\zeta$, the vertical derivative of
$(K_d)_2*a$ is bounded by $C\mathcal H/N$. On each annulus
subtract the source value at the horizontal center, using oddness
of $\partial_2(K_d)_2$ in the horizontal displacement. The cost
on radius $r$ is at most $C(\mathcal H/N)r^\alpha L_d(r)$,
summable on dyadic radii. This argument with smooth inner cutoffs
also justifies the derivative distributionally. By oddness in
$\zeta$ this proves the quotient bound and a Lipschitz estimate
in $\log\zeta$. For horizontal increments use the kernel difference
between heights $\zeta$ and zero centered at $(\xi,0)$. The part
within $8\zeta$ has $L^1$ norm $O(\zeta L_d(\zeta))$, so move
the increment onto $a$. On smooth annuli of radii $r\ge4\zeta$
the kernel difference and its horizontal derivative have $L^1$
norms bounded by $C\zeta L_d(r)$ and $C\zeta L_d(r)/r$.
The derivative here acts on the product with the annular cutoff.
Both the localized difference and its derivative have zero horizontal
integral at each fixed vertical coordinate.
Subtract the horizontally constant source, also when estimating
the derivative along the increment. At horizontal separation $l$
the cost on an annulus is at most
\[
 C(\mathcal H/N)\zeta L_d(r) r^\alpha\min(1,l/r).
\]
Here $L_d(r)\le C$ on the required log box. Summation and division
by $\zeta$ prove the horizontal estimate.

For the remaining entry use
$\partial_\zeta V_1=\partial_\xi V_2+N^{-1}\log(1-\Delta)\theta_G$,
where $\theta_G$ denotes the physical scalar. At height $h=d\zeta$
the heat formula gives
\[
 \log(1-\Delta)\theta_G
       =2\log(1/h)\theta_G+O(\linf G+\mathcal H/N).
\]
Indeed below heat time $h^2$ use the local Lipschitz bound
$C\mathcal H/(Nh)$ within distance $c h$ and Gaussian tails.
Above $h^2$ use oddness to bound the heat average by
$C\linf G h/\sqrt v$ at heat time $v$. Multiplication by $\zeta/N$
gives the required supremum by comparison with the diagonal,
using $\zeta(1+|\log\zeta|)\le C$. For normalized separations
$l<\zeta/16$ localize $\theta_G$ with a smooth cutoff of physical
radius $h/4$, equal to one through $h/8$. The localized Lipschitz
constant is $C(\linf G+\mathcal H/N)/h$. For this part the heat
difference at the two points costs at most this constant times
$C\min(\sqrt v,dl)$. The complementary heat convolution has
gradient bounded by $C\linf G v^{-1/2}\exp(-c h^2/v)$ there.
Integrating and dividing by $N$ bounds the multiplier increment by
\[
 C(\linf G+\mathcal H/N)(l/\zeta)(1+N^{-1}\log^+(1/l)).
\]
This gives the claimed Hölder estimate after multiplication by
$\zeta$. For larger separations both heights are $O(l)$ and the
separate bounds suffice. This proves \eqref{transfer:entries}
and hence the log-coordinate estimates.

\begin{proof}[Proof of Lemma~\ref{transfer:exterior}]
Use $s=(X+Y)/2$, $z=(X-Y)/2$. Choose smooth nonnegative shapes
$w_b,w$ compactly supported in $(6,6.4),(7,7.6)$, respectively,
each normalized by $(4/\pi)\int r w_i(r)\dd r=1$ and bounded by
$1/2$. The trace and the reference field are prescribed by
\begin{equation}\label{transfer:trace}
 \begin{split}
 \gamma(v)&=a_*\e^{-v}+g(v-T_s),\qquad
 f(v,s)=b_Nw_b(s)+\gamma(v)w(s),\\
 \Pi(v,q)&=\frac4\pi\int_0^{\max(q,0)} r f(v,r)\dd r,\qquad
 \bar F_\tau+\Pi(\tau,s-|z|)\bar F_z=0 .
 \end{split}
\end{equation}
We have $\int_0^{T_h}\|\Pi_q\|_\infty\dd\tau\le C$.
As in Lemma~\ref{train:marks}, let $\Psi_{u,v}$ be the flow from
$v$ to $u$ of the scalar equation $q'=\Pi(\tau,q)$. For $s$ in
the pulse interval prescribe the initial value $\gamma(v)w(s)$ at
\[
 z_0(v,s)=\Psi_{0,v}(s)-s,\qquad
 \partial_v z_0=-\partial_s\Psi_{0,v}(s)\Pi(v,s),\qquad
                     \partial_s\Psi_{0,v}(s)\asymp1 .
\]
For $0\le v\le T_h$, this is the initial coordinate of the path
ending at $z=0$ at time $v$, since it has $z\le0$ up to that time.
The crossing speed $\Pi(v,s)$ is at least $b_N$. Extend the
formula for $z_0$ smoothly to short fixed intervals past both
endpoints, using the same scalar equation there, and cut the marks
off smoothly to zero within these extensions, unchanged near the
endpoints. In particular the extension to negative $v$ uses the
smooth formula, with no absolute value in its defining ODE.
For the base use $b_Nw_b(s)$ times a smooth cutoff equal to one for
$|z|\le1/4$ and zero for $|z|\ge1/2$. The base diagonal preimages
are in this plateau because $b_NT_h<1/4$. Extend by zero elsewhere.
This gives smooth initial values between zero and one whose
reference transport has the required trace. All labels in the support stay
strictly inside \eqref{transfer:box} with a fixed margin. Indeed
the absolute displacement on either side of a crossing is at most
$\int_0^{T_h}p<1.1$, and the time extensions can be taken short
enough that $|z|<1.2$ for every marked label.

All initial derivatives in the log coordinates through order two
cost at most a power of $\log N$. This follows by differentiating
the scalar flow, using the bounded integrals of the first two
spatial derivatives of $\Pi$ and the inverse bound $C/b_N$.
We need a better integrated estimate near diagonal preimages.
Put $W_b(s)=(4/\pi)\int_0^s r w(r)\dd r$ on the pulse interval.
The Lipschitz bound on $w$ implies $w(s)\le C\sqrt{W_b(s)}$
by integration to the left. Thus at the initial point marked
at $v$ the absolute $z$ derivative is at most
\[
 C\frac{|\gamma'(v)|w(s)}{b_N+\gamma(v)W_b(s)}
       \le C b_N^{-1/2}\frac{|\gamma'(v)|}{\sqrt{\gamma(v)}} .
\]
The $s$ derivative costs the same bound plus $C\gamma(v)$ since
$|\partial_s z_0|\le C$. On the pulse $|g'|\le C\sqrt g$ by
nonnegativity and bounded second derivative. Off the pulse the
last quotient is $O(\e^{-v/2})$. The cutoff extensions add at
most $C b_N^{-1/2}$ near the endpoints. These estimates hold with
a time tolerance of one on the $N^{-1/4}$ neighborhoods of the
diagonal preimages at time $\tau$, by the inverse bound and the
smooth extension of the crossing formula beyond the support of $w$.
Consequently the initial gradient there is bounded by
\begin{equation}\label{transfer:diag}
 \begin{gathered}
 D_0(\tau)=C\left[b_N+\e^{-\tau}
  +\sqrt{\log N}\left(\e^{-\tau/2}
       +\one_{\{\operatorname{dist}(\tau,\{0,T_s,T_f,T_h\})\le3\}}\right)\right],
 \\
 \int_0^{T_h}D_0\dd\tau\le C\sqrt{\log N}.
 \end{gathered}
\end{equation}
The neighborhood of the delayed pulse in this estimate has fixed
length even though $T_h-T_f=\log N$.

Write $G$ for the true exterior scalar in the $(X,Y)$ coordinates.
The local component contributes an exponentially small perturbation
to \eqref{transfer:value}--\eqref{transfer:holder}. Its mass in
absolute value is $O(\e^{-60N})$, and even three physical derivatives
of the kernel at distance $\gtrsim\e^{-13N}$ cost at most
$CN\e^{52N}$. In dividing a velocity component by a coordinate use
axis symmetry and average the corresponding derivative, keeping
the other coordinate at least $\e^{-13N}$. Two log derivatives of
this average cost only polynomial factors in addition to the three
kernel derivatives.

Compare the true and reference paths starting on the support, and
also paths ending at any diagonal point that could meet either
profile. Take the latter $s$ in a fixed small enlargement of the
two support intervals. Forward comparison excludes the other $s$
since the reference preserves $s$. All reference paths used here
stay a fixed distance inside the box. If $d(\tau)$ denotes the
maximal path discrepancy in these comparisons up to time $\tau$,
including all earlier ending times and using the same closed
enlargement for every diagonal endpoint, it is continuous up
to first exit. The integrable Lipschitz
bound on the reference field gives
\begin{equation}\label{transfer:compare}
 d(\tau)\le C\int_0^\tau\left(\mathcal H(v)/N+
       \sup_s|G(v,s,s)-f(v,s)|\right)\dd v+O(\e^{-cN}).
\end{equation}
This uses \eqref{transfer:value} and the bound on the difference
of the two pressure integrals by the diagonal discrepancy.
Work up to first exit from $d\le N^{-1/4}$,
$\mathcal H\le N^{1/2}$ and the support box. Matching at the
diagonal endpoint gives a trace discrepancy at most $D_0(v)d(v)$
by \eqref{transfer:diag}. Thus $\int m_G\le C$, and
\eqref{transfer:first} gives a bounded integrated Lipschitz
constant for the true log velocity.

Differentiation of the transport equation along paths first bounds
$\linf{\nabla G}$ by $(\log N)^C$. For a pair of paths the
gradient difference has the same linear growth coefficient and
a source bounded by the gradient supremum times the Hölder
seminorm of the velocity derivative times the separation to
power $\alpha$. Separations at different times are comparable.
Using \eqref{transfer:holder} therefore gives
\[
 \mathcal H\le C\big((\log N)^C+
         N^\alpha(1+N^{-1/2})(\log N)^{C+1}\big)=o(N^{1/2}).
\]
A fixed neighborhood of the transported support suffices for
these path comparisons, by its margin and the integrated Lipschitz
bound. Pairs at larger separation use the gradient supremum.
Gronwall in \eqref{transfer:compare} gives
\[
 d\le C N^{-1/2}(1+\log N)\exp(C\sqrt{\log N})=o(N^{-1/4}).
\]
This closes all the bounds. Use the origin version of
\eqref{transfer:value} and $\Pi(\tau,+\infty)=p(\tau)$ to
obtain the first assertion of \eqref{transfer:forcing}. On the
small disk the exterior second velocity derivative is at most
$CN\e^{12N}$ by radial integration. Symmetry and Taylor expansion
give the second assertion. The initial physical gradient bound
follows by the chain rule on \eqref{transfer:box}.
\end{proof}

\subsection{Local data and the moving center}

Choose constants $L_0>2$ and $0<\zeta_0<1/8$, to be fixed below.
Write
\[
 r_*=\rho^2,\qquad r_-=\rho^3,\qquad
                  Y_*=2X_f-X_0-r_-/2 .
\]
On the first quadrant use a smooth local scalar $f_{\rm loc}$
between zero and one, equal to one on the rectangle
\begin{equation}\label{transfer:rectangle}
 \zeta_0a_0\le x\le a_0-a_0\e^{-r_*N},\qquad
                  \e^{-Y_*N}\le y\le L_0 a_0 .
\end{equation}
For its support halve the two lower endpoints and the gap to $a_0$
on the right, and double the upper height. Use fixed smooth cutoff
shapes rescaled on the resulting transition intervals, and reflect
oddly. On this component at setup,
\begin{align}
 h_1&\le X_0N+O(1),\qquad h_2\le Y_*N+O(1),\label{transfer:initial}\\
 h&\le (2X_f-r_-/3)N,\qquad
 \log(\e+\gradsize(f_{\rm loc}))\le \max(X_0+r_*,Y_*)N+O(1)<60N.\notag
\end{align}
The exterior has smaller coordinate depths. The two components
are disjoint and give the asserted bounds on $f_N=f_e+f_{\rm loc}$
and $H_N$.
While the solution is smooth, reflection symmetry, conservation
along paths and incompressibility hold by Proposition~\ref{prop:local}.

Write $u_{\rm loc}$ for the local component of the velocity. For
a unit-bounded scalar odd in $x$ supported on $|x|\le b\ll1$ one has
\[
                   \linf{u_{\rm loc}}\le Cb(1+\log(1/b)).
\]
Within vertical distance $4b$, use the kernel integral in a disk
of radius $O(b)$ for observations with $|x|\le3b$ and the kernel
size times the area otherwise. At greater vertical distance $r$
pair horizontally reflected sources. This costs at most
$Cb^2(1+\log(1/r))\dd r/r^2$ for $r<1/2$, and $O(b^2)$ in the
tail. The estimate applies to both components.
By \eqref{transfer:forcing} the local support consequently satisfies
through $T_h$
\begin{equation}\label{transfer:strip}
 |x|\le b(\tau)=a_0\exp\left(-N\int_0^\tau p_e(v)\dd v+C_1\tau\right),
 \qquad |y|\le\e^{-40N}.
\end{equation}
Indeed $\log(1/b)\le60N$ and $p_e\ge p/2$ for large $N$. At a
first horizontal contact the strip estimate gives the strict
comparison for large absolute $C_1$, using oddness for the
exterior linearization error. The vertical growth rate in scaled
time is at most $Np_e+O(\e^{-N})$ with additive error $Cb$, so
variation of constants gives the stated vertical bound with room
to spare. This also closes the confinement hypothesis of
Lemma~\ref{transfer:exterior}.

Let $(a(\tau),0)$ be the path from $(a_0,0)$, so that $a'=u_1(a,0)/N$.
Write $X_a=N^{-1}\log(1/a)$. We prove up to $T_f$ that
\begin{equation}\label{transfer:marker}
 X_a=X_*+O(N^{-1/20}),\qquad \log^+(b/a)=O(\log N).
\end{equation}
For now assume
\begin{equation}\label{transfer:temporary}
                40\le X_a\le60,\qquad\log^+(b/a)\le N^{1/3}.
\end{equation}
The second bound of \eqref{transfer:marker} will follow from the
empty region constructed below.

\subsection{Strain at the origin and at the moving center}

Suppress time in spatial formulas. Define the physical integrals
\begin{equation}\label{transfer:pressures}
 \begin{split}
 P(v)&=\int_{|w|>2\e^{-v}}H(w)\theta(w)\dd w,\qquad
 P_a=P(\log(1/a)-\log2),\\
 S(R)&=-\int_{2d<|w|<a/4}H(w)\theta(a+w_1,w_2)\dd w,
        \qquad R=\log(a/d)>\log8 .
 \end{split}
\end{equation}
For $18N\le v\le62N$ the entire exterior component is included
in $P(v)$. The local sign and \eqref{transfer:kernel} yield
\begin{equation}\label{transfer:slope}
          P(v)\ge N^2 p_e,\qquad 0\le P_v(v)\le2\kappa v+C .
\end{equation}
Indeed the integral of $|\cos\phi\sin\phi|$ over the circle is two.
For $R\le N$ the integral $S$ is purely local, and
\begin{equation}\label{transfer:upper}
         |S(R)|/N\le\kappa X_a R+\kappa R^2/(2N)+C .
\end{equation}
The largest positive contribution comes from the unit step on the
left and zero on the right, the largest negative one from the
opposite step. Each half-circle has angular integral one.
Integration from $2d$ to $a/4$ gives the two displayed terms up to
bounded errors after division by $N$.

Here are the ratio estimates used below. Write
$F(\lambda)=(1+\lambda)\log(2+\lambda)$ for $\lambda\ge1$.
For $v=\log(1/x)$ in the above range and $1\le\lambda\le N^{1/4}$,
\begin{align}
 -u_1(x,y)/x &=P(v)+O(N F(\lambda))
                 &&(0\le y\le\lambda x),\label{transfer:origin}\\
 u_2(x,y)/y &=P(v)+O(N F(\lambda))
                 &&(y=\lambda x).\notag
\end{align}
Use the diagonal Taylor field at zero of sources beyond radius
$4(1+\lambda)x$. Its velocity remainder and the near integral
are each $O(N(1+\lambda)x)$ by \eqref{transfer:kernel}. The change
of cutoff costs $O(N\log(2+\lambda))$ in the strain. For any fixed
smaller top angle $\lambda>0$ the errors are $O_\lambda(N)$.
These arguments subtract the exterior linear field first. Thus
the constants in the local estimates remain absolute for a
fixed larger exterior amplitude once $N$ is sufficiently large.

At the marker $u_1(a,0)/a=-P_a+O(N)$. The angular fraction of
the strip above radius $b$ is at most $Cb/r$, so
\begin{equation}\label{transfer:common}
 0\le P_a-N^2p_e\le CN(1+\log^+(b/a)).
\end{equation}
Integration with \eqref{transfer:temporary} and
\eqref{transfer:forcing} gives
$|X_a-X_*|\le C(1+\log N)(N^{-2/3}+N^{-1/10})\le N^{-1/20}$
for large $N$, improving the first temporary bound.

For $x=a\pm d$, $16(1+\lambda)d<a$, $R\le N$, we have
\begin{align}
 \frac{u_1(x,y)-u_1(a,0)}{x-a}
    &=-P_a+S(R)+O(N F(\lambda)) &&(0\le y\le\lambda d),
                  \label{transfer:offset}\\
 \frac{u_2(x,y)}{y}
    &= P_a-S(R)+O(N F(\lambda)) &&(y=\lambda d).\notag
\end{align}
Again fixed smaller top angles cost $O_\lambda(N)$. In the
disk of radius $2a$ the derivative of the contribution from radii
above $4a$ differs from its value at zero by $O(N)$ since
$a\int_{4a}^{1/2}(1+\log(1/r))\dd r/r^2=O(N)$. The other sources
outside the centered disk of radius $a/4$ also cost $O(N)$ in
derivative near the marker. On each circular annulus centered at
the marker the derivative there is diagonal by reflection in $y$,
and the horizontal entry is the integral of $-H$ against the
translated scalar. Taylor expansion beyond centered radius
$4(1+\lambda)d$ costs $O(N(1+\lambda)d)$ in the velocity
difference, as does the near integral at either point. Adjusting
the cutoff to $2d$ costs $O(N\log(2+\lambda))$ in $S$. This proves
\eqref{transfer:offset}. In particular, along a fluid path the
logarithm of the relative offset obeys
\begin{equation}\label{transfer:relative}
             R'=-S(R)/N+O(F(\lambda)).
\end{equation}
Here the full $P_a$ cancels before the errors are estimated.
For fixed $0<\lambda<1$ the error in \eqref{transfer:relative}
is $O_\lambda(1)$, uniformly if $\lambda$ stays away from zero.

If $16(1+\lambda)d\ge a$, we only need the top inequality,
at $y=\lambda d$ with $0<x\le x_R=\e^{-20N}$.
For $1\le\lambda\le N^{1/4}$,
\begin{equation}\label{transfer:large}
 \frac{u_2(x,y)}y-\frac{u_1(x,y)-u_1(a,0)}{x-a}
                 \ge2N^2p_e-C(1+\lambda)N^{4/3}.
\end{equation}
Indeed the observation radius $r$ is at least $c a$ and at most
$C(1+\lambda)d$. Taylor expansion at zero with cutoff $4r$ and
the angular strip estimate give a local velocity bound
$CrN(1+\log^+(b/r))$. Use \eqref{transfer:temporary} there and
at the marker. The remaining exterior field is linear up to the
error in \eqref{transfer:forcing}. For a fixed $0<\lambda<1$
the same inequality holds with a constant depending on $\lambda$.

\subsection{Retention on the two sides}

We use the following consequence of smooth transport. If the
relative fluid velocity points out through each moving side of a
polygon, the measure of the part inside with scalar different
from a specified value cannot increase. Indeed every interior
point can be followed backwards inside the earlier polygons, and
the flow preserves area. We use strict side inequalities, with
invariant axes allowed, so the same comparison at a corner follows
from both incident inequalities. One may restrict a polygon at a
switching time. For the zero regions below we use a fixed outer
edge $x=x_R$. No side sign is needed there, since a collar of this
edge at all heights used is identically empty by
\eqref{transfer:box} and \eqref{transfer:strip}. A nonzero label
cannot have crossed the collar.

On $[0,T]$ take $\lambda=E^{1/4}$ and the regions
\begin{equation}\label{transfer:sides}
 \begin{aligned}
 D_L&=\{\zeta_0a<x<a-a\e^{-R_*},\
                   0<y<\min(L_0x,\lambda(a-x))\},\\
 D_R&=\{a+a\e^{-R_*}<x<x_R,\quad 0<y<\lambda(x-a)\}.
 \end{aligned}
\end{equation}
Here and below braces with coordinate inequalities denote subsets
of the first quadrant. We also retain the smaller region
\begin{equation}\label{transfer:tube}
       x=a-d,\qquad R_-<\log(a/d)<R_+,\qquad 0<y<d .
\end{equation}

Choose a sufficiently large absolute $C_2$ and set
\begin{equation}\label{transfer:edges}
 \begin{split}
 \chi_+&=C_2\big(\rho^4 E/N+E^{-3/4}\log(2+E)+\rho^2 N^{-1/20}\big),\\
 \chi_-&=C_2\big(E^{-1}+\rho^3 E^{-1/2}+\rho^3 N^{-1/20}\big),\\
 R_*&=E\left(\rho^2-\int_0^\tau\chi_+\right),\qquad
 R_+=E\left(\rho^2/2-\int_0^\tau\chi_+\right),\\
 R_-&=E\left(\rho^3+\int_0^\tau\chi_-\right).
 \end{split}
\end{equation}
The integrals in these definitions are in scaled time.
Since $-E'/E=\kappa X_p\ge\kappa X_0$ and $E(T)=R_c/\rho^3$,
\begin{align*}
 \int_0^T\chi_+&\le C\big(\rho^4+
        (\rho^3/R_c)^{3/4}\log(2+R_c/\rho^3)\big)+o_N(1)<\rho^2/4,\\
 \int_0^T\chi_-&\le C\big(\rho^3/R_c+
        \rho^3(\rho^3/R_c)^{1/2}\big)+o_N(1)<\rho^3/2 .
\end{align*}
First choose $R_c$ large, then $\rho$ sufficiently small, and
finally $N$ large. In particular $R_-\ge R_c$, $R_-<R_+<R_*$,
and $16(1+\lambda)\e^{-R_*}<1$. The last assertion follows from
$R_*\ge3\rho^2 E/4$ for $E\ge R_c/\rho^3$. At $R_-$ we use
\eqref{transfer:offset} only with aperture one.

For $R\le R_*$ in \eqref{transfer:upper} we have
\begin{equation}\label{transfer:floor}
                  |S(R)|\le N^2p_e/4 .
\end{equation}
Indeed $R_*\le\rho^2 E$, $E/N\le\e^{-\kappa X_0\tau}$,
$p_e\ge (b_N+a_*\e^{-\tau})/2$ and $\kappa X_0>1$.
Thus the fluid derivative of $\log(y/|x-a|)$ on the corresponding
tops in \eqref{transfer:sides} and \eqref{transfer:tube} is positive
by \eqref{transfer:offset} or \eqref{transfer:large} after division
by $N$. The errors are $o(N/\log N)$ and the prescribed aperture
is nonincreasing. At $y=L_0 x$ the same sign for $\log(y/x)$
follows from \eqref{transfer:origin}. At the two inner vertical
sides in \eqref{transfer:sides} one needs the fluid $R'$ to exceed
$R_*'$ because the interior has $R<R_*$. At the deeper edge in
\eqref{transfer:tube} one needs $R'>R_+'$. Both follow from
\eqref{transfer:relative}, \eqref{transfer:upper} and
$|X_a-X_p|\le N^{-1/20}$. In fact the negative error relative to
$-\kappa X_p R$, divided by $E$, is bounded by
\[
 C\big(\rho^4 E/N+ E^{-3/4}\log(2+E)+\rho^2 N^{-1/20}\big)
\]
at both edges. We take $C_2$ larger than this absolute constant.

In particular $D_R$ stays empty without using any lower estimate
on $S$. On circles $r\ge4a$ the local support in $x>2a$, $y>0$
therefore requires $y\ge\lambda x/2$. The angular integral of
$|\cos\phi\sin\phi|$ on this part is $O(\lambda^{-2})$.
The portion $|x|\le2a$ costs $O(N)$ in total strain, as do
radii above $b$ by the strip estimate. Hence
\begin{equation}\label{transfer:better}
  0\le P_a-N^2p_e\le CN(1+\lambda^{-2}\log^+(b/a)).
\end{equation}
By \eqref{transfer:better}, the positive part $\log^+(b/a)$ has
derivative at most
$C(1+\lambda^{-2}\log^+(b/a))$ almost everywhere by
\eqref{transfer:strip}. Since $\int_0^T\lambda^{-2}\dd\tau\le C$,
Gronwall gives $O(\log N)$ up to $T$. For the additional fixed
duration $D+2$, \eqref{transfer:common} alone preserves this order.
This improves \eqref{transfer:temporary} and proves
\eqref{transfer:marker} by continuity.

It remains to check the side $x=\zeta_0a$ of $D_L$.
By \eqref{transfer:origin} the scaled material derivative of
$\log(x/a)$ there is at most
\[
 -\big(P(\log(1/(\zeta_0a)))-P_a\big)/N+C_{L_0}.
\]
Here $C_{L_0}$ is independent of $\zeta_0$ for $N$ sufficiently
large. The sector
\[
             4\zeta_0a<|w|<a/2,\qquad 1/4<y/x<1/2
\]
lies inside $D_L$ and the difference annulus. With unit scalar it
contributes at least $cN\log(1/(8\zeta_0))$ to that difference.
Choose $\zeta_0$ so small that this exceeds $4(C_{L_0}+1)N$.
Initially the sector has scalar one. While the pressure difference
is at least $2(C_{L_0}+1)N$ all side signs hold, so the area with
scalar different from one in $D_L$ is at most $a_0\e^{-Y_*N}$
by \eqref{transfer:rectangle}. Its loss in the sector integral
divided by $N$ is at most
\begin{equation}\label{transfer:leftloss}
       C_{\zeta_0}\exp\big((2X_a-2X_f+r_-/2)N\big)=o(1).
\end{equation}
This closes the pressure comparison by continuity. Indeed
$X_a<50.02$ up to $T_s$ by \eqref{transfer:marker}, whereas
$X_f>51$. The argument applies through the subsequent waiting
time as soon as the other sides are controlled.

We can now use both regions in \eqref{transfer:sides} to obtain,
for $10\le R\le R_*$ up to time $T$,
\begin{equation}\label{transfer:matching}
 \left|S(R)/N-\kappa X_a R-\kappa R^2/(2N)\right|
                          \le C(1+R/\lambda^2).
\end{equation}
On a centered circle of radius $v$ in the integral for $S$,
exclude $|w_1|<\max(v/\lambda,a\e^{-R_*})$. The remaining two
sides are contained in $D_L,D_R$ or their reflections. The omitted
angular integral is at most
$C(\lambda^{-2}+a^2\e^{-2R_*}/v^2)$. The second term integrates
to $O(1)$ in logarithmic radius. The deficit within $D_L$ costs
at most $C\exp((2X_a-2X_f+r_-/2)N+2R_*)=o(1)$ after division
by $N$. The full step integral has the stated value up to $O(1)$
as in \eqref{transfer:upper}. This proves \eqref{transfer:matching}
with an absolute constant for large $N$.

At the remaining edge $R=R_-$ of \eqref{transfer:tube},
\eqref{transfer:relative} with aperture one and
\eqref{transfer:matching} give
\[
 R'\le -\kappa X_p R_-+
          C\big(1+R_-/\lambda^2+R_-N^{-1/20}\big)<R_-'.
\]
The negative quadratic term has been discarded, and $C_2$ in
\eqref{transfer:edges} is taken large enough for this comparison
as well. The tube thus has no incoming material. Its initial
horizontal width is at most $a_0\e^{-r_-N}$. By
\eqref{transfer:rectangle} its area with scalar different from
one, initially and throughout this phase, is at most
\begin{equation}\label{transfer:defect}
       \delta_N=a_0\e^{-r_-N}\e^{-Y_*N}
                          =\exp(-(2X_f+r_-/2)N).
\end{equation}
It is this smaller deficit that we retain after $T_s$.

\subsection{From the moving center to the origin}

We next spread the tube across a fixed, large interval of logarithmic
radii before the pulse in \eqref{transfer:p}. Let $Z$ be sufficiently
large, fixed independently of $\rho$, and $s_0=1-\e^{-3R_c}$.
We claim that we can arrange
\begin{equation}\label{transfer:wall}
 -\frac{u_1(sa,y)}{sa}+\frac{u_1(a,0)}a\ \ge\ c_Z N,
 \qquad \e^{-Z}\le s\le s_0,\quad 0\le y\le\omega a,
 \qquad T\le\tau\le T_s
\end{equation}
for fixed $c_Z>0$, $0<\omega<1/4$. Dependence on $R_c$ is
understood. Choose $D=2(Z+\log s_0)/c_Z$.

To see the source of the sign, in units of $a$ consider the ideal
strip $0<x<1$, $y>0$ with scalar one, extended oddly.
The scaled kernel $aK(aw)/N$ differs from
$-X_a Jw/(\pi |w|^2)$ by $o(1)$ in $L^1$ on fixed disks, uniformly
for $40\le X_a\le60$, by \eqref{transfer:kernel}. For this latter
kernel the ideal inward horizontal velocity on the axis divided
by $s$ is
\[
 \frac{2X_a}{\pi s}\int_0^1\int_0^\infty
       v\left(\frac1{(s-z)^2+v^2}-\frac1{(s+z)^2+v^2}\right)
                     \dd v\dd z
     =\frac{2X_a}{\pi}\int_0^{1/s}\log\frac{1+r}{|1-r|}\dd r .
\]
Subtracting the value at one gives a strictly positive minimum on
the indicated compact interval, uniformly in $X_a$. Take $c_Z$
a quarter of this minimum. Beyond normalized radius $M>4$ the
difference of ratios, divided by $N$ for the true field, costs
$O_Z(1/M)$ both for the actual and ideal local fields. Indeed
the diagonal Taylor terms cancel even at positive height, and
the second derivative integrates to this bound. The exterior
field contributes an exponentially small error. Fix $M$ large
enough and then $\omega$ small enough for the ideal comparison
on the disk, using continuity under vertical translation of the
integrable kernel there.

For the actual comparison continue \eqref{transfer:sides} after
$T$ with $\lambda$ reset to a fixed $L\ge 2Z^{1/4}$ and $R_*$
reset to a large fixed value, then evolved by
\[
                     R_*'=-C_L(1+R_*).
\]
Keep $D_L$ until $T_s$ and $D_R$ until $T_f$. In scaled units
of $a$ the omitted area in the disk of radius $M$ in comparing
with the ideal strip is bounded by
\[
 C\left(M\zeta_0+M^2/L_0+M^2/L+M\e^{-R_*}\right)
                  +C a_0\e^{-Y_*N}/a^2 .
\]
The first two terms are from the cut at small horizontal coordinate,
the next two from the gap about the step. The last term is
exponentially small through $T_s$ by \eqref{transfer:leftloss}.
The scaled kernels are uniformly integrable under translation on
this disk by \eqref{transfer:kernel}, including near both observation
points. Thus choose $L,L_0$ sufficiently large, $\zeta_0$ sufficiently
small as also needed for \eqref{transfer:leftloss}, and the minimum
of the reset $R_*$ sufficiently large. This proves
\eqref{transfer:wall} once retention has been checked.

For this check, $C_L$ may be chosen before the reset value.
Indeed \eqref{transfer:upper} and \eqref{transfer:relative} give
the required strict lower bound for $R'$ at the inner sides
whenever $R_*$ is sufficiently large for \eqref{transfer:offset}.
For bounded $R_*$ the floor \eqref{transfer:floor} is automatic
for large $N$. The previous top signs and left pressure bootstrap
therefore apply. We may prescribe any sufficiently large fixed
lower bound for $R_*$ through $D+2$ by increasing the reset value.
The new regions at $T$ are subsets of the old ones for small
$\rho$, since $\lambda(T)=(R_c/\rho^3)^{1/4}$ and the old
$R_*(T)\ge3R_c/(4\rho)$.

At $T$ restrict the tube \eqref{transfer:tube} to
\begin{equation}\label{transfer:wait}
             s(\tau)a<x<a-a\e^{-R_{\rm right}},\qquad
                 0<y<\omega\min(x,a-x).
\end{equation}
Start with $s(T)=s_0$, and evolve
\[
 s'=-(c_Z/2)s,\qquad R_{\rm right}'=-C_3(1+R_{\rm right})
\]
until $T_s$, when $s=\e^{-Z}$. The constant $C_3$ is large
enough by \eqref{transfer:upper} and \eqref{transfer:relative}
with aperture one. Choose the initial $R_{\rm right}$ large
enough that it stays above $4R_c$ and arrange the reset $R_*$
above it throughout \eqref{transfer:wait}. These are fixed choices. The restriction
fits inside the preceding tube since $R_-(T)\le 2R_c$ and
$R_+(T)\ge R_c/(4\rho)$ when $\rho$ is small. The left side
has the correct sign by \eqref{transfer:wall} and the right
side by the choice of $C_3$. The two top pieces use
\eqref{transfer:origin} and \eqref{transfer:offset} or
\eqref{transfer:large} at the fixed angle $\omega$. The pressure
floor dominates all errors. Thus \eqref{transfer:defect} persists.

During $[T_s,T_f]$ use a further restriction,
\begin{equation}\label{transfer:stroke}
    a\e^{-z_l}<x<a\e^{-z_r},\qquad 0<y<\ell x ,
\end{equation}
starting at $z_l=Z$, $z_r=\log 2$, $\ell=\omega$. Increase
$\ell$ smoothly to $\Lambda_0=Z^{1/4}$ with bounded logarithmic
derivative depending on the fixed constants. The horizontal
fluid coordinate $z=\log(a/x)$ for $\log2\le z\le Z$,
$0\le y\le\Lambda_0 x$, satisfies
\begin{equation}\label{transfer:strokevelocity}
       -C_4 F(\Lambda_0)\le z'\le C_4 z+C_4 F(\Lambda_0)
\end{equation}
with $C_4$ absolute. Indeed \eqref{transfer:origin} and the marker
formula cancel the common strain, leaving the difference
$P(\log(1/x))-P_a$ between zero and $CN(1+z)$ by
\eqref{transfer:slope}. Use the lower bound for $z_l'$ and
the upper bound evaluated at $z_r$ for $z_r'$, choosing $C_4$
with strict slack. After the two time units,
\[
 Z-O(Z^{1/4}\log Z)\le z_l\le Z,\qquad
             \log2\le z_r\le O(Z^{1/4}\log Z).
\]
In particular the width stays between $Z/2$ and $Z$ for large
$Z$. On the top, the scaled fluid derivative of $\log(y/x)$ is
at least $2Np_e-O_{\omega,Z}(1)$ by \eqref{transfer:origin}.
This exceeds the imposed angular speed. The deficit
\eqref{transfer:defect} is retained, and at $T_f$ the empty
$D_R$ contains
\begin{equation}\label{transfer:empty}
               2a<x<x_R,\qquad 0<y<\Lambda_0 x .
\end{equation}

\subsection{Simultaneous growth of the occupied range of radii}

Use unscaled horizontal depths $A,B,G$ starting at $T_f$ with
values
\[
 \log(1/a)+z_l,\qquad\log(1/a)+z_r,\qquad\log(1/a)-\log2
\]
respectively. Set $W=A-B$, $\Lambda=W^{1/4}$, and
$F_1=C_5 F(\Lambda)$. Use the actual physical pressure
\eqref{transfer:pressures} in the side equations
\begin{equation}\label{transfer:wide}
        A'=P(A)/N-F_1,\qquad B'=P(B)/N+F_1,\qquad
                         G'=P(G)/N-F_1 .
\end{equation}
These ODEs have local solutions since all radial cutoffs are
positive. The two regions are
\begin{equation}\label{transfer:regions}
 \begin{aligned}
  &\e^{-A}<x<\e^{-B},\quad 0<y<\Lambda x ,\\
  &\e^{-G}<x<x_R,\quad 0<y<\Lambda x .
 \end{aligned}
\end{equation}
They start inside \eqref{transfer:stroke} and \eqref{transfer:empty},
respectively, since $W(T_f)\le Z$. Work while
\begin{equation}\label{transfer:range}
 45N\le G\le B\le A\le(X_f+r_-/16)N,\qquad
 W\ge Z/3,\qquad 0\le\tau-T_f\le\log N .
\end{equation}
Here $W<N$ if necessary by also stopping at $W=c_6 N$ for a
small fixed $c_6<1$. With $C_5$ sufficiently large,
\eqref{transfer:origin} gives all the vertical side inequalities.
By \eqref{transfer:slope}, $|W'|\le C W$, so that
$|\Lambda'/\Lambda|\le C$. At the top the angular derivative
is at least $2Np_e-O(F(\Lambda))$, which dominates this bound.
Thus the first region retains \eqref{transfer:defect}, and the
second stays empty.

The important comparison is
\begin{align}
 W'&\ge 2\kappa(B/N) W-C\sqrt W,\label{transfer:gap}\\
 (B-G)'&\le 2\kappa(B/N)(B-G)+C\sqrt W .\notag
\end{align}
The second inequality follows from \eqref{transfer:slope},
using $F_1\le C\sqrt W$. For the first, restrict the integral
$P(A)-P(B)$ to
\[
       2(1+\Lambda)\e^{-A}<|w|<\e^{-B},\qquad
                         |y|\le\Lambda |x|
\]
in all four quadrants. This lies in the first region or its
reflections. The full angular factor is two, the omitted angular
factor is $O(\Lambda^{-2})$, and the lost logarithmic length is
$O(\log(2+\Lambda))$. The deficit in the normalized pressure is
at most $C\e^{2A}\delta_N\le C\e^{-3r_-N/8}$. Hence the total
error relative to the lower bound $2\kappa(B/N)W$ after division
by $N$, including both edge speeds, is at most
\[
         C\big(1+W/\Lambda^2+\log(2+\Lambda)+W/N+F_1\big)
                    \le C'\sqrt W .
\]
This proves \eqref{transfer:gap} with the same leading coefficient
in both inequalities.

For large $Z$ this gives $W'\ge2W$, whence
$\int_{T_f}^\tau W^{-1/2}\le C Z^{-1/2}$. The gap $B-G$ stays
positive by \eqref{transfer:wide}. Since its initial ratio to $W$
is $O(Z^{-3/4}\log Z)$, integration of
\[
 \left(\frac{B-G}{W}\right)'
      \le C W^{-1/2}\left(1+\frac{B-G}{W}\right)
\]
gives $B-G\le C_6 W$ with an absolute constant.

For the common translation, the empty second region gives
\begin{equation}\label{transfer:translation}
 0\le P(G)-N^2p_e\le
               CN\left(1+\Lambda^{-2}\log^+(b\e^G)\right).
\end{equation}
On the local support at radii above $2\e^{-G}$, either
$|x|\le\e^{-G}$, costing $O(N)$ in the integral, or
$|y|\ge\Lambda |x|$ with angular factor $O(\Lambda^{-2})$.
Radii above $b$ are handled as in \eqref{transfer:common}.
Combining \eqref{transfer:strip} with \eqref{transfer:wide}, the
positive part $\log^+(b\e^G)$ thus has derivative at most
$C+C W^{-1/2}\log^+(b\e^G)$ almost everywhere. It starts at
$O(\log N)$ by \eqref{transfer:marker} and remains of that order.
Consequently
\begin{equation}\label{transfer:position}
          X_fN-o(N)\le G(\tau)\le (X_f+2b_*)N+o(N).
\end{equation}
Indeed $G(T_f)=X_fN+o(N)$, the remaining integral of $p_e$ is at
most $b_*+o(1)$ by \eqref{transfer:p} and \eqref{transfer:forcing},
and $\int F_1=O(N^{1/4}\log^2 N)=o(N)$.

For clarity, all constant choices can be made in the following
order. Fix the absolute comparison constants, then $R_c$ and
$Z$ large enough for \eqref{transfer:edges},
\eqref{transfer:strokevelocity} and \eqref{transfer:gap}. Choose
$c_Z,D,M,\omega,L,L_0,\zeta_0$ in the order of the wall comparison,
then the fixed reset depths. Choose $\rho$ sufficiently small
for \eqref{transfer:edges}, \eqref{transfer:floor} and the
restrictions at $T$. Finally take $b_*,c_6>0$ with
\[
         b_*<r_-/10^3,\qquad (1+C_6)c_6<r_-/10^3
\]
and $N$ sufficiently large. In particular \eqref{transfer:position}
and $A\le G+(1+C_6)W$ strictly improve the depth restrictions
in \eqref{transfer:range} until $W=c_6 N$. This occurs at a
time $\tau_1$ with $\tau_1-T_f<\log N$ by $W'\ge2W$, provided
the solution stays smooth. All comparisons apply up to this time
by continuity.

\begin{proof}[Conclusion of Theorem~\ref{transfer:thm}]
Suppose $T_*(f_N)>\mathcal T_N$. Choose
\[
 U_N=B(\tau_1)+c_6 N/4,\qquad V_N=A(\tau_1)-c_6 N/4 .
\]
On the cone of $\mathcal B_N$ the horizontal log depth differs
from the radial one by $O(1)$. Moreover $|A'|+|B'|\le CN$ by
\eqref{transfer:slope}, \eqref{transfer:translation} and
\eqref{transfer:wide}. Since $W'\le C W$ and $W(T_f)\le Z$,
the last fixed small scaled interval $[\tau_1-c_7,\tau_1]$
lies after $T_f$. Choose $c_7>0$ so small that both depths move
by at most $c_6N/8$ there. The same band thus lies in the first
region of \eqref{transfer:regions} throughout. Take
$I_N=[(\tau_1-c_7)/N,\tau_1/N]$. Equations
\eqref{transfer:position} and \eqref{transfer:initial} give
\eqref{transfer:scales} and \eqref{transfer:product}. The
deficit is at most $\delta_N\le\e^{-2V_N-3r_-N/8}$.
By \eqref{transfer:kernel} the band with unit scalar contributes
at least $cN(V_N-U_N)$ to $Q$, and the deficit costs at most
$CN\e^{2V_N}\delta_N$. The remaining integrand is nonnegative
by reflection and the quadrant sign. This proves
\eqref{transfer:area} and \eqref{transfer:strain}.
\end{proof}

\subsection{A signed preparation and gain in both coordinate depths}

The rectangle \eqref{transfer:rectangle} reaches deeper in the
vertical coordinate than the final band. To improve the initial
comparison we now prepare the rectangle by a preceding smooth
evolution. The exterior has two additional, shallower bands.

\begin{theorem}[Gain in both coordinate depths]\label{transfer:normal}
For all sufficiently large $N$ there are smooth data and times
as in Theorem~\ref{transfer:thm}, allowing sign changes in the
first quadrant and replacing $\linf{f_N}=1$ by
$1\le\linf{f_N}\le C$. The same alternative holds with
\eqref{transfer:scales}--\eqref{transfer:strain}, and the band in
the smooth alternative satisfies the stronger comparison
\begin{equation}\label{transfer:both}
 \inf_{\mathcal B_N}\min(h_1,h_2)
          \ge \sup_{f_N(w)\ne0}\max(h_1(w),h_2(w))+cN .
\end{equation}
\end{theorem}

\begin{proof}
Use the same setup time and local data as before. In the exterior
add a negative base and pulse with shapes $w_b^-,w^-$ supported
in $(1,1.5)$ and $(2.5,3)$ respectively, smooth, nonnegative
and normalized by $(4/\pi)\int r w_i^-(r)\dd r=1$ for each shape
$w_i^-$. Their fixed suprema may exceed $1/2$. Double the positive
base strength to $2b_N$. The shallower pulse is prescribed for
reverse time. Fix a small duration $l>0$ chosen after the previous
parameters but before $N$. Put
\begin{equation}\label{transfer:reverse}
  d_N=X_f-X_0-r_-/4,\qquad
  m_-(\sigma)=d_N l^{-1}\psi(\sigma/l),\qquad 0\le\sigma\le l ,
\end{equation}
where $\psi$ is smooth, nonnegative of integral one, compactly
supported in $(1/4,3/4)$. Thus $d_N$ is positive and close to one.
For reverse scaled time $\sigma=-\tau$ the active scalar and velocity
are both negated, so the equation is unchanged.

First construct the two shallow bands using the positive reverse
trace $b_Nw_b^-+m_- w^-$. Use the same scalar crossing map and
base plateau as in \eqref{transfer:trace} on $[0,l]$ and negate
the resulting values for use at setup. The deeper bands do not
enter this reference pressure since $q=s-|z|\le s$. Every
nonzero pulse mark has initial $z\le-b_Nl/4$. Indeed the crossing
time is at least $l/4$, and on the path back from the diagonal
the speed is at least $b_N$ while $s+z\ge1.5$. If the path crosses
that threshold there is already a fixed gap. The whole excursion
has size at most $d_N+lb_N<1.1$. The crossing derivative is bounded
below in absolute value by $c b_N$ at every mark by the integrated
Lipschitz bound. The data are smooth with log-coordinate derivatives
through order two bounded by powers of $\log N$ for fixed $l$.
Their amplitude is at most $C(1+1/l)$.

For forward time the prescribed full trace is
\[
        -b_N w_b^-+2b_N w_b+\gamma(\tau)w .
\]
On the shallow pulse range the forward reference speed in $z$ is
nonpositive, so all its marks stay strictly below the diagonal.
The shallow base and positive base both have speed of absolute
value at most $b_N$ on their own $s$ ranges. Hence their diagonal
preimages remain inside their plateaux. On the positive pulse
interval the net base strength is $b_N$, so use the same crossing
formula with this signed pressure. The crossing path traced
backwards has $z\le0$ throughout. Indeed in the positive base
range there is a stationary pressure zero between $6$ and $6.4$,
and $q'=\Pi(\tau,q)$ cannot cross this zero by uniqueness.
Thus the positive crossing construction and its inverse estimates
apply, including the smooth time extensions. The prescribed trace
is realized by the reference transport, with the same total
pressure $p$ as before.

For the true exterior in forward time the comparison proof of
Lemma~\ref{transfer:exterior} still applies. The negative pulse
is separated from the forward diagonal preimages, which in that
$s$ interval start with $z\ge0$, by at least $b_Nl/4\gg N^{-1/4}$.
It contributes zero to the restricted derivative estimate
\eqref{transfer:diag}. The shallow marks move by at most $b_NT_h$
in forward time, so the box margin persists. The estimates
\eqref{transfer:value}--\eqref{transfer:holder} allow the fixed
larger amplitude. The trace error and $p_e$ therefore obey the
same bounds for sufficiently large $N$ depending on $l$.
All subsequent local comparisons depend only on
\eqref{transfer:forcing} for the exterior. In particular
\eqref{transfer:slope} takes differences on purely local annuli.
For the total $Q$, the signed exterior contributes $N^2p_e>0$
and the local component retains its sign. The whole forward
argument thus gives \eqref{transfer:area} and
\eqref{transfer:strain} if the solution survives.

We now prove smooth existence on the entire preceding interval.
Start the reversed equation at the negative of the setup scalar.
Write $N^2 p_{\rm rev}$ for the exterior origin strain of this
solution. We claim
\begin{equation}\label{transfer:revpressure}
 \begin{split}
 |p_{\rm rev}-b_N-m_-(\sigma)|&\le C+o_l(1),\\
 \int_0^l |p_{\rm rev}|\dd\sigma&\le d_N+C'l+o_l(1).
 \end{split}
\end{equation}
Here $o_l(1)$ tends to zero as $N\to\infty$ with $l$ fixed,
whereas $C,C'$ are independent of $l$. On any shorter interval
the integral bound holds up to its endpoint.

Work initially up to first exit from \eqref{transfer:box}, with
the shallow exterior support at $s<4$, the deep support at $s>5$,
local support in the disk of radius $\e^{-30N}$, and exterior
$\mathcal H\le N^{1/2}$. Use a fixed interior margin for the
exterior box, say $1/16$. On the duration $l$ the integrated
Lipschitz bound in \eqref{transfer:first} is bounded since
$m_G\le C(1+1/l)$. The derivative and Hölder transport bounds
in the proof of Lemma~\ref{transfer:exterior} improve the bound
on $\mathcal H$, with constants allowed to depend on $l$.
The drift of $s$ is $O_l(N^{-1/2})$ by \eqref{transfer:value}.
For the shallow trajectories and their diagonal preimages the
principal pressure uses only $s<4$, since $q\le s$ throughout.
Thus \eqref{transfer:compare} applies to them separately with
$D_0\le C_l\sqrt{\log N}$, using
$|m_-'|\le C_l\sqrt{m_-}$. The resulting discrepancy is
$o_l(N^{-1/4})$ and the shallow pressure at saturation is
$b_N+m_-+o_l(1)$. At any smaller cutoff it is nonnegative
and bounded by the same upper estimate. The deep bands contribute
at most an absolute constant to the pressure at every cutoff,
since their amplitudes are bounded independently of $l$ and the
log box is fixed. The origin version of \eqref{transfer:value}
now gives \eqref{transfer:revpressure}.

For either exterior log coordinate the absolute displacement
is therefore at most $d_N+C'l+o_l(1)<1.2$ for small $l$,
using the same pressure bound at partial cutoffs. The deep
labels start at $6<s<7.6$, $|z|<1.2$. For the smallest
coordinates of the shallow bands use their own comparison.
In the reference flow base labels move by at most $lb_N$,
and a pulse label stays within $d_N+lb_N<1.1$ of its $s$
coordinate in each coordinate, measuring on either side of its
assigned crossing. These estimates strictly improve the box
and $s$ separations.

For the local part, measured in physical coordinates, put
$J_{\rm loc}=1+\log(\e+\linf{\nabla\theta_{\rm loc}})$.
Initially $J_{\rm loc}<60N$. Its own velocity satisfies
$\linf{D u_{\rm loc}}\le C J_{\rm loc}^2$ by \eqref{train:cut}
with radius $\e^{-J_{\rm loc}}$ and the unit amplitude. Assume
temporarily $J_{\rm loc}\le100N$. Along its support the exterior
derivative differs from $N^2 p_{\rm rev}\operatorname{diag}(-1,1)$
by an exponentially small quantity by separation. The gradient
transport inequality and \eqref{transfer:revpressure} give
\[
 J_{\rm loc}(\sigma)\le 60N+
          N\big(d_N+C'l+C10^4l+o_l(1)\big) .
\]
Also, along any local label the scaled coordinates satisfy
\begin{equation}\label{transfer:revpath}
 \left|\frac{\dd X}{\dd\sigma}-p_{\rm rev}\right|
       +\left|\frac{\dd Y}{\dd\sigma}+p_{\rm rev}\right|
                         \le C10^4+o_l(1),
\end{equation}
by axis invariance and the derivative estimates. The displacement
bound improves the local support condition and the gradient
bound improves $100N$ for small $l$. For each fixed large $N$
the exterior physical gradient is bounded by the log-coordinate
estimate on the box. Proposition~\ref{prop:local} therefore gives
smooth existence through $\sigma=l$. Choose $l$ so small that
the integrated errors from \eqref{transfer:revpressure} and
\eqref{transfer:revpath}, including the base term $lb_N$, total
less than $r_-/16$ for large $N$. This choice is possible because
all coefficients multiplying $l$ in these errors are independent
of $l$.

Undo the sign and use the resulting slice at physical time
$-l/N$ as the new initial datum. The flow is smooth and preserves
the symmetries and compact support away from the axes. The
physical log-gradient is $O(N)$, and the new support is still
inside $(-1,1)^2$. On the local component, \eqref{transfer:initial}
and \eqref{transfer:revpath} bound both coordinate depths by
\[
 N\max(X_0+d_N,Y_*-d_N)+r_-N/16+O(1)
     =N(X_f-r_-/4)+r_-N/16+O(1)\le (X_f-r_-/6)N .
\]
All exterior depths are smaller. The local depths are also
bounded below by a positive multiple of $N$, so $H_N\asymp N$.
By smooth uniqueness the forward solution reaches the prescribed
setup after $l/N$. Add $l/N$ to the old time horizon and translate
the observation interval by $l/N$ from the setup clock. On the
band both depths are at least $X_f N-o(N)$ by
\eqref{transfer:position} and its fixed aperture, proving
\eqref{transfer:both} and hence \eqref{transfer:product}.
\end{proof}

The signed construction can be normalized by the actual supremum
$M_N=\linf{f_N}$, replacing $\theta(t,w)$ by
$M_N^{-1}\theta(t/M_N,w)$. Times are multiplied by $M_N$ and
the plateau value and strain by $M_N^{-1}$. The plateau value
therefore remains bounded below independently of $N$.

\begin{remark}\label{transfer:transition}
The coordinate gains concern occupied support. In fact the initial
signed data already have a finer horizontal transition, with
\begin{equation}\label{transfer:initialslope}
 \log\linf{\partial_1 f_N}\ge (X_f+r_*-5r_-/16)N-O(1).
\end{equation}
At setup consider the closed rectangle
\[
 a_0-a_0\e^{-r_*N}\le x\le a_0,\qquad
                 a_0\e^{-N/4}\le y\le a_0/2 .
\]
Its left and right sides have values one and zero. Let $\Omega$
be its image in the preceding initial slice under the smooth
reverse flow. Its area is at most $\e^{-(2X_0+r_*)N}/2$.
The displacement estimate \eqref{transfer:revpath} applies
also to the zero labels by the same first exit argument in the
small disk. Put $\eta=r_-/16$. The top edge of the image lies
above $\e^{-(X_0-d_N+\eta)N}/2$ and the bottom below
$\e^{-(X_0+1/4-d_N-\eta)N}$. Choose a smooth function $\varphi$
between zero and one supported strictly between these heights,
of integral at least $c\e^{-(X_0-d_N+\eta)N}$. Integration on the
transported rectangle gives
\[
 |\Omega|\,\linf{\partial_1 f_N}\ \ge\
 \left|\int_\Omega \varphi(y)\partial_1 f_N(x,y)\dd x\dd y\right|
 =\left|\int_{\partial\Omega} f_N(x,y)\varphi(y)\dd y\right|
 =\int_\R\varphi(y)\dd y .
\]
Only the transported left side contributes, regardless of its
shape. Inserting \eqref{transfer:reverse} proves
\eqref{transfer:initialslope}. Both coordinate depths in the final
band are at most $(X_f+r_-/16)N+O(1)$ by \eqref{transfer:range}.
Thus the large slope forced by the occupied band and oddness
alone does not prove growth over the initial slope. Each $N$ in
the two theorems uses separate data.
\end{remark}

%% file: 07-limits.tex
\section{What the smooth construction controls}\label{sec:limits}

\subsection{Single strips and additive gains}
For the power-law model of \cite{Xu}, a length distortion $R$ on
a strip of initial width $w$ and amplitude $a$ enters a gain of order
$a(R/w)^\alpha$. Consider the numerical expression $a\,m(R/w)$
for the laws studied here. We make no identification of this expression
with the strain of a general solution.

\begin{proposition}\label{prop:strip}
Let $\ell_i\to\infty$, $w_i=\exp(-\sqrt{\ell_i})$, $R_i>0$.
If $|a_i|\le A w_i$ and $\log R_i\le C\ell_i$ eventually, then for
each fixed real $b$ and either positive power,
\[
     \ell_i^b |a_i|m(R_i/w_i)\longrightarrow0.
\]
Call $(a_i)$ flat in the widths if $|a_i|=O_k(w_i^k)$ for every
integer $k\ge0$. There exists such a sequence with
$|a_i|m(R_i/w_i)\ge1$ eventually if and only if, for every $c>0$,
eventually
\[
 \log R_i\ \ge\
 \begin{cases}
       \exp(c\sqrt{\ell_i}) & (m=\mone_p),\\
       \exp(\exp(c\sqrt{\ell_i})) & (m=\mtwo_p).
 \end{cases}
\]
\end{proposition}
\begin{proof}
Under the first hypothesis the single logarithm grows at most
linearly in $\ell_i$ and the second logarithm grows at most as
$\log(2+\ell_i)$. Both claims of decay follow from the exponential
in $\sqrt{\ell_i}$.
For the equivalence put $z_i=m(R_i/w_i)^{1/p}$.
Flatness and a gain at least one imply
$z_i^p\ge C_k^{-1}\exp(k\sqrt{\ell_i})$ for every $k$ eventually.
Thus $z_i$ eventually exceeds $6\exp(c\sqrt{\ell_i})$ for every $c>0$.
If the proposed stretch inequality fails for some $c$, on the failing
subsequence one has $z_i\le6\exp(c\sqrt{\ell_i})$ for large $i$,
by $\log(1+r^2)\le\log 2+2\max(0,\log r)$. Conversely the stretch
inequalities imply $z_i\ge\exp(c\sqrt{\ell_i})$ eventually for each
$c>0$, so $a_i=z_i^{-p}$ works.
\end{proof}

The first-order obstruction can apply even when many profiles overlap.
For instance, suppose $a_i\ge0$, $\sum_i a_i<\infty$,
$0\le g_i\le1$, $g_i(0)=1$, and $g_i$ vanishes at a point $z_i$
with $|z_i|\le C w_i$. Differentiability of $g=\sum_i a_i g_i$ at
zero implies $a_i\le g(0)-g(z_i)=O(w_i)$. This argument uses the
common maximum and the signs. It does not impose flatness on a
general smooth decomposition.

There is also a conditional estimate for an additive model. Suppose
$X\ge0$ bounds all the logarithmic stretches, and
$\sum_i |a_i|(1+\sqrt{\ell_i})=B<\infty$ with $\ell_i\ge0$. For
$\mone_p$ with $p\le1$ and every positive double power there is a
constant $K$ such that $0\le m(r)\le K(1+\log(1+r^2))$.
Consequently
\[
 \sum_i |a_i|m(R_i/w_i)\le 6 K (1+X)B .
\]
For a constant $A\ge0$, suppose $X$ is absolutely continuous and
$X'(t)\le A(1+\sum_i|a_i|m(R_i(t)/w_i))$ almost everywhere.
Then
$1+X(t)\le(1+X(0))\exp(A(1+6KB)t)$. The estimate is conditional
on that differential inequality. It leaves open the possibility of
strain carried by a changing set of scales, or by material arriving
from other regions.

\subsection{The unresolved transfer in the smooth problem}

The construction in Section~\ref{sec:growth} keeps a deficit of order
$M_0^{-1}$, which is compatible with a completely empty square of
side comparable to $M_0^{-1/2}$. At fixed $M_0$ the lower bound
\eqref{eq:center} is finite and stays at its initial order regardless
of the subsequent scalar slope. Sending $M_0$ to infinity makes the
initial slopes diverge. Even at fixed $M_0$ the data with fine markers
converge uniformly to the reference profile, with a persistent
discrepancy in the first derivatives. At the corner their ratio
of amplitude to width remains of order $M_0$, while the smooth
reference vanishes to higher order. This explains why the estimates
do not pass to a smooth datum with infinitely many such markers.

An attempted use of \cite[Section~4]{Xu} would require a separate
evolution analysis. That selection uses an indefinite quadratic form,
a monotone exterior shear and spectral parameter, and a distinction
between initial and final conditions at different frequencies.
A kernel sign at a stagnation point supplies none of the required
spectral crossing or endpoint conditions. In particular the
smallness of a single-strip expression above gives no exclusion of
a more general nonlinear mechanism.

%% file: 08-formal.tex
\section{Scope of the formal proofs}\label{sec:formal}

Tables~\ref{tab:proofs} and~\ref{tab:material-proofs} give the 35
theorems of \code{Solution.lean} in the namespace
\code{LogEuler.Plane.Verified}. The development uses Lean
\code{v4.37.1} and Mathlib revision \code{58f6e1abecd1}.
The independent specification in \code{Challenge.lean} and its
imports is separate from the proof dependencies. Its theorem
placeholders serve only to specify the targets. The file
\code{Acceptance.lean} contains applications and axiom queries.

\paragraph{The equation and the time interval.}
The plane in Lean is $\R\times\R$ with the maximum norm.
The operator norm in \code{slope} thus gives the sum of the absolute
values of the two partial derivatives before taking the spatial
supremum. Squared radii in \eqref{eq:fourier} and the heat kernel
use the sum of squares. The predicate \code{Velocity} uses real and
imaginary parts of the Fourier transform, assigns zero to the
velocity symbol at zero frequency and requires integrability and
the inverse transform identity at every point. The predicate
\code{Closed} specifies a positive time horizon, the initial value,
joint smoothness on the closed slab, uniform spatial Schwartz
bounds for the scalar, the velocity law and the transport equation
with one-sided derivatives at the endpoints.
The data predicates \code{UnitDatum} and \code{Steady.Datum}
correspond to $\calA$ and $\calA_\infty$, respectively.

\begin{table}[htbp]
\centering\small
\caption{The two power families, growth on fixed support and the strip
estimate. The single logarithm is $\mone_1$.}\label{tab:proofs}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.34\linewidth}%
                   >{\raggedright\arraybackslash}p{.63\linewidth}@{}}
\toprule
Lean theorem & Formal conclusion\\
\midrule
\code{heat_order}, \code{mixed_strain} &
For $p>0$, least order $\lceil p\rceil-1$ in \eqref{eq:law}
and the absolutely convergent pairing \eqref{eq:angular}--\eqref{eq:mixed}
for $g(0)=0$, with bounded $d(q)\to1$.\\
\addlinespace[2pt]
\code{local_theory}, \code{double_regular} &
Theorem~\ref{thm:continuation} in slab form. Local existence,
uniqueness and bounded-slope continuation for $p>0$.
Local theory and a global history for $\mtwo_p$, $0\le p\le1$.\\
\addlinespace[2pt]
\code{conservation} &
For $p\ge0$, conservation of every positive absolute moment
and the area of $\{|\theta|>b\}$ for every $b\ge0$.\\
\addlinespace[2pt]
\code{distortion}, \code{reciprocal_test} &
For $p>0$, \eqref{eq:strain} as a Lipschitz bound with any
relative slope bound $\ge1$. For $p\ge0$, $1/F_m$ is integrable on
$(4,\infty)$ exactly for $\mone_p$ with $p>0$ or $\mtwo_p$ with $p>1$.\\
\addlinespace[2pt]
\code{log_lifespan}, \code{double_lifespan} &
Both implications in \eqref{eq:life} for $\mone_p$, $p>0$,
and $\mtwo_p$, $p>1$, respectively.\\
\addlinespace[2pt]
\code{uniform_comparison}, \code{stable_slab} &
For $p>0$ in $\calA$, Lemma~\ref{lem:comparison} with a
reference-dependent constant and Proposition~\ref{prop:stable}
for the scalar supremum and velocity Lipschitz seminorm,
including existence and a uniform slope bound.\\
\addlinespace[2pt]
\code{compression_bound}, \code{moving_box} &
Single logarithm. With quadrant sign, center compression at least
$g_*$ times the sum of the first $n$ square averages weighted by $j+1$.
For odd-odd data of amplitude at most one, the square deficit
comparison at speed $4\sqrt\pi$.\\
\addlinespace[2pt]
\code{amplification}, \code{hitting_time} &
Single logarithm. Records at rate $c(\log M)^2$ and
Theorem~\ref{thm:single}, including equality at the first crossing
and strict inequality at every earlier time.\\
\addlinespace[2pt]
\code{power_records}, \code{power_passage} &
For $p>0$, \eqref{eq:growth} in Theorem~\ref{thm:records}
and both passage bounds in Corollary~\ref{cor:times}.\\
\addlinespace[2pt]
\code{marker_persistence} &
For $p>0$, the dyadic version of Proposition~\ref{prop:persist}
with lower bound $M_0\exp(c\,n\,m(2^n)t)$.\\
\addlinespace[2pt]
\code{slab_alternative}, \code{regular_growth} &
Theorem~\ref{thm:alternative} at rate $cP_m(\log M)$ for $p>0$,
and its first branch for $\mtwo_p$ with $0<p\le1$.\\
\addlinespace[2pt]
\code{strip_limit} &
The first limit in Proposition~\ref{prop:strip} for every real
exponent $b$, with signed $a_i$ before taking absolute values.\\
\bottomrule
\end{tabular}
\end{table}

The time statements use compatible solutions on closed intervals.
A solution through $S$ has bounded slope there, so continuation
gives $S<T_*(f)$. At a finite endpoint $T$, the necessary bound in
\code{TimeScale} assumes one history on every shorter slab and the
absence of a solution through $T$. It holds at every $0\le t<T$.
The Euler law common to the two families at $p=0$ is covered by the
double family.

\paragraph{Growth and passage.}
For a record, \code{GrowthAt} provides a closed solution through
some $0<S\le T$ and an observation at $0\le r\le S$. The datum is
chosen before the window $T$. For Theorem~\ref{thm:single} the
formal lower constant in \eqref{eq:hit} is $1/(800\e)$.
The statement of \code{hitting_time} gives both bounds for the
constructed data. Its internal lemma \code{record_time} proves
the lower bound for every $f\in\calA$ with $M\ge\e$ whenever
$M(T)\ge M^a$. In Corollary~\ref{cor:times} the formal lower bound is
$c(a-1)\log M\le T P_m(\log M)P_m(1+a)$ whenever $f\in\calA$,
$M>\e$ and $M(T)\ge M^a$. The upper bound
$T P_m(\log M)\le C(a-1)\log M$ holds at first attainment
along a family with unbounded $M$. The interpolation following
that corollary, which gives the upper bound on fixed support at
every sufficiently large real $M$, is analytic.

For the single logarithm, \code{moving_box} bounds the deficit
of $\theta(t)$ on $Q_r$ by that of $f$ on $Q_R$ whenever
$r>0$ and $r+4\sqrt\pi\,t\le R$. This gives the comparison used
in Lemma~\ref{lem:square} for that law. The stability statement
for both families assumes a uniform bound on the initial
slopes of the perturbations. The additional supremum estimate for
the velocity difference in Proposition~\ref{prop:stable} lies
outside that statement. For \eqref{eq:data} the formal proof takes
$M_0=2^{4n+3}$ and $M_1=2^J$. For every sufficiently large $n$ and
each short slab on which the coarse solution exists, the conclusion
holds for all sufficiently large $J$, with the threshold allowed to
depend on the slab. The breakdown branch gives a finite endpoint
with unbounded slope below any prescribed positive time for every
sufficiently large coarse index. The disjunction leaves open
whether breakdown occurs outside the global range.

\begin{table}[htbp]
\centering\small
\caption{Equilibria, characteristics and filling for the single
logarithm $\mone_1$.}\label{tab:material-proofs}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.34\linewidth}%
                   >{\raggedright\arraybackslash}p{.63\linewidth}@{}}
\toprule
Lean theorem & Formal conclusion\\
\midrule
\code{single_equilibria} &
For $0<r\le1$, a smooth bounded odd-odd convolution equilibrium
with quadrant sign, saturation on $[r,\infty)^2$ and slope $\le C/r^2$.\\
\addlinespace[2pt]
\code{approximate_equilibrium} &
The defect bound \eqref{eq:defectestimate} on an existing smooth
slab, with a Schwartz comparison field.\\
\addlinespace[2pt]
\code{single_sustained} &
For any $S,\eps>0$ and $B\ge\e$, data in $\calA_\infty$ with
$B<M\le CB$, \eqref{eq:quiet}, center compression $\ge c(\log M)^2$
and $M(t)\ge (M/C)\exp(ct(\log M)^2)$ throughout $[0,S]$.\\
\addlinespace[2pt]
\code{single_curve} &
Theorem~\ref{thm:curve} with exact $M$, \eqref{eq:fixedcurve},
\eqref{eq:fixedorigin} and \eqref{eq:quiet}, at a rate satisfying
$d\asymp(\log M)^2$.\\
\addlinespace[2pt]
\code{single_travel} &
The estimate \eqref{renew:travelbound} with both constants replaced
by $C_f$, along one characteristic for all admissible $G$ at each
nonzero terminal value in the first quadrant.\\
\addlinespace[2pt]
\code{single_depletion} &
Uniform decay $|\theta|\le B\exp(-bH)$ in the first quadrant
under \eqref{renew:tangent} with integrable $G$.\\
\addlinespace[2pt]
\code{single_expense}, \code{single_relative} &
Under relative increment control, \eqref{renew:expense} on a
closed interval and continuation across a finite endpoint when
$G$ is integrable, as in Theorem~\ref{renew:travel}.\\
\addlinespace[2pt]
\code{single_crossing} &
For every integer $k\ge0$, an increase of
$(T-s)H_s^{k+2}+c_k H_s^{k+1}$ on $[a,t]$ with $t\le T$ and
$T-a\le c_k$ forces failure of \eqref{renew:probe} at some
$a<s<t$ for $K=\exp(c_k/(T-s))$.\\
\addlinespace[2pt]
\code{single_renewal} &
One radial cutoff, bounded error in the signed strain and first
passages with a derivative bound and failure of \eqref{renew:probe}.\\
\addlinespace[2pt]
\code{single_ancestry} &
The common interval and sequence of cutoffs of
Theorem~\ref{renew:main}, with first passages, separated radii
and signed material satisfying \eqref{renew:pulse}--\eqref{renew:wing}.\\
\addlinespace[2pt]
\code{single_retention}, \code{single_delivery} &
Proposition~\ref{fill:faces}. The area inequality \eqref{fill:retained}
for every Borel set and the square averages and strain contribution
of the selected material, respectively.\\
\addlinespace[2pt]
\code{single_filling} &
Theorem~\ref{fill:thm} for every positive integer $r$, including
\eqref{fill:pair}, the slope lower bound and \eqref{fill:force}
at every time in $[T/2,T]$.\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The rate in Theorem~\ref{thm:curve}.}
The bounded equilibria use the physical convolution law, since
saturation prevents spatial decay. In the formal iteration a
rectangle of heat parameters in \eqref{eq:foldlower} suffices for
a stream threshold comparable to $r^2$. The proof cuts out the
center of the smooth background $A$ before inserting the marker.
Oddness in both coordinates gives $DA(0)=0$, so a cutoff on scale
$\rho$ changes the gradient there by $o(1)$ as $\rho\to0$.
For every sufficiently large real $M$, compactness of an interval
of center strains gives a single $d(M)$ before the choice of $S$
and $\eps$. The datum can depend on all three. Difference quotients
along pairs of trajectories give the two slope bounds.
The formal statement gives $c(\log M)^2\le d(M)\le C(\log M)^2$.
The leading coefficient and the second term in \eqref{eq:fixedrate}
belong to the analytic proof. The equilibrium entry also omits the
uniform inner disk of vanishing, the sharper slope bound and the
bounds on higher derivatives in Proposition~\ref{prop:steady},
as well as \eqref{eq:steadystrain}.

\paragraph{First passages and successive supplies.}
The seven entries for Section~\ref{sec:renewal} assume oddness in
each variable and allow either sign within a quadrant. For the
integrated hypotheses, $G\ge1$ is continuous and \code{Feed.Budget}
on $[0,T)$ requires uniformly bounded integrals up to each $S<T$.
The auxiliary lemma \code{Feed.depth_rate} gives \eqref{renew:rate}.
The crossing and supply statements quantify existentially over the
positive constants $c_k$ and $c$. The proof of \code{single_ancestry}
takes $c=(5C_*A)^{-1}$.

The two cutoff statements have different ranges. For one cutoff
$B$, \code{single_renewal} follows a particle in the radial
selection $\mathcal R_B$ and tests every level
$c k_B(w)<r<c(-\log R(x))$. It includes the first two bounds of
\eqref{renew:contact}, with the derivative given by a limit of
difference quotients. In \code{single_ancestry}, for each $t_0<T$
with $t_0\ge0$ and each $n\ge0$, all generations use one interval
$(a,T)$ with $a>t_0$ and $G_s\ge n+1$. The predicate
\code{Feed.Represents} bounds the absolute complementary charge
and the signed error in \eqref{renew:rep} separately by $C_j$.
The proof compares the two by the triangle inequality, while the
statement records just their common bound. Compression of absolute value greater than $C_j$ forces
$\mathcal I_{B_j}$ to be nonempty. The construction requires no
assumption that such compression occurs.

For every terminal point in $\mathcal I_{B_{j+1}}$ one trajectory
works for every level in \eqref{renew:range}, whose upper endpoint
uses the \emph{short} coordinate. The predicate \code{Feed.Link}
gives first passage and the signed supplies there. The auxiliary
lemma \code{Feed.contact} gives the first two inequalities of
\eqref{renew:contact} at the passage used to construct the link.
The third follows by substituting the first into the passage equality
and using \eqref{renew:range}. The link statement itself records no
derivative inequality.
For every integer $0\le m\le G_s$ it gives $m$ heat times with
radii separated by factors of at least two. At each time the set
in \eqref{renew:wing} has area at least $hG_s/(64H_s)$ and every
folded point $p$ in that assertion belongs to $\mathcal I_{B_j}$.
A separate signed tangential difference has an endpoint of amplitude
at least $AG_s/(2048H_s)$ folding into the same selection.
The two assertions can use different points.

\paragraph{The measured contribution in Section~\ref{fill:sec}.}
For the material selected in Proposition~\ref{fill:faces} the
predicate \code{Transfer.Split} gives an equality between
$-\partial_1u_1(t,0)$ and two iterated integrals, one for the
selected field $g$ and one for $\theta(t)-g$. It requires spatial
integrability at each positive heat time and integrability of
both resulting functions of the heat parameters. For example,
the first term is
\[
 \int_{(0,1)\times(0,\infty)} \e^{-v}
          \left(\int_{\R^2}g(z) B_{\alpha v}(z)\dd z\right)
                  \dd\alpha\,\dd v .
\]
This equals $\int H g$ by the absolute convergence argument in
Proposition~\ref{fill:faces}. The complement can have either sign
in that proposition.

In Theorem~\ref{fill:thm} the selected field
is exactly $\theta(t)\one_U$ by saturation. The formal conclusion
bounds its contribution from below by $g_*r^2$ and from above by
the full compression. The constants $K,D,C,c$ precede the choice
of $r$. One solution works for all the indicated times and squares.
The condition $f(1,1)=1$ follows from \eqref{fill:input} since
$a+w\le1$.

\paragraph{Further distinctions.}
In Proposition~\ref{prop:heat} the formal measure is an
$s$-finite measure on $\R$ concentrated on $(0,\infty)$.
Local finiteness there follows from \eqref{eq:law} and gives
$\sigma$-finiteness. The auxiliary lemmas
\code{Higher.Law.mellin_iff} and \code{Higher.Law.mellin_of_add_pos}
give equivalence of integrability and the finite identity in
\eqref{eq:mellin} for $n+s>0$. The explicit range of finiteness
and the extended integral formulation in the paper go beyond
the least-order entry. In Proposition~\ref{prop:mixed} the formal
proof constructs the radial correction by heat integration.
The statement characterizes the kernel by the pairing at the
origin. The identification of its radial factor with $-k'(r)/r$ in
\eqref{eq:h} uses the analytic kernel argument.

The analytic results outside the scope of the tables include
the kernel expansion with derivative errors in Lemma~\ref{lem:annular},
Proposition~\ref{prop:sharp}, the refined center bound \eqref{eq:center}
and growth rates expressed using $\DQ$, the full limit
\eqref{eq:shadowA} and Corollary~\ref{cor:slowtime}. The same applies
to the distinct-label conclusion of Corollary~\ref{renew:nonempty},
the disjoint allocation and cost in Proposition~\ref{renew:allocation}
and \eqref{renew:cost}, the iteration with one cutoff in
Corollary~\ref{renew:one}, the flat-sequence criterion in
Proposition~\ref{prop:strip} and the additive estimate in
Section~\ref{sec:limits}. Sections~\ref{train:sec}
and~\ref{transfer:sec} are entirely analytic. This includes the
successive intervals in Theorem~\ref{train:thm} and the alternatives
for product depth and both coordinate depths in
Theorems~\ref{transfer:thm} and~\ref{transfer:normal}.

\paragraph{Provenance and disclosure.}
The periodic arguments of Silvestre~\cite{Sil} and Xu~\cite{Xu}
served as mathematical references. The Lean development imports
neither of their formalizations. Under Jianuo Xu's direction,
OpenAI Codex and its subagents carried out the research, wrote
the manuscript and the formal proofs, and operated the local
checking tools. Automated checks concern the formal statements and
their dependencies. No independent line-by-line human verification
of the new mathematics or code is claimed. The original manuscript
and original proofs are copyright Jianuo Xu and are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Third-party software retains its respective licenses.